\documentclass[11pt]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Ptolemaic and CAT(0) Metric Relaxations of Clique-Decomposed Graphs: Aspect-Ratio Thresholds, Sharp Phase Transition, Uniform Stability, and Johnson Graphs},
  pdfauthor={Tejasvi Singh Tomar}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\CAT}{\mathrm{CAT}(0)}
\newcommand{\maxcut}{\operatorname{maxcut}}
\newcommand{\SDP}{\operatorname{SDP}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\Lk}{\operatorname{Lk}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\diffs}{\operatorname{diffs}}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\Cq}{C}

\title{\textbf{Ptolemaic and $\mathrm{CAT}(0)$ Metric Relaxations of Clique-Decomposed Graphs: Aspect-Ratio Thresholds, Sharp Phase Transition, Uniform Stability, and Johnson Graphs}}
\author{Tejasvi Singh Tomar}
\date{December 20, 2026; revised December 27, 2026}

\begin{document}
\maketitle

\begin{abstract}
For a finite simple graph $G=(V,E)$ and a nonzero pseudometric $d$ on $V$ with distance matrix $D$, consider the normalized edge-sum functional $\sum_{e\in E}d(e)/\Cq(d)$, where $\Cq(d):=2\max_{\lambda\in\Delta_V}\lambda^{\mathsf T}D\lambda$. Taking suprema over three-point tripod metrics ($L$), real trees, Hilbert spaces, hyperbolic spaces, $\CAT$ spaces ($\kappa$), Ptolemaic pseudometrics ($\kappa_P$), and all pseudometrics ($\kappa_m$) gives a hierarchy of invariants, all bounded above by $\frac{s^2}4t$ whenever $E(G)$ partitions into $t$ cliques of size $s\ge2$. We show that every finite metric space with $d_{\max}/d_{\min}\le\sqrt2$ embeds isometrically into a $\CAT$ space, sharply. For spaces of strict negative type the clique-decomposition converse holds for all $s\ge2$, whereas for $\CAT$ and Ptolemaic spaces it holds if and only if $s\in\{2,3,4\}$; for $s=4$, a linear $6$-point Ptolemaic stability inequality keeps $\kappa_P$ at least $\frac1{30}$ below $4t$ on every non-$(2,2)$-bipartitionable graph. For Johnson graphs, $\kappa(J(n,k))=\kappa_P(J(n,k))$ equals the Goemans--Williamson bound $\SDP(J(n,k))$ if and only if $(n,\min(k,n-k))\notin\{(7,3),(8,4)\}$. We also give exact tripod gaps, a sharp ceiling and an approximation scheme for $\kappa_m$, strict separations and a complexity dichotomy for the relaxations, uniform gaps beyond Hilbert spaces, and, for graphs whose edges are replaced by paths of length $\ell\ge3$, a failure of negative type that establishes a conjecture of Campbell, Hendrey, Lund and Tompkins for graphs containing an isometric theta or an isometric subdivision of $K_4$ other than $K_4$.
\end{abstract}

\section{Introduction and Preliminaries}\label{sec:intro}

Let $G=(V,E)$ be a finite simple graph and let $d\colon V\times V\to\R_{\ge0}$ be a pseudometric on $V$ with distance matrix $D=(d(u,v))_{u,v\in V}$. Writing $\Delta_V:=\{\lambda\in\R_{\ge0}^V:\sum_{v\in V}\lambda_v=1\}$ for the probability simplex on $V$, define the \emph{capacity} of $d$ by
\[
\Cq(d)\;:=\;2\max_{\lambda\in\Delta_V}\lambda^{\mathsf T}D\lambda.
\]
Whenever $d$ is not identically zero, testing $\lambda=\frac12(\mathbf 1_{\{u\}}+\mathbf 1_{\{v\}})$ gives $d(u,v)\le\Cq(d)$ for all $u,v\in V$, so $\Cq(d)>0$ and the normalized edge sum $\sum_{e\in E}d(e)/\Cq(d)$ is positively homogeneous of degree~$0$.

A pseudometric $d$ on $V$ is \emph{Ptolemaic} if
\[
d(a,b)\,d(c,e)\;\le\;d(a,c)\,d(b,e)+d(a,e)\,d(b,c)\qquad\text{for all }a,b,c,e\in V,
\]
and is of \emph{negative type} if $\sum_{u,v\in V}w_uw_v\,d(u,v)\le0$ for every $w\in\R^V$ with $\sum_{v\in V}w_v=0$. A metric space $(Y,d_Y)$ has \emph{strict negative type} if $\sum_{x,y\in S}w_xw_y\,d_Y(x,y)<0$ for every finite $S\subset Y$ and every nonzero $w\in\R^S$ with $\sum_{x\in S}w_x=0$. By Foertsch--Lytchak--Schroeder~\cite{FLS07}, every $\CAT$ space is Ptolemaic.

For a class $\mathcal M$ of metric spaces or pseudometrics on $V$, let $\kappa_{\mathcal M}(G)$ denote the supremum of $\sum_{e\in E}d(e)/\Cq(d)$ over all nonzero pseudometrics $d$ induced by maps $V\to Y\in\mathcal M$ (or lying in $\mathcal M$); we set $\kappa_{\mathcal M}(G):=0$ when $|V|\le1$, where no nonzero pseudometric exists on $V$. Specifically, we write:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item $\kappa_m(G)$, $\kappa_P(G)$, and $\kappa_{P,\mathrm{neg}}(G)$ for all pseudometrics, all Ptolemaic pseudometrics, and all Ptolemaic pseudometrics of negative type on $V$;
\item $\kappa(G)$ and $\kappa_{\CAT,\mathrm{neg}}(G)$ for pseudometrics induced by maps into $\CAT$ spaces, and into $\CAT$ spaces whose induced pseudometric has negative type;
\item $\kappa_{\mathrm{tree}}(G)$, $\kappa_{\mathrm{Hilb}}(G)$, and $\kappa_{\HH}(G)$ for real trees, real Hilbert spaces, and real hyperbolic spaces $\HH^N$ ($N\ge2$, sectional curvature $-1$);
\item $\SDP(G):=\max\bigl\{\sum_{uv\in E}\frac{1-X_{uv}}2:X\in\R^{V\times V},\,X\succeq0,\,X_{vv}=1\ \forall v\in V\bigr\}$ for the Goemans--Williamson semidefinite relaxation of $\maxcut(G)$;
\item $L(G):=\max_{V=A\sqcup B\sqcup C}\omega\bigl(e(A,B),e(A,C),e(B,C)\bigr)$ for the three-block tripod invariant, where $\omega(x,y,z)$ is symmetric in $(x,y,z)\in\R_{\ge0}^3$ and defined for $x\ge y\ge z\ge0$ by
\[
\omega(x,y,z)\;:=\;\begin{cases}
\dfrac{(xy+yz+zx)^2}{4xyz} & \text{if }z>0\text{ and }(x+y)z>xy,\\[8pt]
x+y & \text{otherwise.}
\end{cases}
\]
\end{itemize}
By convention, $\maxcut(G)=\max_{V=A\sqcup B}e(A,B)$ corresponds to $z=0$ in $L(G)$.

These metric relaxations have attracted recent interest both as geometric relaxations of MAX-CUT and graph colouring and through their connection to the asymptotic rank of graph tensors~\cite{CVZ19} (see Section~\ref{sec:tensors}). For triangle decompositions ($s=3$), Lepiarz~\cite{Lepiarz26a,Lepiarz26b} and Grenfell~\cite{Grenfell26a} studied uniform and limiting Ptolemaic gaps and fractional obstruction packing for $3$-colouring obstructions, while Grenfell~\cite{Grenfell26b} studied asymptotic $\CAT$ edge sums on expanders. For $s=3$ and for odd $s$, the clique-decomposition converse, its failure for $\CAT$ and Ptolemaic spaces at odd $s\ge5$, the cubical complexes of Proposition~\ref{prop:cubical} and the strict inequality for $J(7,3)$ are in the author's paper~\cite[version~9, Theorems~8.23, 8.40, 8.46 and~8.50 and Proposition~8.44]{Tomar26}. The present paper treats all clique sizes $s\ge2$; the new cases here are the even sizes and the quantitative gaps. On the geometric side, we find aspect-ratio thresholds for $\CAT$, Hilbert, and negative-type embeddings, establish linear $6$-point Ptolemaic stability, and show that capacity-$1$ Ptolemaic pseudometrics of diameter~$1$ collapse to $\maxcut$. This six-point stability bound is the main input for the case $s=4$ of a phase transition between $s=4$ and $s\ge5$: for $K_4$-decomposed simple graphs, equality with $4t$ characterizes $(2,2)$-bipartitionability, the smallest non-$(2,2)$-bipartitionable examples have $t=7$, and all of them have a gap of at least $\frac1{30}$ (Theorem~\ref{thm:c4_30}); more generally, the gap is at least $\frac1{30}$ times a fractional packing number of obstructions, and approximating $\kappa$ or $\kappa_P$ is APX-hard. Finally, we study the Johnson graphs $J(n,k)$, where $\kappa$ and $\kappa_P$ match $\SDP$ except at $J(7,3)$ and $J(8,4)$ (for which we prove quantitative rational gaps), while strict negative type is controlled by combinatorial divisibility conditions and can be resolved for all $J(n,3)$. Section~\ref{sec:further} determines the exact minimum tripod gap for $K_4$-decompositions at every order $t\ge7$ and the limiting gap for real trees. It proves a uniform gap for $\kappa_{\mathrm{Hilb}}$ for every clique size $s\ge3$ and the gap $\frac16\nu_4^*$ for Hilbert configurations around a tight regular tetrahedron. For $\kappa_m$ it gives the sharp ceiling $2$ relative to $\maxcut$ and $\SDP$ and a polynomial-time approximation scheme. It ends with exact values on several named families. Section~\ref{sec:sep} compares the relaxations with each other and with $\SDP$: on $\overline{K_2}\vee(K_3\sqcup K_2)$ we show $L<\kappa\le\frac{509}{50}<\kappa_{P,\mathrm{neg}}$, we find $\CAT$ configurations above $\SDP$ on the complement of the Higman--Sims graph and on Paley graphs of non-square order $q\ge37$, and we show that $\kappa_{\mathrm{neg}}$ is computable in polynomial time while every invariant between $\maxcut$ and $\kappa_{L_1}$ is NP-hard to approximate. Section~\ref{sec:fw} proves circumsphere theorems for Fermat--Weber bodies and extends the uniform gap for $\kappa_{\mathrm{Hilb}}$ to hyperbolic spaces, metric trees, $L_p$ spaces with $1<p\le2$, snowflakes, and spheres.

We first record three basic inequalities that establish the hierarchy of invariants.

\begin{lemma}\label{lem:hierarchy}
For every finite simple graph $G=(V,E)$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\maxcut(G)\le L(G)\le\kappa_{\mathrm{tree}}(G),\,\kappa_{\mathrm{Hilb}}(G),\,\kappa_{\HH}(G)\le\kappa_{\CAT,\mathrm{neg}}(G)\le\kappa(G)\le\kappa_P(G)\le\kappa_m(G)$.
\item $\kappa_{\CAT,\mathrm{neg}}(G)\le\kappa_{P,\mathrm{neg}}(G)\le\SDP(G)$. If $E(G)$ partitions into $t\ge1$ cliques of size $s\ge2$, then both $\SDP(G)\le\frac{s^2}4t$ and $\kappa_m(G)\le\frac{s^2}4t$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~\textup{(1)}.} If $E=\emptyset$, every invariant in~(1) equals~$0$. Assume $E\ne\emptyset$, so $|V|\ge2$. Real trees, Hilbert spaces, and $\HH^N$ are $\CAT$~\cite{BH99} and have negative type by Lemma~\ref{lem:snt} below, and $\CAT$ spaces are Ptolemaic~\cite{FLS07}; this gives all inequalities to the right of $L(G)$. For $L(G)$, let $V=A\sqcup B\sqcup C$ have cross-edge counts $x=e(A,B)\ge y=e(A,C)\ge z=e(B,C)\ge0$ after permuting $A,B,C$. If $x=0$, then $\omega(x,y,z)=0\le\kappa_{\mathcal M}(G)$ trivially. If $x>0$ and $(x+y)z\le xy$, then both $A$ and $B\cup C$ are nonempty, so the two-point cut metric on $(A,B\cup C)$ is nonzero with $\Cq(d)=1$ and edge sum $x+y=\omega(x,y,z)$, realized in a metric tree, $\R$, and $\HH^2$. If $z>0$ and $(x+y)z>xy$, then the three numbers
\[
u_A:=(x+y)z-xy,\qquad u_B:=(x+z)y-xz,\qquad u_C:=(y+z)x-yz
\]
are strictly positive, with pairwise sums $u_A+u_B=2yz$, $u_A+u_C=2xz$, $u_B+u_C=2xy$ and total sum $H:=u_A+u_B+u_C=xy+yz+zx$. Set $\alpha_i:=1/u_i>0$ for $i\in\{A,B,C\}$ and define the three-point tripod metric $d(p_i,p_j)=\alpha_i+\alpha_j$ for $i\ne j$. It embeds isometrically into a $3$-star tree with leg lengths $\alpha_i$ and into $\R^2$ as a triangle of side lengths $\alpha_i+\alpha_j$, since strict triangle inequalities hold from $\alpha_i>0$; it is also approximated arbitrarily well by rescaled $\HH^2$ via $\varepsilon^{-1}d_{\HH^2}(\exp_o(\varepsilon p_i),\exp_o(\varepsilon p_j))\to\|p_i-p_j\|_2$ as $\varepsilon\to0^+$. For any $\lambda=(\lambda_A,\lambda_B,\lambda_C)\in\Delta_3$, putting $\lambda_i^*:=\frac12(1-u_i/H)>0$, which sums to~$1$, we have the exact sum-of-squares identity
\[
2\lambda^{\mathsf T}D\lambda \;=\; 4\sum_{i\in\{A,B,C\}}\alpha_i\lambda_i(1-\lambda_i) \;=\; \Bigl(\sum_i\alpha_i-\frac1H\Bigr)-4\sum_i\alpha_i(\lambda_i-\lambda_i^*)^2,
\]
so
\begin{align*}
\Cq(d)\;=\;\alpha_A+\alpha_B+\alpha_C-\frac1H
&=\;\frac{H(u_Au_B+u_Au_C+u_Bu_C)-u_Au_Bu_C}{Hu_Au_Bu_C}\\
&=\;\frac{(u_A+u_B)(u_A+u_C)(u_B+u_C)}{Hu_Au_Bu_C}\;=\;\frac{8x^2y^2z^2}{Hu_Au_Bu_C}.
\end{align*}
Meanwhile, $x(\alpha_A+\alpha_B)=\frac{x(u_A+u_B)}{u_Au_B}=\frac{2xyz}{u_Au_B}$ and cyclically, so
\[
\sum_{e\in E}d(e)\;=\;2xyz\Bigl(\frac1{u_Au_B}+\frac1{u_Au_C}+\frac1{u_Bu_C}\Bigr)\;=\;\frac{2xyz\,H}{u_Au_Bu_C},
\]
and dividing gives $\sum_{e\in E}d(e)/\Cq(d)=\frac{H^2}{4xyz}=\omega(x,y,z)$. Hence $L(G)\le\kappa_{\mathrm{tree}}(G),\kappa_{\mathrm{Hilb}}(G),\kappa_{\HH}(G)$.

\emph{Part~\textup{(2)}.} If $|V|\le1$, all three invariants in the first chain vanish. Otherwise, let $d$ be a nonzero negative-type pseudometric on $V$ scaled to $\Cq(d)=1$, and let $\lambda^*\in\Delta_V$ attain $2(\lambda^*)^{\mathsf T}D\lambda^*=1$. First-order optimality along $(1-\varepsilon)\lambda^*+\varepsilon\mathbf 1_{\{v\}}$ as $\varepsilon\to0^+$ gives $(D\lambda^*)_v\le\frac12$ for all $v\in V$, so $r_v:=1-2(D\lambda^*)_v\ge0$. Define $M\in\R^{V\times V}$ by
\[
M_{uv}\;:=\;1-2d(u,v)-r_u-r_v\;=\;2(D\lambda^*)_u+2(D\lambda^*)_v-1-2d(u,v).
\]
Then $(M\lambda^*)_u=2(D\lambda^*)_u+2(\lambda^*)^{\mathsf T}D\lambda^*-1-2(D\lambda^*)_u=0$ for every $u\in V$. Decomposing any $w\in\R^V$ as $w=s\lambda^*+z$ with $s=\sum_vw_v$ and $\sum_vz_v=0$ gives $w^{\mathsf T}Mw=z^{\mathsf T}Mz=-2z^{\mathsf T}Dz\ge0$ by negative type, so $M\succeq0$. Setting $X:=M+2\operatorname{diag}(r)$ yields $X\succeq0$, $X_{vv}=1-2r_v+2r_v=1$, and $\frac{1-X_{uv}}2=d(u,v)+\frac{r_u+r_v}2\ge d(u,v)$ for all $u\ne v$, so $\sum_Ed\le\SDP(G)$. Thus $\kappa_{\CAT,\mathrm{neg}}(G)\le\kappa_{P,\mathrm{neg}}(G)\le\SDP(G)$.

Now suppose $E(G)$ partitions into $t$ cliques $K_1,\dots,K_t$ of size $s\ge2$. For every pseudometric $d$ with $\Cq(d)=1$, testing $\mu_a=\frac1s\mathbf 1_{K_a}$ gives $\frac4{s^2}\sum_{E(K_a)}d=2\mu_a^{\mathsf T}D\mu_a\le1$, so $\sum_{E(K_a)}d\le\frac{s^2}4$ and summing over $a=1,\dots,t$ gives $\kappa_m(G)\le\frac{s^2}4t$. Likewise, for any $X\succeq0$ with unit diagonal, $0\le\mathbf 1_{K_a}^{\mathsf T}X\mathbf 1_{K_a}=s+2\sum_{E(K_a)}X_{uv}$ gives $\sum_{E(K_a)}\frac{1-X_{uv}}2\le\frac{s(s-1)}4+\frac s4=\frac{s^2}4$, so $\SDP(G)\le\frac{s^2}4t$.
\end{proof}

\paragraph{Organization.}
Section~\ref{sec:sqrt2} builds $\CAT$ cubical complexes from graphs in Proposition~\ref{prop:cubical} and uses finite $\ell_2$-products to prove the $\sqrt2$ aspect-ratio embedding threshold in Theorem~\ref{thm:sqrt2}. Section~\ref{sec:sixpt} develops the local Ptolemaic tools used throughout the paper: six-point linear stability and its equality cases (Theorem~\ref{thm:sixpt}), single-clique KKT bounds (Lemma~\ref{lem:ks_kkt}), and the collapse to $\maxcut$ at diameter~$1$ (Theorem~\ref{thm:diam1}). Section~\ref{sec:dichotomy} establishes the clique-decomposition equivalence for strict negative type in Theorem~\ref{thm:sntks}. Lemma~\ref{lem:girth4} and Proposition~\ref{prop:counterex} construct counterexamples for $s\ge5$ by embedding clique expansions of linear hypergraphs of girth at least~$4$ into $\CAT$ spaces, and Theorem~\ref{thm:dichotomy} combines them with the converse for $s=4$ (Theorem~\ref{thm:s4_conv}). Section~\ref{sec:s4} turns to quantitative $K_4$-decompositions. Theorem~\ref{thm:bowtie} gives stability for two $K_4$'s sharing one vertex, and Theorem~\ref{thm:uniform} the uniform gap and the fractional packing bound. Lemma~\ref{lem:deg2} and Theorem~\ref{thm:min_t7} treat $(2,2)$-bipartitions for $t\le6$ and the family $G_t$ for $t\ge7$, and Theorem~\ref{thm:apx} proves APX-hardness. In Section~\ref{sec:johnson} we apply these methods to Johnson graphs. Theorems~\ref{thm:polytabloid} and~\ref{thm:all_jnk}, with Lemma~\ref{lem:kjnk_kkt} and Proposition~\ref{prop:dom}, resolve $\kappa$ and $\kappa_P$ for every $J(n,k)$. Theorems~\ref{thm:divisibility}--\ref{thm:twoprime} and Proposition~\ref{prop:j104_j114} study modular obstructions to strict negative type. Lemma~\ref{lem:oddeven} and Theorem~\ref{thm:jn3} classify $J(n,3)$. Theorem~\ref{thm:j73_gap} establishes the rational gaps at $J(7,3)$ and $J(8,4)$, building on Lemma~\ref{lem:lk6_quant}, and Corollary~\ref{cor:j94} shows that at $J(9,4)$ the value $\SDP$ is attained by a Ptolemaic pseudometric of negative type. In Section~\ref{sec:further}, Theorem~\ref{thm:g4L} and Proposition~\ref{prop:census7} give the exact tripod gaps and the census at $t=7$. Theorems~\ref{thm:diam_quant} and~\ref{thm:tree_gap} prove quantitative diameter collapse and the limiting gap for real trees, and Theorem~\ref{thm:c4_30} the constant $\frac1{30}$. Theorems~\ref{thm:voronoi}--\ref{thm:hilb_rigid} concern Hilbertian stability, and Theorems~\ref{thm:ceiling2} and~\ref{thm:polya} the ceiling and approximation scheme for $\kappa_m$. Corollary~\ref{cor:expander_cat0} gives $\CAT$ bounds on $C_4$-free graphs and expanders, and Table~\ref{tab:families} lists exact values on named families. Section~\ref{sec:sep} begins with the seven-vertex separation, the Higman--Sims and Paley constructions, and the cube complexes $X_{\overline G}$. It then turns to the cut-cone relaxation, where we prove the $\frac98$ bound, the collapse on Gaussian graphs, and the complexity dichotomy. We close that section with Feige--Schechtman spheres, $\mathrm{PSL}(2,q)$, and cubic line graphs. In Section~\ref{sec:fw} we treat Fermat--Weber bodies in Hilbert and hyperbolic space, and then prove a transfer lemma that turns energy-distance rigidity into uniform gaps for all clique sizes. Section~\ref{sec:subdiv} shows that $G^{(\ell)}$ is not of negative type when $G$ contains an isometric theta (Theorem~\ref{thm:isotheta}) or an isometric subdivision of $K_4$ other than $K_4$ (Theorem~\ref{thm:k4sub}), and proposes a characterization of negative type for $G^{(\ell)}$ (Conjecture~\ref{conj:blocks}). Section~\ref{sec:tensors} records the implications for graph-tensor asymptotic rank and poses an open problem on the gap $4t-\kappa_P(G)$ for $K_4$-decompositions. Our proofs use finite exact-arithmetic certificates for one intermediate stability regime, for one upper bound on seven vertices, and for small-case checks.

\paragraph{Computational verification.}
The companion script \texttt{verify\_all.py} and rational certificate file \texttt{c6\_sos\_cert.json} check in exact rational arithmetic every finite certificate used in the computer-assisted steps: the Case~4 sum-of-squares and Handelman identity in Theorem~\ref{thm:sixpt}(3), the four bootstrap iterations in Theorem~\ref{thm:bowtie}(2), the enumeration of dual packings for $t\le6$ and the $L(F_7)$ dynamic program in Theorem~\ref{thm:min_t7}, the orbit tables in Proposition~\ref{prop:j104_j114}, and the $\mathrm{STS}(7)$ backtracking in Theorem~\ref{thm:j73_gap}. The results of Sections~\ref{sec:further}--\ref{sec:subdiv} are accompanied by write-ups and verifiers in the ancillary directory \texttt{anc/}, described at the beginning of Section~\ref{sec:further}.

\section{A \texorpdfstring{$\sqrt2$}{sqrt(2)} Aspect-Ratio Threshold for \texorpdfstring{$\CAT$}{CAT(0)} Embeddings}\label{sec:sqrt2}

We first establish the basic $\CAT$ cubical building block.

\begin{proposition}[{\cite[Proposition~8.44(1)]{Tomar26}}]\label{prop:cubical}
Let $H=(W,F)$ be a finite simple graph and $\rho>0$. Endow the finite cubical subcomplex
\[
K_H(\rho)\;:=\;\bigcup_{\substack{Q\subseteq W\\ Q\text{ independent in }H}}[0,\rho]^Q\;\subset\;[0,\rho]^W,
\]
where $[0,\rho]^Q=\{x\in[0,\rho]^W:x_w=0\text{ for all }w\notin Q\}$, with its induced Euclidean path metric $d_{K_H(\rho)}$. Then $(K_H(\rho),d_{K_H(\rho)})$ is a $\CAT$ space, and the points $\{\rho e_w:w\in W\}\subset K_H(\rho)$ satisfy
\[
d_{K_H(\rho)}(\rho e_u,\rho e_v)\;=\;\begin{cases}
2\rho & \text{if }uv\in F,\\
\rho\sqrt2 & \text{if }uv\notin F\quad(u\ne v).
\end{cases}
\]
\end{proposition}

\begin{proof}
As a finite subcomplex of $[0,\rho]^W$, $K_H(\rho)$ is a complete geodesic cubical complex~\cite[I.7.19]{BH99}. The radial homotopy $(x,t)\mapsto tx$ preserves each cube $[0,\rho]^Q$ and contracts $K_H(\rho)$ to~$0$, so $K_H(\rho)$ is connected and simply connected.

At any vertex $v_S=\rho\mathbf 1_S\in\{0,\rho\}^W\cap K_H(\rho)$ ($S\subseteq W$ independent in $H$), a face $F_{A,B}=\{x\in[0,\rho]^W:x_i=\rho\ (i\in A),\ x_j\in[0,\rho]\ (j\in B),\ x_k=0\ (k\notin A\cup B)\}$ ($A\cap B=\emptyset$, $A\cup B$ independent in $H$) contains $v_S$ iff $A\subseteq S\subseteq A\cup B$. Putting $B_1=S\setminus A\subseteq S$ and $B_2=B\setminus S\subseteq W\setminus S$, the directions leaving $v_S$ in $F_{A,B}$ are $\{-e_i:i\in B_1\}\sqcup\{+e_j:j\in B_2\}$, and $F_{A,B}\subseteq K_H(\rho)$ iff $S\cup B_2$ is independent in $H$. Hence the link $\Lk(v_S,K_H(\rho))$ is a simplicial complex on $U_-\sqcup U_+$, where $U_-=\{-e_i:i\in S\}$ and $U_+=\{+e_j:j\in W\setminus S,\ S\cup\{j\}\text{ independent in }H\}$, in which $U'=\{-e_i:i\in B_1\}\sqcup\{+e_j:j\in B_2\}\ne\emptyset$ spans a simplex iff $S\cup B_2$ is independent in $H$. If $U'$ is a clique in the $1$-skeleton of $\Lk(v_S,K_H(\rho))$, then $S$ is independent, no edge of $H$ joins $S$ to $B_2$ by definition of $U_+$, and no edge joins two vertices of $B_2$ since each pair spans a $1$-simplex; thus $S\cup B_2$ is independent and $U'$ spans a simplex. Every vertex link is a flag complex, so $(K_H(\rho),d_{K_H(\rho)})$ is $\CAT$ by Gromov's link condition~\cite[II.5.20]{BH99} and the Cartan--Hadamard theorem~\cite[II.4.1]{BH99}.

Let $u\ne v$ in $W$. If $uv\notin F$, the segment $[\rho e_u,\rho e_v]$ lies in $[0,\rho]^{\{u,v\}}\subseteq K_H(\rho)$ and has length $\rho\sqrt2$, while the $1$-Lipschitz inclusion $K_H(\rho)\hookrightarrow\R^W$ gives $d_{K_H(\rho)}(\rho e_u,\rho e_v)\ge\|\rho e_u-\rho e_v\|_2=\rho\sqrt2$. If $uv\in F$, the path $\rho e_u\to 0\to\rho e_v$ in $[0,\rho]^{\{u\}}\cup[0,\rho]^{\{v\}}\subseteq K_H(\rho)$ has length $2\rho$. Conversely, no independent set of $H$ contains both $u$ and $v$, so every $x\in K_H(\rho)$ satisfies $x_ux_v=0$. For any piecewise-linear path $\gamma\colon[0,1]\to K_H(\rho)$ from $\rho e_u$ to $\rho e_v$, the intermediate value theorem applied to $\gamma(t)_u-\gamma(t)_v$ gives $t_0\in[0,1]$ with $\gamma(t_0)_u=\gamma(t_0)_v=0$. Splitting $\gamma$ at $t_0$ and applying the $1$-Lipschitz projection $\pi_{uv}(x)=(x_u,x_v)$ to $\R^2$ gives $\operatorname{length}_{K_H(\rho)}(\gamma)\ge\|(0,0)-(\rho,0)\|_2+\|(0,\rho)-(0,0)\|_2=2\rho$. Taking the infimum over such paths~\cite[I.7.4]{BH99} yields $d_{K_H(\rho)}(\rho e_u,\rho e_v)=2\rho$.
\end{proof}

\begin{theorem}[The $\sqrt2$ aspect-ratio threshold]\label{thm:sqrt2}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $(V,d)$ be a finite nonzero pseudometric space, and set $d_{\min}:=\min\{d(u,v):d(u,v)>0\}$ and $d_{\max}:=\max_{u,v\in V}d(u,v)$. If
\[
d_{\max}\;\le\;\sqrt2\,d_{\min},
\]
then $d$ is induced by a map $\Phi\colon V\to\mathcal Y$ into a finite $\ell_2$-product $\mathcal Y$ of $\CAT$ cubical complexes and a Euclidean space; in particular, $\mathcal Y$ is $\CAT$, so $d$ is Ptolemaic. If $d$ is a metric, $\Phi$ is an isometric embedding.
\item \textbf{Sharpness.} For every $\alpha>\sqrt2$, there exists a $4$-point metric space of aspect ratio $d_{\max}/d_{\min}=\alpha$ that violates Ptolemy's inequality and therefore embeds isometrically into no $\CAT$ space.
\item For every even integer $n=2r\ge4$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item every $n$-point metric space with $d_{\max}/d_{\min}\le\sqrt{1+\frac2{n-2}}$ embeds isometrically into a Hilbert space, whereas for every $\alpha\in\bigl(\sqrt{1+\frac2{n-2}},\,2\bigr]$ there is an $n$-point metric space of aspect ratio $\alpha$ that embeds isometrically into no Hilbert space;
\item every $n$-point metric space with $d_{\max}/d_{\min}\le\frac n{n-2}$ is of negative type, whereas for every even $n\ge6$ and every $\alpha\in\bigl(\frac n{n-2},\,2\bigr]$ there is an $n$-point metric space of aspect ratio $\alpha$ that is not of negative type. For $n\ge8$ and $\alpha\in(\frac n{n-2},\sqrt2]$, such a space still embeds isometrically into a $\CAT$ space by part~\textup{(1)}.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Passing to the metric quotient $Q=V/{\sim}$ ($u\sim v\iff d(u,v)=0$, $|Q|\ge2$) preserves all positive distance values, so assume $(V,d)$ is a metric space with $|V|\ge2$. Let $0<\ell_1<\ell_2<\dots<\ell_p$ ($p\ge1$) be the distinct positive distances of $d$, so $\ell_1=d_{\min}$ and $\ell_p=d_{\max}\le\sqrt2\,\ell_1$. For each $r\in\{2,\dots,p\}$, let $H_r=(V,F_r)$ be the simple graph with $F_r:=\{\{u,v\}\subset V:d(u,v)\ge\ell_r\}$, and set $a_r:=\frac12(\ell_r^2-\ell_{r-1}^2)>0$ and $\rho_r:=\sqrt{a_r}>0$. Put $c:=2\ell_1^2-\ell_p^2\ge0$. Form the finite $\ell_2$-product
\[
\mathcal Y\;:=\;\Bigl(\prod_{r=2}^p K_{H_r}(\rho_r)\Bigr)\times\R^V,
\]
which is $\CAT$ by~\cite[II.1.15, II.1.16]{BH99} and Proposition~\ref{prop:cubical}; define $\Phi\colon V\to\mathcal Y$ by $\Phi(u):=(\rho_2 e_u,\dots,\rho_p e_u,\sqrt{c/2}\,e_u)$. For any distinct $u,v\in V$ with $d(u,v)=\ell_j$ ($1\le j\le p$), we have $\{u,v\}\in F_r$ for $2\le r\le j$ and $\{u,v\}\notin F_r$ for $j+1\le r\le p$, while $\|\sqrt{c/2}\,e_u-\sqrt{c/2}\,e_v\|_2^2=c$. Hence
\begin{align*}
d_{\mathcal Y}(\Phi(u),\Phi(v))^2
&=\;c+\sum_{r=2}^j 4a_r+\sum_{r=j+1}^p 2a_r\\
&=\;(2\ell_1^2-\ell_p^2)+(\ell_p^2-\ell_1^2)+(\ell_j^2-\ell_1^2)\;=\;\ell_j^2\;=\;d(u,v)^2,
\end{align*}
with empty sums vanishing when $j=1$ or $p=1$. Thus $\Phi$ is an isometric embedding.

\emph{Part~\textup{(2)}.} On $\{a,b,c,e\}$: if $\alpha\in(\sqrt2,2]$, set $d(a,b)=d(c,e)=\alpha$ and all other four distances equal to~$1$; all triangle inequalities hold since $1<\alpha\le2$, $d_{\max}/d_{\min}=\alpha$, and Ptolemy fails because $\alpha^2>1+1=2$. If $\alpha>2$, set $d(a,b)=d(c,e)=\alpha$, $d(a,c)=d(b,e)=1$, and $d(a,e)=d(b,c)=\alpha-1$; every triangle has sides $(1,\alpha-1,\alpha)$, $d_{\max}/d_{\min}=\alpha$, and Ptolemy fails because $\alpha^2>1+(\alpha-1)^2=\alpha^2-2\alpha+2$. By~\cite{FLS07}, neither space embeds in any $\CAT$ space.

\emph{Part~\textup{(3)}.} \emph{Sufficiency:} Scale an $n$-point metric space ($n=2r\ge4$) so $1\le d(u,v)\le\alpha$ for $u\ne v$, and let $w\in\R^V\setminus\{0\}$ satisfy $\sum_V w=0$. Put $A=\{u:w_u>0\}$ ($|A|=a\ge1$) and $B=\{v:w_v<0\}$ ($|B|=b\ge1$, $a+b\le 2r$), and rescale $w$ so $\sum_A w_u=\sum_B(-w_v)=1$. By Cauchy--Schwarz and AM--HM, $\sum_A w_u^2+\sum_B w_v^2\ge\frac1a+\frac1b\ge\frac4{a+b}\ge\frac2r$. Thus for $p\in\{1,2\}$,
\[
\sum_{u,v\in V}w_uw_v\,d(u,v)^p \;\le\; \alpha^p\Bigl(2-\sum_A w_u^2-\sum_B w_v^2\Bigr)-2 \;\le\; \frac{2(r-1)}r\,\alpha^p-2,
\]
which is $\le0$ whenever $\alpha^p\le\frac r{r-1}=\frac n{n-2}=1+\frac2{n-2}$. For $p=2$, Schoenberg's theorem~\cite{Schoenberg37} gives isometric embeddability in a Hilbert space; for $p=1$, this gives negative type directly by definition.

\emph{Sharpness:} Let $V=A\sqcup B$ with $|A|=|B|=r\ge2$ and $n=2r$. For $\alpha\in(1,2]$, define $d(u,v)=1$ between $A$ and $B$ and $d(u,v)=\alpha$ for distinct vertices in the same part, so every triangle has sides $(1,1,\alpha)$ or $(\alpha,\alpha,\alpha)$. Putting $w=\mathbf 1_A-\mathbf 1_B$, which satisfies $\sum_V w=0$, we obtain for $p\in\{1,2\}$
\[
\sum_{u,v\in V}w_uw_v\,d(u,v)^p \;=\; 2r(r-1)\alpha^p-2r^2 \;=\; 2r\bigl((r-1)\alpha^p-r\bigr).
\]
This sum is strictly positive whenever $\alpha>\sqrt{1+\frac2{n-2}}$ at $p=2$ for all $r\ge2$, ruling out Hilbert embeddability by~\cite{Schoenberg37}; it is also strictly positive whenever $\alpha>\frac n{n-2}$ at $p=1$ for all $r\ge3$, ruling out negative type, while $\frac n{n-2}\le\frac43<\sqrt2$ for $r\ge4$.
\end{proof}

\section{Linear \texorpdfstring{$6$-Point}{6-Point} Ptolemaic Stability, Single-\texorpdfstring{$K_s$}{Ks} KKT Bounds, and Diameter-\texorpdfstring{$1$}{1} Collapse}\label{sec:sixpt}

Let $(A\sqcup B,d)$ be a $6$-point Ptolemaic pseudometric with $A=\{a_1,a_2,a_3\}$ and $B=\{b_1,b_2,b_3\}$. Write
\[
D_{ik}:=d(a_i,b_k),\qquad S_{AA}:=\sum_{1\le i<j\le3}d(a_i,a_j),\qquad S_{BB}:=\sum_{1\le i<j\le3}d(b_i,b_j),\qquad S_{AB}:=\sum_{i,k=1}^3D_{ik},
\]
and for each $\pi\in S_3$, let $P_\pi:=\sum_{i=1}^3 D_{i,\pi(i)}$, $P_{\min}:=\min_{\pi\in S_3}P_\pi$, and $P_{\max}:=\max_{\pi\in S_3}P_\pi$.

\begin{theorem}[Six-point Ptolemaic stability]\label{thm:sixpt}
Let $(A\sqcup B,d)$ be any $6$-point Ptolemaic pseudometric, and relabel $B$ so that the identity permutation attains $P_{\min}=D_{11}+D_{22}+D_{33}$. For each $k\in\{1,2,3\}$ with $\{i,j\}=\{1,2,3\}\setminus\{k\}$, put
\[
u_k:=d(a_i,a_j),\qquad v_k:=d(b_i,b_j),\qquad A_k:=D_{ii}+D_{jj},\qquad B_k:=D_{ij}+D_{ji}.
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item We have
\begin{equation}\label{eq:sixpt-sqrt}
(S_{AB}-S_{AA}-S_{BB})+\sum_{k=1}^3\bigl(\sqrt{u_k}-\sqrt{v_k}\bigr)^2\;\ge\;(3-2\sqrt2)\,P_{\min}.
\end{equation}
The constant $3-2\sqrt2$ is sharp, attained with equality on the Ptolemaic $K_{3,3}$ metric $u_k=v_k=\sqrt2$, $D_{ij}=1$.
\item With the convention $0/0:=0$,
\begin{equation}\label{eq:sixpt-rat}
S_{AB}-S_{AA}-S_{BB}\;\ge\;P_{\min}-\sum_{k=1}^3\frac{A_k^2}{A_k+B_k}.
\end{equation}
In particular, $S_{AA}+S_{BB}\le S_{AB}$ always holds, and letting $c_1\ge c_2\ge c_3$ be the three odd permutation sums $\{D_{kk}+B_k:k=1,2,3\}$ ordered decreasingly, whenever $P_{\min}<c_2$ we have
\begin{equation}\label{eq:sixpt-c2}
S_{AB}-S_{AA}-S_{BB}\;\ge\;\min\!\Bigl(\frac{c_2-P_{\min}}{2(c_2+P_{\min})},\;\;1-\frac{P_{\min}}{P_{\min}+c_1}-\frac{P_{\min}}{P_{\min}+c_2}\Bigr)P_{\min}.
\end{equation}
Consequently, if $P_{\max}\le\frac12S_{AB}$ and $0<P_{\min}<\frac14S_{AB}$, then $S_{AB}>S_{AA}+S_{BB}$ strictly (even when $S_{AA}\ne S_{BB}$). Moreover, as $P_{\min}/S_{AB}\to0$ with $P_{\max}\le(\frac12+o(1))S_{AB}$,~\eqref{eq:sixpt-c2} gives $(S_{AB}-S_{AA}-S_{BB})/P_{\min}\ge\frac12-O(P_{\min}/S_{AB})$. This ratio $\frac12$ is sharp on the Ptolemaic family with $d(a_1,a_2)=2\varepsilon$, $d(b_1,b_2)=\varepsilon$, $d(a_i,b_j)=\varepsilon$ for $i,j\in\{1,2\}$, $d(a_3,b_3)=0$, and all remaining distances~$1$ ($\varepsilon\in(0,\frac12]$). If additionally $c_3=\Omega(S_{AB})$, then~\eqref{eq:sixpt-rat} gives $(S_{AB}-S_{AA}-S_{BB})/P_{\min}\ge 1-O(P_{\min}/S_{AB})$, sharp in the limit on a rotated planar equilateral triangle.
\item \textup{(Computer-assisted.)} We have
\begin{equation}\label{eq:sixpt-glob}
2\sqrt{S_{AA}S_{BB}}\;\le\;S_{AB}-(3-2\sqrt2)\,P_{\min},
\end{equation}
equivalently
\begin{equation}\label{eq:sixpt-glob-sq}
(S_{AB}-S_{AA}-S_{BB})+\bigl(\sqrt{S_{AA}}-\sqrt{S_{BB}}\bigr)^2\;\ge\;(3-2\sqrt2)\,P_{\min}.
\end{equation}
The constant $c_6^*=3-2\sqrt2$ is sharp: when $P_{\min}>0$, equality holds in~\eqref{eq:sixpt-glob} \emph{if and only if}, up to positive scaling, $D_{ij}=1$ for all $i,j\in\{1,2,3\}$ and there exists $t\in[\frac1{\sqrt2},\sqrt2]$ such that $u_1=u_2=u_3=\sqrt2\,t$ and $v_1=v_2=v_3=\sqrt2\,t^{-1}$. Every point in this $1$-parameter family is a genuine $6$-point Ptolemaic metric, interpolating between symmetric $K_{3,3}$ with $(u,v)=(\sqrt2,\sqrt2)$ at $t=1$ and the graph metric of the split graph $K_3\vee\overline{K_3}$ with $(u,v)=(2,1)$ at $t=\sqrt2$. In particular, if $S_{AA}=S_{BB}=\frac12S_{AB}$ then $P_{\min}=0$ (proved below without computer assistance; thus $d(a_i,b_{\pi(i)})=0$ for some $\pi\in S_3$ and all $i\in\{1,2,3\}$). Moreover, with no positivity assumption on $S_{AA}$ or $S_{BB}$,
\begin{equation}\label{eq:sixpt-divfree}
\begin{aligned}
P_{\min}&\;\le\;(3+2\sqrt2)(S_{AB}-S_{AA}-S_{BB})+\frac1{\sqrt{6\sqrt2-8}}\,|S_{AA}-S_{BB}|\\
&\;\le\;\frac{204}{35}(S_{AB}-S_{AA}-S_{BB})+\frac{36}{25}\,|S_{AA}-S_{BB}|,
\end{aligned}
\end{equation}
with strict final inequality whenever $(S_{AB}-S_{AA}-S_{BB})+|S_{AA}-S_{BB}|>0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Fix $k\in\{1,2,3\}$ and $\{i,j\}=\{1,2,3\}\setminus\{k\}$. Comparing the identity permutation to the transposition $(ij)$ gives $D_{ii}+D_{jj}+D_{kk}\le D_{ij}+D_{ji}+D_{kk}$, hence $0\le A_k\le B_k$. Ptolemy's inequality on $\{a_i,a_j,b_i,b_j\}$ and AM--GM give
\begin{equation}\label{eq:sixpt-ptol}
u_kv_k\;\le\;D_{ii}D_{jj}+D_{ij}D_{ji}\;\le\;\Bigl(\frac{A_k}2\Bigr)^2+\Bigl(\frac{B_k}2\Bigr)^2\;=\;\frac{A_k^2+B_k^2}4.
\end{equation}
Also $B_1+B_2+B_3=S_{AB}-P_{\min}$ and $A_1+A_2+A_3=2P_{\min}$.

\emph{Part~\textup{(1)}.} For any $0\le a\le b$ with $b>0$, $(a+b)-\sqrt{a^2+b^2}=\frac{2ab}{a+b+\sqrt{a^2+b^2}}\ge\frac{2ab}{(2+\sqrt2)b}=(2-\sqrt2)a$, so $\sqrt{a^2+b^2}\le b+(\sqrt2-1)a$ (also true at $a=b=0$). Taking square roots in~\eqref{eq:sixpt-ptol} with $a=A_k\le b=B_k$ and summing over $k=1,2,3$ gives
\[
2\sum_{k=1}^3\sqrt{u_kv_k}\;\le\;(S_{AB}-P_{\min})+2(\sqrt2-1)P_{\min}\;=\;S_{AB}-(3-2\sqrt2)P_{\min}.
\]
Using $S_{AA}+S_{BB}-2\sum_{k=1}^3\sqrt{u_kv_k}=\sum_{k=1}^3(\sqrt{u_k}-\sqrt{v_k})^2$ yields~\eqref{eq:sixpt-sqrt}. On $u_k=v_k=\sqrt2$, $D_{ij}=1$ (which is Ptolemaic: every $3+1$ quadruple has opposite-edge products $(\sqrt2,\sqrt2,\sqrt2)$ and every $2+2$ quadruple has products $(2,1,1)$), equality holds with $S_{AB}-S_{AA}-S_{BB}=9-6\sqrt2=(3-2\sqrt2)\cdot 3$.

\emph{Part~\textup{(2)}.} By the triangle inequality on $\{a_i,a_j,b_i\}$ and $\{a_i,a_j,b_j\}$, $u_k\le D_{ii}+D_{ji}$ and $u_k\le D_{ij}+D_{jj}$; adding gives $u_k\le\frac12(A_k+B_k)$, and symmetrically $v_k\le\frac12(A_k+B_k)$. If $A_k+B_k=0$ then $A_k=B_k=u_k=v_k=0$ and $u_k+v_k\le B_k+0$. Otherwise $A_k+B_k>0$, and multiplying $(\frac{A_k+B_k}2-u_k)(\frac{A_k+B_k}2-v_k)\ge0$ with~\eqref{eq:sixpt-ptol} yields
\[
\frac{A_k+B_k}2(u_k+v_k)\;\le\;\frac{(A_k+B_k)^2}4+u_kv_k\;\le\;\frac{(A_k+B_k)^2+A_k^2+B_k^2}4\;=\;\frac{A_k^2+A_kB_k+B_k^2}2,
\]
so $u_k+v_k\le B_k+\frac{A_k^2}{A_k+B_k}$. Summing over $k=1,2,3$ and subtracting from $S_{AB}=P_{\min}+B_1+B_2+B_3$ proves~\eqref{eq:sixpt-rat}. Since $A_k\le B_k$ gives $\frac{A_k^2}{A_k+B_k}\le\frac12A_k$,~\eqref{eq:sixpt-rat} immediately implies $S_{AB}-S_{AA}-S_{BB}\ge P_{\min}-\frac12\sum A_k=0$.

For~\eqref{eq:sixpt-c2}, simultaneously relabel $\{1,2,3\}$ in $A$ and $B$ (preserving $P_{\min}=D_{11}+D_{22}+D_{33}$) so that $c_1\ge c_2\ge c_3$, where $c_k:=D_{kk}+B_k$. Put $x:=D_{11}$, $y:=D_{22}$, $z:=D_{33}$ ($x+y+z=P_{\min}$). When $P_{\min}<c_2\le c_1$, we have $A_1=P_{\min}-x$, $B_1=c_1-x$, $A_1+B_1=P_{\min}+c_1-2x\ge c_1-P_{\min}>0$, and
\[
\frac{A_1}{A_1+B_1}\;=\;\frac{P_{\min}-x}{P_{\min}+c_1-2x}\;\le\;\frac{P_{\min}}{P_{\min}+c_1}\qquad\bigl(\text{as }x(P_{\min}-c_1)\le0\bigr).
\]
Identically $\frac{A_2}{A_2+B_2}\le\frac{P_{\min}}{P_{\min}+c_2}$, while $\frac{A_3^2}{A_3+B_3}\le\frac12A_3$. Substituting into~\eqref{eq:sixpt-rat} yields
\[
S_{AB}-S_{AA}-S_{BB}\;\ge\;x\Bigl(\frac12-\frac{P_{\min}}{P_{\min}+c_2}\Bigr)+y\Bigl(\frac12-\frac{P_{\min}}{P_{\min}+c_1}\Bigr)+z\Bigl(1-\frac{P_{\min}}{P_{\min}+c_1}-\frac{P_{\min}}{P_{\min}+c_2}\Bigr),
\]
and since $c_1\ge c_2$, taking the minimum over the three coefficients gives~\eqref{eq:sixpt-c2}. If $P_{\max}\le\frac12S_{AB}$, then $c_1+c_2+c_3=S_{AB}$ forces $c_1\ge\frac13S_{AB}$ and $c_2\ge\frac12(S_{AB}-c_1)\ge\frac14S_{AB}$; when $0<P_{\min}<\frac14S_{AB}$, both terms of~\eqref{eq:sixpt-c2} are strictly positive because $\frac{P_{\min}}{P_{\min}+c_1}+\frac{P_{\min}}{P_{\min}+c_2}<\frac37+\frac12<1$. As $P_{\min}/S_{AB}\to0$ with $P_{\max}\le(\frac12+o(1))S_{AB}$, we get $c_2\ge(\frac14-o(1))S_{AB}$, so~\eqref{eq:sixpt-c2} gives $\ge\frac12-O(P_{\min}/S_{AB})$; on the stated $\varepsilon$-family, $S_{AA}=2+2\varepsilon$, $S_{BB}=2+\varepsilon$, $S_{AB}=4+4\varepsilon$, $P_{\min}=2\varepsilon$, $P_{\max}=2+\varepsilon<\frac12S_{AB}$, and $(S_{AB}-S_{AA}-S_{BB})/P_{\min}=\frac12$. Finally, if $c_3\ge\gamma S_{AB}$ with $\gamma>0$, then $A_k+B_k\ge c_k-P_{\min}\ge\gamma S_{AB}-P_{\min}$ for all $k$, so~\eqref{eq:sixpt-rat} gives $\sum_k\frac{A_k^2}{A_k+B_k}\le\frac{2P_{\min}^2}{\gamma S_{AB}-P_{\min}}$ and hence ratio $\ge 1-O(P_{\min}/S_{AB})$. This limit is attained on a planar equilateral triangle $A$ of circumradius~$1$ and its rotation $B$ by $\theta\to0^+$, where $S_{AA}=S_{BB}=3\sqrt3$, $P_{\min}=3\theta+O(\theta^3)$, and $S_{AB}=6\sqrt3+3\theta+O(\theta^2)$.

\emph{Part~\textup{(3)}.} For each $k,\ell\in\{1,2,3\}$ with $\{i,j\}=[3]\setminus\{k\}$ and $\{i',j'\}=[3]\setminus\{\ell\}$, let $P_{k\ell}:=D_{ii'}D_{jj'}+D_{ij'}D_{ji'}$ be the $(k,\ell)$ $2\times 2$ permanent minor of~$D$. Ptolemy's inequality on $\{a_i,a_j,b_{i'},b_{j'}\}$ gives $u_kv_\ell\le P_{k\ell}$ for all $k,\ell$. We first record two matrix-permanent identities for any real $3\times 3$ matrix $D$ with entry sum $S:=S_{AB}$, row sums $r_i$, and column sums $c_j$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{Orthogonal permanent decomposition (Schur's lemma):} decompose $D=\frac S9J_3+R+C+Z$ orthogonally in $\R^{3\times3}$, where $R_{ij}:=\frac{r_i-S/3}3$, $C_{ij}:=\frac{c_j-S/3}3$, and $Z:=D-\frac S9J_3-R-C$ satisfies $Z\mathbf1=Z^{\mathsf T}\mathbf1=0$. Counting pairs $((i,i'),(j,j'))$ with $i\ne j$ and $i'\ne j'$ gives $2\sum_{k,\ell}P_{k\ell}=S^2-\sum_ir_i^2-\sum_jc_j^2+\|D\|_F^2$. Substituting $\|D\|_F^2=\frac{S^2}9+\|R\|_F^2+\|C\|_F^2+\|Z\|_F^2$, $\sum r_i^2=\frac{S^2}3+3\|R\|_F^2$, and $\sum c_j^2=\frac{S^2}3+3\|C\|_F^2$ yields $\sum_{k,\ell}P_{k\ell}=\frac29S^2-\|R\|_F^2-\|C\|_F^2+\frac12\|Z\|_F^2$. Moreover, $P_\pi-\frac S3=\sum_{i=1}^3Z_{i,\pi(i)}$ for every $\pi\in S_3$. Because $\sum_{j'\ne j}Z_{i'j'}=-Z_{i'j}$ and $\sum_{i'\ne i}Z_{i'j}=-Z_{ij}$, expanding $\sum_{\pi\in S_3}(\sum_iZ_{i,\pi(i)})^2=2\|Z\|_F^2+\sum_{i\ne i',j\ne j'}Z_{ij}Z_{i'j'}=3\|Z\|_F^2$ gives
\begin{equation}\label{eq:schur-perm}
\|Z\|_F^2\;=\;\frac13\sum_{\pi\in S_3}\Bigl(P_\pi-\frac S3\Bigr)^2,\qquad \sum_{k,\ell=1}^3P_{k\ell}\;=\;\frac29S^2-\|R\|_F^2-\|C\|_F^2+\frac16\sum_{\pi\in S_3}\Bigl(P_\pi-\frac S3\Bigr)^2.
\end{equation}
\item If $D\in\R_{\ge0}^{3\times3}$ is nonzero and $u,v\in\R_{\ge0}^3$ satisfy $u_kv_\ell\le P_{k\ell}$ for all $k,\ell$, then for each $1\le k<\ell\le3$ set $x:=u_kv_\ell\in[0,P_{k\ell}]$, $y:=u_\ell v_k\in[0,P_{\ell k}]$, and $M_{k\ell}:=\max(P_{k\ell},P_{\ell k})$. Since $xy=(u_kv_k)(u_\ell v_\ell)\le P_{kk}P_{\ell\ell}$, when $M_{k\ell}>0$ the inequality $(M_{k\ell}-x)(M_{k\ell}-y)\ge0$ yields $x+y\le M_{k\ell}+\frac{P_{kk}P_{\ell\ell}}{M_{k\ell}}=P_{k\ell}+P_{\ell k}-\frac{P_{k\ell}P_{\ell k}-P_{kk}P_{\ell\ell}}{M_{k\ell}}$; combining with $x+y\le P_{k\ell}+P_{\ell k}$ gives $u_kv_\ell+u_\ell v_k\le P_{k\ell}+P_{\ell k}-\frac{(P_{k\ell}P_{\ell k}-P_{kk}P_{\ell\ell})_+}{M_{k\ell}}$, which also holds with $0/0:=0$ when $M_{k\ell}=0$. By AM--GM, $P_{ab}=D_{ii'}D_{jj'}+D_{ij'}D_{ji'}\le\frac12(D_{ii'}^2+D_{jj'}^2+D_{ij'}^2+D_{ji'}^2)\le\frac12\|D\|_F^2$ for all $a,b\in\{1,2,3\}$. Because $(t)_+\ge0$ and $(t)_+\ge t$ for all $t\in\R$, we get $\frac{(P_{k\ell}P_{\ell k}-P_{kk}P_{\ell\ell})_+}{M_{k\ell}}\ge\frac2{\|D\|_F^2}(P_{k\ell}P_{\ell k}-P_{kk}P_{\ell\ell})$ in all cases (including $0\ge -\frac2{\|D\|_F^2}P_{kk}P_{\ell\ell}$ when $M_{k\ell}=0$). Summing $u_kv_k\le P_{kk}$ and the three off-diagonal pair bounds yields
\begin{equation}\label{eq:minor-ref}
S_{AA}S_{BB}\;\le\;\sum_{k,\ell=1}^3P_{k\ell}-\frac2{\|D\|_F^2}\sum_{1\le k<\ell\le3}(P_{k\ell}P_{\ell k}-P_{kk}P_{\ell\ell}).
\end{equation}
\end{itemize}

If $P_{\min}=0$,~\eqref{eq:sixpt-glob} reduces to $2\sqrt{S_{AA}S_{BB}}\le S_{AA}+S_{BB}\le S_{AB}$ from Part~(2). Assume now that $P_{\min}>0$, so $S_{AB}>0$, and rescale $d$ to $S_{AB}=2$. Put $m:=P_{\min}\in(0,\frac23]$ since $3P_{\min}\le P_{\mathrm{id}}+P_{(123)}+P_{(132)}=2$, $M:=P_{\max}$, $c_*:=3-2\sqrt2$, and $c_0:=\frac9{50}>c_*$, since $(\frac{141}{50})^2=\frac{19881}{2500}<8$. We prove $2\sqrt{S_{AA}S_{BB}}\le 2-c_0m<2-c_*m$ in Cases~1, 2, and~4, and $2\sqrt{S_{AA}S_{BB}}\le 2-c_*m$ with equality characterization in Case~3.

\emph{Case 1: $M\ge 1+\frac{c_0}2m$.} For any $\pi\in S_3$, summing $d(a_i,a_j)\le D_{i,\pi(k)}+D_{j,\pi(k)}$ over $\{i,j,k\}=\{1,2,3\}$ omits $P_\pi$ and gives $S_{AA}\le 2-P_\pi$; symmetrically $S_{BB}\le 2-P_\pi$. Choosing $P_\pi=M$ yields $2\sqrt{S_{AA}S_{BB}}\le S_{AA}+S_{BB}\le 4-2M\le 2-c_0m<2-c_*m$.

Assume henceforth that $M<1+\frac{c_0}2m=1+\frac9{100}m$.

\emph{Case 2: $0<m\le\frac3{10}$.} Put $d_k:=D_{kk}\ge0$ with $\sum d_k=m$, and let $\tau_1=(23),\tau_2=(13),\tau_3=(12)$ be the three odd permutations, which satisfy $\sum P_{\tau_k}=2$ and $m\le P_{\tau_k}<1+\frac9{100}m$. Then $A_k=m-d_k$ and $B_k=P_{\tau_k}-d_k$, so $A_k+B_k=(P_{\tau_k}-m)+2(m-d_k)$, and~\eqref{eq:sixpt-rat} gives $2-2\sqrt{S_{AA}S_{BB}}\ge 2-S_{AA}-S_{BB}\ge m-\sum_{k=1}^3 h_{P_{\tau_k}-m}(m-d_k)$, where $h_a(x):=\frac{x^2}{a+2x}$ for $x\in[0,m]$ and $a\ge0$. Since $h_a''(x)=\frac{2a^2}{(a+2x)^3}\ge0$ for $a>0$ and $h_0(x)=\frac x2$ is linear, the sum is convex on $\{d\in\R_{\ge0}^3:\sum d_k=m\}$ and maximized at a vertex $(m,0,0),(0,m,0),(0,0,m)$. Ordering $\{P_{\tau_k}\}$ as $c_1\ge c_2\ge c_3\ge m$ gives
\begin{equation}\label{eq:sixpt-conv}
\frac{2-S_{AA}-S_{BB}}m\;\ge\;1-\frac m{m+c_2}-\frac m{m+c_3}.
\end{equation}
Put $s:=c_2+c_3=2-c_1\ge 1-\frac9{100}m$; note that $s\ge 2m$ since $c_2\ge c_3\ge m$. The function $t\mapsto\frac m{m+t}+\frac m{m+s-t}$ is convex and symmetric on $[m,s/2]$ and decreasing in $s$, hence maximized at $t=m$ and $s=1-\frac9{100}m$:
\[
\frac{2-2\sqrt{S_{AA}S_{BB}}}m\;\ge\;1-\frac12-\frac m{1-\frac9{100}m}\;=\;\frac12-\frac{100m}{100-9m}\;\ge\;\frac12-\frac{300}{973}\;=\;\frac{373}{1946}\;>\;\frac9{50}\;>\;c_*.
\]

\emph{Case 3: $\frac{59}{100}\le m\le\frac23$.} Put $\delta:=\frac23-m\in[0,\frac{23}{300}]$. For each parity, the three permutation sums $x_1,x_2,x_3\ge m$ with $\sum x_i=2$ satisfy $y_i:=x_i-m\ge0$ and $\sum y_i=3\delta$, so $\sum(x_i-\frac23)^2=\sum(y_i-\delta)^2=\sum y_i^2-3\delta^2\le(3\delta)^2-3\delta^2=6\delta^2$. Summing over both parities and applying~\eqref{eq:schur-perm} gives $S_{AA}S_{BB}\le\sum_{k,\ell}P_{k\ell}\le\frac89-\|R\|_F^2-\|C\|_F^2+2\delta^2$. Since $2-c_*m=\frac{4\sqrt2}3+c_*\delta$,
\[
\frac{(2-c_*m)^2}4-S_{AA}S_{BB}\;\ge\;\|R\|_F^2+\|C\|_F^2+\frac{c_*^2}4\delta^2+2\delta\Bigl(\sqrt2-\frac43-\delta\Bigr)\;\ge\;0,
\]
as $\delta\le\frac{23}{300}$ satisfies $(\frac43+\delta)^2\le(\frac{423}{300})^2=\frac{178929}{90000}<2$. Thus $2\sqrt{S_{AA}S_{BB}}\le 2-c_*m$.

\emph{Case 4: $\frac3{10}\le m\le\frac{59}{100}$ \textup{(computer-assisted)}.} Consider the homogeneous degree-$4$ polynomial
\[
8\,\Psi(D)\;:=\;\|D\|_F^2\Bigl(\bigl(S-c_0P_{\mathrm{id}}\bigr)^2-4\sum_{k,\ell=1}^3P_{k\ell}\Bigr)+8\sum_{1\le k<\ell\le3}(P_{k\ell}P_{\ell k}-P_{kk}P_{\ell\ell}),
\]
which is invariant under the order-$12$ group $G_{12}=S_3\times\Z_2$ acting on $\R^{3\times3}$ by simultaneous row/column permutations and transposition. Let $\mathcal K\subset\R^{3\times3}$ be the $G_{12}$-invariant polyhedral cone defined by the $21$ linear inequalities $g_0,\dots,g_{20}\ge0$: namely $D_{ij}\ge0$, $P_\pi-P_{\mathrm{id}}\ge0$ and $\frac12S+\frac{c_0}2P_{\mathrm{id}}-P_\pi\ge0$ for $\pi\in S_3\setminus\{\mathrm{id}\}$, $P_{\mathrm{id}}-\frac3{20}S\ge0$, and $\frac{59}{200}S-P_{\mathrm{id}}\ge0$. The rational certificate \texttt{c6\_sos\_cert.json} provides a $G_{12}$-symmetric matrix $G_0\in\mathbb Q^{45\times 45}$, indexed by the $45$ degree-$2$ monomials $m_2(D)$, and $17$ positive rational weights $w_1,\dots,w_{17}\in\mathbb Q_{>0}$ on $4$-tuples $(a_r,b_r,c_r,d_r)\in\{0,\dots,20\}^4$ such that (a)~$G_0$ is strictly positive definite via its rational $LDL^{\mathsf T}$ factorization with all $45$ pivots exceeding $0.144$, and (b)~the polynomial identity
\[
8\,\Psi(D)\;\equiv\;m_2(D)^{\mathsf T}G_0\,m_2(D)+\sum_{r=1}^{17}w_r\cdot\frac1{12}\sum_{\gamma\in G_{12}}\bigl(g_{a_r}g_{b_r}g_{c_r}g_{d_r}\bigr)(\gamma D)
\]
holds identically across all $495$ degree-$4$ monomials with zero residual. Hence $8\,\Psi(D)\ge0$ on $\mathcal K$. Multiplying~\eqref{eq:minor-ref} by $4\|D\|_F^2>0$ yields $4\|D\|_F^2S_{AA}S_{BB}\le\|D\|_F^2(S-c_0P_{\mathrm{id}})^2-8\,\Psi(D)\le\|D\|_F^2(S-c_0P_{\mathrm{id}})^2$, so $2\sqrt{S_{AA}S_{BB}}\le S-c_0P_{\mathrm{id}}<S-c_*P_{\mathrm{id}}$. This proves~\eqref{eq:sixpt-glob} and~\eqref{eq:sixpt-glob-sq}.

\emph{Equality rigidity ($P_{\min}>0$):} Cases~1, 2, and~4 yield strict inequality since $c_0>c_*$. Equality therefore falls in Case~3 with $\|R\|_F=\|C\|_F=0$ and $\delta=0$, so $P_\pi=\frac23$ for all $\pi\in S_3$; hence $\|Z\|_F=0$ by~\eqref{eq:schur-perm} and $D=\frac29J_3$, or $D=J_3$ after scaling. Then $P_{k\ell}=2$ for all $k,\ell$, and equality $\sum_{k,\ell}u_kv_\ell=18=\sum_{k,\ell}P_{k\ell}$ forces $u_kv_\ell=2$ for all $k,\ell$, so $u_k=\sqrt2\,t$ and $v_\ell=\sqrt2\,t^{-1}$ for some $t>0$; the triangle bounds $u_k,v_\ell\le2$ force $t\in[\frac1{\sqrt2},\sqrt2]$. Conversely, every $t\in[\frac1{\sqrt2},\sqrt2]$ satisfies all triangle inequalities since $u,v\in[1,2]$ and all $15$ Ptolemy inequalities ($uv=2=1+1$ on $2+2$ quadruples, and $\sqrt2\,t^{\pm1}\cdot 1\le 2\sqrt2\,t^{\pm1}$ on $3+1$ and $1+3$ quadruples) and attains~\eqref{eq:sixpt-glob}.

\emph{Proof without computer assistance of $S_{AA}=S_{BB}=\frac12S_{AB}\implies P_{\min}=0$:} if $P_{\min}=m>0$ after rescaling to $S_{AB}=2$ and $S_{AA}=S_{BB}=1$, then~\eqref{eq:sixpt-rat} gives $0=S_{AB}-S_{AA}-S_{BB}\ge\sum_{k=1}^3\frac{A_k(B_k-A_k)}{2(A_k+B_k)}\ge0$, so for each $k$, either $A_k=0$ or $A_k=B_k$. If all $A_k>0$, then $2-m=\sum B_k=\sum A_k=2m$ implies $m=\frac23$, which lies in the purely analytic Case~3 where $2\sqrt{S_{AA}S_{BB}}\le 2-c_*m<2$, a contradiction. If instead some $A_k=0$, say $A_3=D_{11}+D_{22}=0$, then $D_{11}=D_{22}=0$ and $D_{33}=m$, so $A_1=B_1=m$. It follows that $u_1v_1\le D_{22}D_{33}+D_{23}D_{32}=D_{23}D_{32}\le\frac{B_1^2}4=\frac{m^2}4$ rather than $\frac{m^2}2$; combined with $u_1,v_1\le m$, this implies $u_1+v_1\le\frac54m<\frac32m=B_1+\frac{A_1^2}{A_1+B_1}$, contradicting equality in~\eqref{eq:sixpt-rat}.

\emph{Proof of~\eqref{eq:sixpt-divfree}:} put $E:=S_{AB}-S_{AA}-S_{BB}\ge0$ by~\eqref{eq:sixpt-rat} and $\Delta_{AB}:=|S_{AA}-S_{BB}|$. If $E\ge c_*P_{\min}$, then $P_{\min}\le\frac E{c_*}=(3+2\sqrt2)E$. If $E<c_*P_{\min}$, then $P_{\min}>0$, $S_{AB}\ge 3P_{\min}$, $S_{AA}+S_{BB}=S_{AB}-E>(3-c_*)P_{\min}$, and $\Delta_{AB}>0$ by~\eqref{eq:sixpt-glob-sq}; hence
\[
c_*P_{\min}-E\;\le\;(\sqrt{S_{AA}}-\sqrt{S_{BB}})^2\;=\;\frac{\Delta_{AB}^2}{(\sqrt{S_{AA}}+\sqrt{S_{BB}})^2}\;\le\;\frac{\Delta_{AB}^2}{S_{AA}+S_{BB}}\;<\;\frac{\Delta_{AB}^2}{(3-c_*)P_{\min}}.
\]
Multiplying by $P_{\min}$ and completing the square yields $c_*(P_{\min}-\frac E{2c_*})^2\le\frac{E^2}{4c_*}+\frac{\Delta_{AB}^2}{3-c_*}$, so
\[
P_{\min}\;\le\;\frac E{2c_*}+\sqrt{\frac{E^2}{4c_*^2}+\frac{\Delta_{AB}^2}{c_*(3-c_*)}}\;\le\;\frac E{c_*}+\frac{\Delta_{AB}}{\sqrt{c_*(3-c_*)}},
\]
where $\frac1{c_*}=3+2\sqrt2<\frac{204}{35}$ since $\sqrt2<\frac{99}{70}$, and $c_*(3-c_*)=6\sqrt2-8>\frac{82}{169}$ since $\sqrt2>\frac{239}{169}$; hence $\frac1{\sqrt{6\sqrt2-8}}<\frac{13}{\sqrt{82}}<\frac{36}{25}$, since $169\cdot 625<82\cdot 1296$.
\end{proof}

Next we record a single-clique KKT stability lemma valid for every clique size $s\ge2$. For a pseudometric $d$ on $V$ with $\Cq(d)\le1$ and an $s$-clique $Q\subseteq V$ ($s\ge2$), define its \emph{defect} $\delta_Q:=\frac{s^2}4-\sum_{E(Q)}d\ge0$ and $r_Q(w):=\sum_{u\in Q}d(u,w)$ ($w\in V$).

\begin{lemma}\label{lem:ks_kkt}
Let $s\ge2$, let $d$ be a pseudometric on $V$ with $\Cq(d)\le1$, and let $Q\subseteq V$ have $|Q|=s$ and defect $\delta_Q=\frac{s^2}4-\sum_{E(Q)}d\ge0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $w\in V$ and every $\delta_Q\ge0$, $r_Q(w)\le\frac s2+\sqrt{\delta_Q}$.
\item If $\delta_Q\le\frac14$, then for every $u\in Q$, $r_Q(u)\ge\frac s2-\sqrt{\delta_Q}$.
\item If $s=4$ and $\delta_Q\le\frac14$, then $|d(z_1,z_2)-d(z_3,z_4)|\le 2\sqrt{\delta_Q}$ for every pair of opposite edges $\{z_1,z_2\},\{z_3,z_4\}$ of~$Q$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\mu_Q=\frac1s\mathbf 1_Q$, so $2\mu_Q^{\mathsf T}D\mu_Q=\frac4{s^2}\sum_{E(Q)}d=1-\frac4{s^2}\delta_Q$.

\emph{Part~\textup{(1)}.} For $\delta_Q=0$, let $h\to0^+$ below. For $\delta_Q>0$, set $x:=\frac2s\sqrt{\delta_Q}>0$ and $h:=\frac x{1+x}\in(0,1)$, so that $\frac h{1-h}=x$. Testing $\lambda=(1-h)\mu_Q+h\mathbf 1_{\{w\}}\in\Delta_V$ in $2\lambda^{\mathsf T}D\lambda\le1$ gives $(1-h)^2(1-\frac4{s^2}\delta_Q)+\frac4sh(1-h)r_Q(w)\le1$; dividing by $\frac4sh(1-h)$ and using $\frac{1-(1-h)^2}{h(1-h)}=2+\frac h{1-h}$ yields
\[
r_Q(w)\;\le\;\frac s4\Bigl(2+x+\frac{4\delta_Q}{s^2x}\Bigr)\;=\;\frac s2+\sqrt{\delta_Q}.
\]

\emph{Part~\textup{(2)}.} For $\delta_Q=0$, summing (1) over $u\in Q$ forces $r_Q(u)=\frac s2$. For $0<\delta_Q\le\frac14$, put $x:=\frac2s\sqrt{\delta_Q}\in(0,\frac1s]$ and $h:=\frac x{1-x}\in(0,\frac1{s-1}]$, so that $\frac h{1+h}=x$. Then $\lambda=(1+h)\mu_Q-h\mathbf 1_{\{u\}}$ has coordinate $\frac{1-(s-1)h}s\ge0$ at $u$ and $\frac{1+h}s>0$ on $Q\setminus\{u\}$, so $\lambda\in\Delta_V$. Testing $\lambda$ in $2\lambda^{\mathsf T}D\lambda\le1$ gives $(1+h)^2(1-\frac4{s^2}\delta_Q)-\frac4sh(1+h)r_Q(u)\le1$; dividing by $\frac4sh(1+h)$ and using $\frac{(1+h)^2-1}{h(1+h)}=2-\frac h{1+h}$ yields $r_Q(u)\ge\frac s4(2-x-\frac{4\delta_Q}{s^2x})=\frac s2-\sqrt{\delta_Q}$.

\emph{Part~\textup{(3)}.} Expanding $2(d(z_1,z_2)-d(z_3,z_4))=r_Q(z_1)+r_Q(z_2)-r_Q(z_3)-r_Q(z_4)$ and applying (1)--(2) with $s=4$ gives $|d(z_1,z_2)-d(z_3,z_4)|\le 2\sqrt{\delta_Q}$.
\end{proof}

As an immediate consequence of Lemma~\ref{lem:ks_kkt}(1) at $s=2$ and multilinearity on $[0,1]^V$, any Ptolemaic pseudometric of capacity~$1$ attaining diameter~$1$ collapses to $\maxcut$ on every weighted graph.

\begin{theorem}\label{thm:diam1}
Let $G=(V,E)$ be a finite simple graph with edge weights $w_e\ge0$ ($e\in E$), and let $d$ be a Ptolemaic pseudometric on $V$ with $\Cq(d)=1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $\diam(V,d):=\max_{u,v\in V}d(u,v)=1$, then
\[
\sum_{e\in E}w_e\,d(e)\;\le\;\maxcut(G,w)\;:=\;\max_{\pi\colon V\to\{0,1\}}\sum_{uv\in E}w_{uv}\,|\pi(u)-\pi(v)|.
\]
\item More generally, if $\diam(V,d)=1-\eta$ with $\eta\in[0,1)$, then
\[
\sum_{e\in E}w_e\,d(e)\;\le\;\frac{\maxcut(G,w)+2\sqrt\eta\,\sum_{e\in E}w_e}{1-\eta}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Pick $z_0,z_1\in V$ with $d(z_0,z_1)=1-\eta>0$ ($\eta=0$ in part~(1)). Since $1-\eta>0$, we have $z_0\ne z_1$, so $Q=\{z_0,z_1\}$ is a $2$-clique of defect $\delta_Q=1-d(z_0,z_1)=\eta$. Lemma~\ref{lem:ks_kkt}(1) ($s=2$) gives $d(u,z_0)+d(u,z_1)\le 1+\sqrt\eta$ for every $u\in V$. Putting $t_u:=d(u,z_0)\in[0,1]$ yields $d(u,z_1)\le 1-t_u+\sqrt\eta$. For every edge $uv\in E$, Ptolemy's inequality on $\{u,v,z_0,z_1\}$, which holds trivially as an equality if $\{u,v\}\cap\{z_0,z_1\}\ne\emptyset$, gives
\[
(1-\eta)\,d(u,v)\;=\;d(z_0,z_1)\,d(u,v)\;\le\;t_u(1-t_v+\sqrt\eta)+t_v(1-t_u+\sqrt\eta)\;\le\;\bigl(t_u(1-t_v)+t_v(1-t_u)\bigr)+2\sqrt\eta.
\]
Multiplying by $w_{uv}\ge0$ and summing over $uv\in E$ gives
\[
(1-\eta)\sum_{uv\in E}w_{uv}\,d(u,v)\;\le\;\sum_{uv\in E}w_{uv}\bigl(t_u(1-t_v)+t_v(1-t_u)\bigr)+2\sqrt\eta\sum_{e\in E}w_e.
\]
Because $G$ is simple, no $t_u^2$ terms appear, so the first sum on the right is multilinear in each variable $t_u\in[0,1]$. Its maximum on $[0,1]^V$ is therefore attained at a Boolean corner $\pi\in\{0,1\}^V$, where $\pi_u(1-\pi_v)+\pi_v(1-\pi_u)=|\pi(u)-\pi(v)|$. Dividing by $1-\eta$ proves~(2), and setting $\eta=0$ yields~(1).
\end{proof}

\section{The Clique-Size Phase Transition}\label{sec:dichotomy}

We first prove that spaces of strict negative type satisfy the equality converse for \emph{every} clique size $s\ge2$.

\begin{lemma}\label{lem:snt}
Every real Hilbert space, every real hyperbolic space $\HH^N$ ($N\ge1$), and every real tree has strict negative type.
\end{lemma}

\begin{proof}
Let $S\subset Y$ be a finite set of distinct points ($|S|\ge2$) and $w\in\R^S$ satisfy $\sum_{x\in S}w_x=0$.

\emph{Hilbert spaces:} $S$ lies in an affine $\R^m$ ($1\le m\le|S|-1$). By Crofton's formula, $\|x-y\|_2=c_m\int_{S^{m-1}}\int_{-\infty}^{\infty}\mathbf 1_{H_{u,t}\text{ separates }x,y}\,dt\,d\sigma(u)$ ($c_m>0$, $H_{u,t}=\{z:\langle u,z\rangle=t\}$). Integrating $-\sum_{x,y}w_xw_y(\mathbf 1_A(x)\mathbf 1_{A^c}(y)+\mathbf 1_{A^c}(x)\mathbf 1_A(y))=2(\sum_{x\in A}w_x)^2$ yields
\[
-\sum_{x,y\in S}w_xw_y\|x-y\|_2\;=\;2c_m\int_{S^{m-1}}\int_{-\infty}^{\infty}\Bigl(\sum_{x\in S:\,\langle u,x\rangle\le t}w_x\Bigr)^2 dt\,d\sigma(u)\;\ge\;0.
\]
If this vanishes, the nonnegative inner integral vanishes for $\sigma$-almost every $u\in S^{m-1}$; since directions failing distinct projections form a finite union of great spheres of $\sigma$-measure~$0$, some $u\in S^{m-1}$ has both vanishing inner integral and distinct projections $t_1<\dots<t_{|S|}$ ($t_j=\langle u,x_j\rangle$). Setting $t_0:=-\infty$ and $t_{|S|+1}:=+\infty$ and comparing $t\in(t_{j-1},t_j)$ with $t\in(t_j,t_{j+1})$ forces $w_{x_j}=0$ for every $j$.

\emph{Hyperbolic spaces:} $S$ lies in a totally geodesic $\HH^m$ ($m\ge2$, since $\HH^1\cong\R$). Letting $\mu$ be the $\operatorname{Isom}(\HH^m)$-invariant Radon measure on the space $\mathcal H_m$ of totally geodesic hyperplanes normalized so hyperplanes meeting a unit segment have measure~$1$, geodesic additivity gives $d_{\HH^m}(x,y)=\mu(\{H\in\mathcal H_m:H\text{ separates }x,y\})$, so $-\sum_{x,y}w_xw_yd_{\HH^m}(x,y)=2\int_{\mathcal H_m}(\sum_{x\in H^+}w_x)^2d\mu(H)\ge0$. Since $\operatorname{Isom}(\HH^m)$ acts transitively on $\mathcal H_m$, $\mu$ has full support; hence vanishing forces $\sum_{x\in H^+}w_x=0$ for every hyperplane $H$ avoiding $S$. In the Klein ball model $\mathbb B^m\subset\R^m$, totally geodesic hyperplanes are affine slices $\{z\in\mathbb B^m:\langle u,z\rangle=t\}$, and the same projection argument forces $w=0$.

\emph{Real trees:} The convex hull of $S$ is a finite metric tree $T_S$ with positive edge lengths $\ell(e)>0$ and $S\subseteq V(T_S)$, every leaf of $T_S$ belonging to $S$. Since $d_T(x,y)=\sum_{e\in E(T_S)}\ell(e)\mathbf 1_{e\text{ separates }x,y}$, we have $-\sum_{x,y}w_xw_yd_T(x,y)=2\sum_{e\in E(T_S)}\ell(e)(\sum_{x\in C(e)}w_x)^2\ge0$. Vanishing forces $\sum_{x\in C(e)}w_x=0$ for every edge $e$; setting $w_v=0$ on $V(T_S)\setminus S$ and pruning leaves inductively forces $w=0$.
\end{proof}

\begin{theorem}\label{thm:sntks}
Let $G=(V,E)$ be a finite graph without isolated vertices whose edge set partitions into $t\ge1$ cliques $K_1,\dots,K_t$ of size $s\ge2$, and put $q:=\lfloor s/2\rfloor$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $f\colon V\to Y$ maps $V$ into a metric space $(Y,d_Y)$ of strict negative type and $d=f^*d_Y\ne0$ satisfies $\sum_Ed=\frac{s^2}4t\,\Cq(d)$, then all pushforward uniform measures $\tilde\mu_a=\frac1s\sum_{u\in K_a}\delta_{f(u)}$ ($1\le a\le t$) are equal. Writing $S=f(V)=\{p_1,\dots,p_r\}$ and $k_i=|K_a\cap f^{-1}(p_i)|$, the ordered profile $(k_1,\dots,k_r)$ is the same on every $K_a$ and satisfies $1\le k_i\le q$.
\item The following six statements are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $L(G)=\frac{s^2}4t$;
\item $\kappa_{\mathrm{tree}}(G)=\frac{s^2}4t$;
\item $\kappa_{\mathrm{Hilb}}(G)=\frac{s^2}4t$;
\item $\kappa_{\HH}(G)=\frac{s^2}4t$;
\item some map $\varphi\colon V\to\{1,\dots,r\}$ ($2\le r\le s$) gives every $K_a$ the same ordered profile $(k_1,\dots,k_r)$ with $1\le k_i\le q$;
\item some map $\pi\colon V\to\{1,2,3\}$ gives every $K_a$ the same balanced profile $(m_1,m_2,m_3)$ with $m_1+m_2+m_3=s$ and $0\le m_i\le q$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Scale $d_Y$ so $\Cq(d)=1$. Testing $\mu_a=\frac1s\mathbf 1_{K_a}$ forces $2\mu_a^{\mathsf T}D\mu_a=1$ for every $a$; first-order optimality along $(1-\varepsilon)\mu_a+\varepsilon\mu_b$ gives $\mu_a^{\mathsf T}D\mu_b\le\frac12$. For $w=\tilde\mu_a-\tilde\mu_b\in\R^S$, $\sum_Sw=0$ and $\sum_{x,y\in S}w_xw_yd_Y(x,y)=1-2\mu_a^{\mathsf T}D\mu_b\ge0$, so strict negative type forces $\tilde\mu_a=\tilde\mu_b$. Since $G$ has no isolated vertices, every $p\in S$ has common multiplicity $k_p\ge1$ with $\sum_Sk_p=s$. Lemma~\ref{lem:ks_kkt}(1)--(2) at $\delta_{K_a}=0$ gives $\frac s2=r_{K_a}(v)=\sum_{p'\ne p}k_{p'}d_Y(p,p')\le s-k_p$ for $v\in K_a\cap f^{-1}(p)$, whence $k_p\le\lfloor s/2\rfloor=q$.

\emph{Part~\textup{(2)}.} By Lemma~\ref{lem:hierarchy}(1), (i) implies (ii)--(iv). To see that each of (ii), (iii), (iv) implies (v), let $f^{(m)}\colon V\to Y_m$ induce $d^{(m)}\ne0$ with $\sum_Ed^{(m)}/\Cq(d^{(m)})\to\frac{s^2}4t$, and put $c_m=\Cq(d^{(m)})>0$, $\bar d^{(m)}=d^{(m)}/c_m\in[0,1]$. Passing to a subsequence, $\bar d^{(m)}\to\bar d$ with $\Cq(\bar d)=1$ and $\sum_E\bar d=\frac{s^2}4t$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item for real trees, the $0$-hyperbolic four-point condition passes to $\bar d$, so the metric quotient embeds isometrically into a finite metric tree~\cite{Buneman74};
\item for Hilbert spaces, $n=|V|$ points lie in $\R^{n-1}$, and translating $f^{(m)}(v_1)=0$ and scaling by $1/c_m$ inside $\overline B(0,1)$ yields a limit realizing $\bar d$ in $\R^{n-1}$;
\item for $\HH^{N_m}$, $n$ points map into $\HH^M$ ($M=\max(2,n-1)$) with $f^{(m)}(v_1)=o$, and passing to a subsequence $c_m\to c\in[0,\infty]$: if $c\in(0,\infty)$, a limit realizes $\bar d$ in $(\HH^M,c^{-1}d_{\HH^M})$; if $c=0$, $c_m^{-1}\exp_o^{-1}(f^{(m)}(v))\in\overline B(0,1)\subset\R^M$ yields a limit in $\R^M$; if $c=\infty$, Gromov hyperbolicity of $\HH^M$~\cite[III.H.1.22]{BH99} divided by $c_m$ makes $\bar d$ $0$-hyperbolic, hence realizable in a finite metric tree~\cite{Buneman74}.
\end{itemize}
In every case Lemma~\ref{lem:snt} and part~(1) yield~(v).

\emph{\textup{(v)}$\implies$\textup{(vi)}:} Order $q\ge k_1\ge\dots\ge k_r\ge1$ and place $k_1,\dots,k_r$ greedily into three bins of smallest current sum. If step $j$ first creates $s_1+k_j\ge q+1$ ($s_1\le s_2\le s_3$ before step $j$), then $k_j\le q$ implies $s_1\ge1$, so bin~$1$ already received some $k_i\ge k_j$, whence $s_1\ge k_j$. Since $2(q+1)\ge s+1$, we obtain $s+1\le 2(q+1)\le 2(s_1+k_j)\le 3s_1+k_j\le s_1+s_2+s_3+k_j\le s$, contradiction. Thus the final bin sums satisfy $0\le m_i\le q$.

\emph{\textup{(vi)}$\implies$\textup{(i)}:} Order $q\ge m_1\ge m_2\ge m_3\ge0$. The cross-class edge counts $(x,y,z)=(tm_1m_2,tm_1m_3,tm_2m_3)$ satisfy $(x+y)z-xy=t^2m_1m_2m_3(s-2m_1)\ge0$. If $m_1<s/2$, then $m_3>0$ and $\omega(x,y,z)=\frac{(t^2m_1m_2m_3s)^2}{4t^3(m_1m_2m_3)^2}=\frac{s^2}4t$. If $m_1=s/2$, then $s$ is even and $m_2+m_3=s/2$, and $\omega(x,y,z)=x+y=\frac{s^2}4t$ is attained already by $\maxcut$. By Lemma~\ref{lem:hierarchy}(2), $L(G)=\frac{s^2}4t$.
\end{proof}

We now turn to the $\CAT$ and Ptolemaic converses for $s\in\{2,3,4\}$ versus $s\ge5$. First, for $s=4$, a map $\pi\colon V\to\{0,1\}$ is a \emph{$(2,2)$-bipartition} of a $K_4$-decomposed graph $G$ if $|K_a\cap\pi^{-1}(0)|=|K_a\cap\pi^{-1}(1)|=2$ for every $K_a$.

\begin{theorem}\label{thm:s4_conv}
Let $G=(V,E)$ be a finite simple graph whose edge set partitions into $t\ge1$ cliques $K_1,\dots,K_t$ of size~$4$. The following five statements are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $G$ admits a $(2,2)$-bipartition;
\item $\maxcut(G)=4t$;
\item $L(G)=4t$;
\item $\kappa(G)=4t$;
\item $\kappa_P(G)=4t$.
\end{enumerate}
\end{theorem}

\begin{proof}
A $(2,2)$-bipartition cuts $4$ edges per clique, so (i)$\Rightarrow$(ii)$\Rightarrow$(iii)$\Rightarrow$(iv)$\Rightarrow$(v) by Lemma~\ref{lem:hierarchy}. Assume (v). By compactness of $\{d\text{ Ptolemaic on }V:\Cq(d)=1\}$, some $d$ with $\Cq(d)=1$ satisfies $\sum_Ed=4t$, so $\delta_{K_a}=0$ for every $a$. By Lemma~\ref{lem:ks_kkt}(1)--(2), $r_{K_a}(w)\le 2$ for all $w\in V$ with equality for $w\in K_a$. If distinct $K_a,K_b$ share a vertex $v$, they are edge-disjoint, so $A=K_a\setminus\{v\}$ and $B=K_b\setminus\{v\}$ are disjoint $3$-sets with $S_{AA}=4-r_{K_a}(v)=2$, $S_{BB}=2$, and $S_{AB}=\sum_{y\in B}(r_{K_a}(y)-d(v,y))\le 3\cdot 2-2=4$. By Theorem~\ref{thm:sixpt}(3), $P_{\min}(A,B)=0$, so $K_a$ and $K_b$ induce the same pushforward uniform measure on the metric quotient $Q=V/{\sim}$. On each edge-containing connected component $H$ of $G$, every clique induces the same pushforward measure on $Q_H=V(H)/{\sim}$, with multiplicities $k_x\ge1$, $\sum k_x=4$, and $2=\sum_{y\ne x}k_yd(x,y)\le 4-k_x$; hence $k_x\in\{1,2\}$ (in fact opposite-edge equality from Lemma~\ref{lem:ks_kkt}(3) rules out $(2,1,1)$). Partitioning $Q_H$ into two parts of total multiplicity~$2$ each gives a $(2,2)$-bipartition on $H$, hence on $G$.
\end{proof}

Next, we construct the counterexample for $s=5$ and, for all $s\ge7$, prove a lemma that realizes clique expansions of linear hypergraphs of girth at least~$4$ in $\CAT$ cubical complexes. A finite hypergraph $\mathcal H=(V,E_{\mathcal H})$ is \emph{linear} if $|e\cap e'|\le1$ for distinct $e,e'\in E_{\mathcal H}$, and has \emph{girth $\ge4$} if it is linear and has no $3$-cycle (equivalently, its bipartite vertex--hyperedge incidence graph has girth $\ge8$). Its \emph{clique expansion} $G(\mathcal H)$ is the simple graph on $V$ whose edges partition into the cliques $K_e$ ($e\in E_{\mathcal H}$).

\begin{lemma}\label{lem:girth4}
Let $\mathcal H=(V,E_{\mathcal H})$ be a finite nonempty linear $s$-uniform hypergraph of girth $\ge4$ without isolated vertices, with $s\ge7$ (and arbitrary vertex degrees $\deg_{\mathcal H}(v)\ge1$). Then the $\CAT$ cubical complex $K_{G(\mathcal H)}(\rho)$ with $\rho=\frac s{4(s-1)}$ (Proposition~\ref{prop:cubical}) realizes a metric $d$ on $V$ with $\Cq(d)=1$ and $\sum_{E(G(\mathcal H))}d=\frac{s^2}4|E_{\mathcal H}|$. Consequently,
\[
\kappa\bigl(G(\mathcal H)\bigr)\;=\;\kappa_P\bigl(G(\mathcal H)\bigr)\;=\;\frac{s^2}4\,|E_{\mathcal H}|.
\]
\end{lemma}

\begin{proof}
Put $d_2:=2\rho=\frac s{2(s-1)}$, $d_1:=\rho\sqrt2=\frac{d_2}{\sqrt2}$, $\alpha:=\frac{d_1}{d_2-d_1}=1+\sqrt2$, $\gamma:=\alpha+2=3+\sqrt2$, and $\Delta:=\max_{v\in V}\deg_{\mathcal H}(v)\ge1$. By Proposition~\ref{prop:cubical}, $K_{G(\mathcal H)}(\rho)$ induces the metric $d$ equal to $d_2$ on $E(G(\mathcal H))$ and $d_1$ on non-edges, so $\sum_{E(G(\mathcal H))}d=|E_{\mathcal H}|\binom s2 d_2=\frac{s^2}4|E_{\mathcal H}|$.

For any $\lambda\in\Delta_V$, put $y_e:=\sum_{v\in e}\lambda_v$. By linearity of $\mathcal H$, $\lambda^{\mathsf T}A_{G(\mathcal H)}\lambda=\sum_e y_e^2-\sum_v\deg_{\mathcal H}(v)\lambda_v^2$, so
\[
2\lambda^{\mathsf T}D\lambda\;=\;2d_1+2(d_2-d_1)\,f(\lambda),\qquad f(\lambda)\;:=\;\sum_{e\in E_{\mathcal H}}y_e^2-\sum_{v\in V}\bigl(\deg_{\mathcal H}(v)+\alpha\bigr)\lambda_v^2.
\]
On $\mu_{e_0}=\frac1s\mathbf 1_{e_0}$ the degree terms cancel identically: $f(\mu_{e_0})=1-\frac{1+\alpha}s=1-\frac{2+\sqrt2}s$, so $2\mu_{e_0}^{\mathsf T}D\mu_{e_0}=2d_2(1-\frac1s)=1$. It remains to show $M:=\max_{\lambda\in\Delta_V}f(\lambda)\le 1-\frac{2+\sqrt2}s$.

Let $\lambda^*\in\Delta_V$ attain $M=f(\lambda^*)$. First-order optimality gives $\sum_{e\ni v}y_e-(\deg_{\mathcal H}(v)+\alpha)\lambda_v^*\le M$ for all $v\in V$, with equality whenever $\lambda_v^*>0$. Pick $e_0\in E_{\mathcal H}$ maximizing $y_e$; since $\sum_e y_e=\sum_v\deg_{\mathcal H}(v)\lambda_v^*\ge1$, we have $y_{e_0}>0$. Let $v_1,\dots,v_d$ be the vertices of $e_0$ with $\lambda_{v_i}^*>0$, so $1\le d\le s$ and $\sum_{i=1}^d\lambda_{v_i}^*=y_{e_0}$. Summing the KKT equality over $i=1,\dots,d$ gives
\[
dM\;=\;dy_{e_0}+\sum_{i=1}^d\sum_{e\ni v_i,\,e\ne e_0}y_e-\sum_{i=1}^d\bigl(\deg_{\mathcal H}(v_i)+\alpha\bigr)\lambda_{v_i}^*.
\]
Because $\mathcal H$ is linear and has girth $\ge4$, the sets $e\setminus\{v_i\}$ ($1\le i\le d$, $e\ni v_i$, $e\ne e_0$) are pairwise disjoint and disjoint from $e_0$, so $\sum_{i=1}^d\sum_{e\ni v_i,\,e\ne e_0}y_e\le\sum_{i=1}^d(\deg_{\mathcal H}(v_i)-1)\lambda_{v_i}^*+(1-y_{e_0})$. Substituting cancels $\sum\deg_{\mathcal H}(v_i)\lambda_{v_i}^*$ identically:
\begin{equation}\label{eq:girth4}
dM\;\le\;(d-\gamma)y_{e_0}+1.
\end{equation}
If $d\ge5>\gamma$, then $y_{e_0}\le1$ gives $M\le 1-\frac{\gamma-1}d\le 1-\frac{2+\sqrt2}s$. If $1\le d\le 4<\gamma$, then for each $i$, $y_e\le y_{e_0}$ and $y_{e_0}-\lambda_{v_i}^*\ge0$ give $M\le\deg_{\mathcal H}(v_i)(y_{e_0}-\lambda_{v_i}^*)-\alpha\lambda_{v_i}^*\le\Delta(y_{e_0}-\lambda_{v_i}^*)-\alpha\lambda_{v_i}^*$; summing over $i=1,\dots,d$ yields $dM\le(\Delta(d-1)-\alpha)y_{e_0}$. If $\Delta(d-1)\le\alpha$, which includes $d=1$, then $M\le0<1-\frac{2+\sqrt2}s$. Otherwise $d\in\{2,3,4\}$ and $y_{e_0}\ge\frac{dM}{\Delta(d-1)-\alpha}$; since $\gamma-d=\alpha+2-d>0$, substituting into~\eqref{eq:girth4} yields
\[
M\;\le\;\frac{\Delta(d-1)-\alpha}{d(\Delta(d-1)+2-d)}\;<\;\frac1d\;\le\;\frac12\;<\;1-\frac{2+\sqrt2}s,
\]
since $-\alpha=-(1+\sqrt2)<-2\le 2-d$ and $s\ge7>4+2\sqrt2$. Hence $\Cq(d)=1$.
\end{proof}

\begin{proposition}\label{prop:counterex}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{($s=5$):} There is an explicit connected triangle-free $5$-regular graph $X_5$ on $t_5=76$ vertices whose line graph $G_5:=\Lambda(X_5)$ ($76$ cliques of size $5$) satisfies $L(G_5),\kappa_{\mathrm{tree}}(G_5),\kappa_{\mathrm{Hilb}}(G_5),\kappa_{\HH}(G_5)<\frac{25}4\cdot 76=475=\kappa(G_5)=\kappa_P(G_5)$.
\item \textbf{(Every integer $s\ge7$):} For every integer $s\ge7$ (even or odd), there is a connected $K_s$-decomposed graph $G_s$ ($t_s$ cliques of size~$s$) satisfying $L(G_s),\kappa_{\mathrm{tree}}(G_s),\kappa_{\mathrm{Hilb}}(G_s),\kappa_{\HH}(G_s)<\frac{s^2}4t_s=\kappa(G_s)=\kappa_P(G_s)$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part~\textup{(1)}.} Start from the balanced blow-up of $C_5$ with classes $V_c=\{(c,i):i\in\Z_3\}$ ($c\in\Z_5$), which is $6$-regular and triangle-free on $15$ vertices, and delete the edges $(0,i)\text{--}(1,i)$ and $(2,i)\text{--}(3,i)$ for $i\in\{0,1\}$, $(1,2)\text{--}(2,2)$ and $(3,2)\text{--}(4,2)$, and $(4,0)\text{--}(0,1)$, $(4,1)\text{--}(0,2)$. Then $(0,1)$ loses two edges and every other vertex loses one. The result is a connected triangle-free simple graph $B_5$ on $15$ vertices with degree~$4$ at $(0,1)$ and degree~$5$ elsewhere. Join a new vertex $v_0$ to the unique degree-$4$ vertex of each of five disjoint copies $B_5^{(1)},\dots,B_5^{(5)}$ by bridges $e_1,\dots,e_5$ to obtain a connected triangle-free $5$-regular graph $X_5$ on $t_5=76$ vertices.

If $G_5=\Lambda(X_5)$ admitted a balanced $3$-profile $(m_1,m_2,m_3)$ with $m_1+m_2+m_3=5$ and $0\le m_i\le2$, then some $m_i$ would be odd and hence equal to~$1$. That colour class would form a $1$-factor $H\subseteq X_5$; in each odd component $B_5^{(j)}$ of order~$15$, the sum of $H$-degrees would be odd, which would force all five bridges $e_1,\dots,e_5$ into $H$ and make $\deg_H(v_0)=5>1$, impossible. Thus Theorem~\ref{thm:sntks}(2) gives $L,\kappa_{\mathrm{tree}},\kappa_{\mathrm{Hilb}},\kappa_{\HH}(G_5)<475$.

For $\kappa(G_5)=475$, take $K_{G_5}(\rho)$ with $\rho=\frac5{16}$ by Proposition~\ref{prop:cubical}, so $d_2=\frac58$, $d_1=\frac5{8\sqrt2}$, and $\beta:=2+\frac1{\sqrt2-1}=3+\sqrt2<5$. For any $\lambda\in\Delta_{E(X_5)}$ with $y_v=\sum_{e\ni v}\lambda_e$, we have $\sum_vy_v=2$ and $2\lambda^{\mathsf T}D\lambda=2d_1+2(d_2-d_1)f(\lambda)$, where $f(\lambda):=\sum_{v\in V(X_5)}y_v^2-\beta\sum_{e\in E(X_5)}\lambda_e^2$. Let $\lambda^*$ attain $M=\max_{\Delta}f$, pick $v^*$ maximizing $y_v$, and let $f_1=v^*u_1,\dots,f_d=v^*u_d$ ($1\le d\le 5$) have $\lambda_{f_i}^*>0$. Because $X_5$ is triangle-free, $u_1,\dots,u_d$ is an independent set, so $\sum_{i=1}^dy_{u_i}\le1$; summing the KKT equations $M=y_{v^*}+y_{u_i}-\beta\lambda_{f_i}^*$ therefore gives $dM\le(d-\beta)y_{v^*}+1$. If $d\ge\beta$, then $M\le 1-\frac{\beta-1}d\le 1-\frac{\beta-1}5$. If $d<\beta$, then $y_{u_i}\le y_{v^*}$ gives $dM\le(2d-\beta)y_{v^*}$; when $2d\le\beta$ we get $M\le0$, while otherwise substituting $y_{v^*}\ge\frac{dM}{2d-\beta}$ into $dM\le(d-\beta)y_{v^*}+1$ gives $M\le\frac{2d-\beta}{d^2}=\frac1\beta-\frac{(\beta-d)^2}{\beta d^2}\le\frac1\beta=1-\frac{\beta-1}\beta\le 1-\frac{\beta-1}5$. Thus $\Cq(d)=1$, attained on any vertex star, and $\sum_{E(G_5)}d=76\cdot\binom52\cdot\frac58=475$.

\emph{Part~\textup{(2)}.} Write $s=2^au$ with $a\ge0$ and $u\ge1$ odd, and pick a positive multiple $b$ of $\varphi(u)$ with $q:=2^b\ge s$. Equip $\F_q^4$ with the nondegenerate alternating form $\omega(x,y)=x_1y_2+x_2y_1+x_3y_4+x_4y_3$, and let $W(q)$ be the bipartite incidence graph between $1$-spaces (points) and totally isotropic $2$-spaces (lines) of $\F_q^4$. Then $W(q)$ is $(q+1)$-regular with $t_s:=(q+1)(q^2+1)$ points and $t_s$ lines, linear, and has girth $\ge8$: three mutually intersecting lines forming a $3$-cycle would span a $3$-dimensional totally isotropic subspace $U\subseteq U^\perp$, contradicting $2\dim U\le 4$. Since $q=2^b$ is even, $t_s$ is odd and hence coprime to $2^a$; by Euler's theorem, $q\equiv1\pmod u$ gives $t_s\equiv 4\pmod u$, which is coprime to odd $u$, so $\gcd(t_s,s)=1$.

By K\"onig's line-colouring theorem~\cite{Konig16}, $W(q)$ decomposes into $q+1$ perfect matchings; retaining $s\le q$ matchings yields an $s$-regular $s$-uniform linear hypergraph $\mathcal H_s^{(0)}$ of girth $\ge4$ with $t_s$ hyperedges. Identifying one vertex from each connected component of $\mathcal H_s^{(0)}$ into a single cut-vertex produces a \emph{connected} linear $s$-uniform hypergraph $\mathcal H_s$ of girth $\ge4$ with $t_s$ hyperedges and $s\mid\deg_{\mathcal H_s}(v)$ for every $v$. Put $G_s:=G(\mathcal H_s)$. By Lemma~\ref{lem:girth4}, $\kappa(G_s)=\kappa_P(G_s)=\frac{s^2}4t_s$. Any balanced $3$-profile $(m_1,m_2,m_3)$ would satisfy $t_sm_c=\sum_{v\in\pi^{-1}(c)}\deg_{\mathcal H_s}(v)\equiv0\pmod s$; since $\gcd(t_s,s)=1$, this forces $s\mid m_c$, contradicting $0\le m_c\le\lfloor s/2\rfloor<s$ and $\sum m_c=s$. By Theorem~\ref{thm:sntks}(2), $L,\kappa_{\mathrm{tree}},\kappa_{\mathrm{Hilb}},\kappa_{\HH}(G_s)<\frac{s^2}4t_s$.
\end{proof}

\begin{theorem}[Clique-size phase transition]\label{thm:dichotomy}
Let $s\ge2$ be an integer. The following three statements are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $s\in\{2,3,4\}$;
\item for every finite simple graph $G$ whose edge set partitions into $t\ge1$ cliques of size $s$, $\kappa(G)=\frac{s^2}4t$ implies $L(G)=\frac{s^2}4t$;
\item for every finite simple graph $G$ whose edge set partitions into $t\ge1$ cliques of size $s$, $\kappa_P(G)=\frac{s^2}4t$ implies $L(G)=\frac{s^2}4t$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $L(G)\le\kappa(G)\le\kappa_P(G)\le\frac{s^2}4t$, (3) implies (2).

\emph{\textup{(1)}$\implies$\textup{(3)}:}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item $s=2$: by compactness, some pseudometric $d$ with $\Cq(d)=1$ has $d(u,v)=1$ on every edge $uv\in E$. By Lemma~\ref{lem:ks_kkt}(1) at $s=2$ and $\delta=0$, we have $d(w,u)+d(w,v)\le1$ for every $uv\in E$ and $w\in V$, so $d(w,u)+d(w,v)=1$ by the triangle inequality. Taking $w=v_0$ along any odd cycle $v_0,v_1,\dots,v_{2k}$ forces $d(v_0,v_j)=j\bmod2$ inductively, contradicting $d(v_0,v_{2k})=1$. Thus $G$ is bipartite and $L(G)=\maxcut(G)=|E|$.
\item $s=3$: by compactness, some Ptolemaic $d$ with $\Cq(d)=1$ has $\delta_{K_a}=0$ for every triangle $K_a$. By Lemma~\ref{lem:ks_kkt}(1)--(2) at $s=3$, we have $r_{K_a}(u)=\frac32$ for every $u\in K_a$, so every edge of every triangle $K_a$ has length $\frac34$. If two triangles $K_1=\{v,x_1,x_2\}$ and $K_2=\{v,y_1,y_2\}$ share $v$, testing $\lambda=\frac12(\mu_{K_1}+\mu_{K_2})$ gives $r_{K_1}(v)+r_{K_2}(v)+S_{AB}\le\frac92$, so $S_{AB}:=d(x_1,y_1)+d(x_2,y_2)+d(x_1,y_2)+d(x_2,y_1)\le\frac32$. Writing $A=d(x_1,y_1)+d(x_2,y_2)$ and $B=d(x_1,y_2)+d(x_2,y_1)$, Ptolemy on $\{x_1,x_2,y_1,y_2\}$ and AM--GM give
\begin{align*}
\frac9{16}\;=\;d(x_1,x_2)\,d(y_1,y_2)
&\;\le\;d(x_1,y_1)\,d(x_2,y_2)+d(x_1,y_2)\,d(x_2,y_1)\\
&\;\le\;\frac{A^2+B^2}4\;\le\;\frac{(A+B)^2}4\;\le\;\frac9{16}.
\end{align*}
Equality forces $AB=0$, so $A=0$ or $B=0$, meaning $K_1$ and $K_2$ map onto the same three points of the metric quotient $V/{\sim}$. Thus every edge-containing connected component maps into $3$ points with every triangle spanning all~$3$. Colouring any isolated vertices arbitrarily yields a proper $3$-colouring of $G$ with cross-class edge counts $(t,t,t)$, and hence $L(G)\ge\omega(t,t,t)=\frac94t$.
\item $s=4$: Theorem~\ref{thm:s4_conv}.
\end{itemize}

\emph{\textup{(2)}$\implies$\textup{(1)}:} We have connected $K_s$-decomposed counterexamples with $L(G)<\frac{s^2}4t=\kappa(G)=\kappa_P(G)$ for every $s\ge5$: $G_5=\Lambda(X_5)$ at $s=5$ (Proposition~\ref{prop:counterex}(1)), $J(8,3)$ at $s=6$ (Theorem~\ref{thm:twoprime} below with $q=2,p=3$), and $G_s$ for all $s\ge7$ (Proposition~\ref{prop:counterex}(2)).
\end{proof}

\section{\texorpdfstring{$K_4$}{K4}-Decompositions}\label{sec:s4}

Throughout this section, let $G=(V,E)$ be a finite simple graph whose edges partition into $t\ge1$ cliques $\mathcal K=\{K_1,\dots,K_t\}$ of size~$4$, and let $d$ be a Ptolemaic pseudometric on $V$ with $\Cq(d)\le1$.

\begin{theorem}\label{thm:bowtie}
Let $K_1=\{v,x_1,x_2,x_3\}$ and $K_2=\{v,y_1,y_2,y_3\}$ be two $4$-element subsets of $(V,d)$ sharing a single vertex $v$, so that $A:=K_1\setminus\{v\}$ and $B:=K_2\setminus\{v\}$ are disjoint, and put $\delta_1:=\delta_{K_1}$, $\delta_2:=\delta_{K_2}$, $\delta:=\delta_1+\delta_2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Computer-assisted.)} For all $\delta\ge0$, $P_{\min}(A,B)\le\frac{11}4(3+2\sqrt2)(\delta_1+\delta_2)\le\frac{561}{35}(\delta_1+\delta_2)\le\frac{81}5(\delta_1+\delta_2)$, with strict final two inequalities for $\delta>0$.
\item \textup{(Computer-assisted.)} If $\delta\le\frac1{44}$, then $P_{\min}(A,B)\le\frac92(\delta_1+\delta_2)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Testing $\lambda=\frac12(\mu_{K_1}+\mu_{K_2})$ in $2\lambda^{\mathsf T}D\lambda\le1$ gives $1\ge\frac14(1-\frac{\delta_1}4)+\frac14(1-\frac{\delta_2}4)+\frac{r_{K_1}(v)+r_{K_2}(v)+S_{AB}}{16}$, so $r_{K_1}(v)+r_{K_2}(v)+S_{AB}\le 8+\delta$. Subtracting $S_{AA}+r_{K_1}(v)=4-\delta_1$ and $S_{BB}+r_{K_2}(v)=4-\delta_2$ yields
\begin{equation}\label{eq:bowtie-lin}
S_{AB}-S_{AA}-S_{BB}\;\le\;2\delta.
\end{equation}

\emph{Part~\textup{(1)}.} If $\delta>\frac14$, then $d\le1$ gives $P_{\min}(A,B)\le 3<12\delta<\frac{11}4(3+2\sqrt2)\delta$. Assume $\delta\le\frac14$. By Lemma~\ref{lem:ks_kkt}(1)--(2) at $s=4$, we have $|r_{K_1}(v)-2|\le\sqrt{\delta_1}$ and $|r_{K_2}(v)-2|\le\sqrt{\delta_2}$, so
\begin{equation}\label{eq:bowtie-saa}
S_{AA}\in\bigl[2-\delta_1-\sqrt{\delta_1},\,2-\delta_1+\sqrt{\delta_1}\bigr],\qquad S_{BB}\in\bigl[2-\delta_2-\sqrt{\delta_2},\,2-\delta_2+\sqrt{\delta_2}\bigr].
\end{equation}
Hence $S_{AA},S_{BB}\ge 2-\frac14-\frac12=\frac54$, and by Cauchy--Schwarz,
\begin{equation}\label{eq:bowtie-diff}
|S_{AA}-S_{BB}|\;\le\;\sqrt{\delta_1}+\sqrt{\delta_2}+|\delta_1-\delta_2|\;\le\;\sqrt{2\delta}+\delta\;=\;(\sqrt2+\sqrt\delta)\sqrt\delta.
\end{equation}
Since $\delta\le\frac14$ and $\sqrt2<\frac{142}{100}$ as $142^2=20164>20000$, we have $(\sqrt2+\frac12)^2=\frac94+\sqrt2<\frac{367}{100}$, so
\[
(\sqrt{S_{AA}}-\sqrt{S_{BB}})^2\;=\;\frac{(S_{AA}-S_{BB})^2}{(\sqrt{S_{AA}}+\sqrt{S_{BB}})^2}\;\le\;\frac{(S_{AA}-S_{BB})^2}5\;\le\;\frac{367}{500}\delta\;\le\;\frac34\delta.
\]
Combining this with~\eqref{eq:bowtie-lin} and~\eqref{eq:sixpt-glob-sq} gives $(3-2\sqrt2)P_{\min}(A,B)\le(2+\frac34)\delta=\frac{11}4\delta$, and since $\sqrt2<\frac{99}{70}$, we obtain $P_{\min}(A,B)\le\frac{11}4(3+2\sqrt2)\delta\le\frac{11}4\cdot\frac{204}{35}\delta=\frac{561}{35}\delta\le\frac{81}5\delta$.

\emph{Part~\textup{(2)}.} Assume $\delta\le\varepsilon:=\frac1{44}$. Note the bounds $\sqrt\varepsilon<\frac{16}{105}$, since $256\cdot 44=11264>11025$, and $\sqrt{2\varepsilon}<\frac3{14}$, since $9\cdot 22=198>196$. From~\eqref{eq:bowtie-saa}, $S_{AA},S_{BB}\ge 2-\varepsilon-\frac{16}{105}=:s_{\min}$, and by~\eqref{eq:sixpt-rat} we have $S_{AB}\ge S_{AA}+S_{BB}=4-\delta-(r_{K_1}(v)-2)-(r_{K_2}(v)-2)\ge 4-\varepsilon-\frac3{14}>\frac{15}4=:S_{\min}$. Hence~\eqref{eq:bowtie-diff} and~\eqref{eq:sixpt-glob-sq}, together with $3+2\sqrt2<\frac{204}{35}$, yield
\[
P_{\min}(A,B)\;\le\;\frac{204}{35}\biggl(2+\frac{(\frac{99}{70}+\frac{16}{105})^2}{4s_{\min}}\biggr)\delta\;=\;C_0\,\delta\qquad(C_0<13.62).
\]
Assuming $P_{\min}>0$ (else the bound is trivial), rescale $D$ by $\frac2{S_{AB}}$ to total sum~$2$, setting $m:=\frac{2P_{\min}}{S_{AB}}$ and $M_{\mathrm{sc}}:=\frac{2P_{\max}}{S_{AB}}$. Since $P_{\max}\le S_{AB}-\max(S_{AA},S_{BB})$, we have $2P_{\max}-S_{AB}\le S_{AB}-S_{AA}-S_{BB}\le 2\delta$ by~\eqref{eq:bowtie-lin}, so the largest rescaled odd permutation sum satisfies $c_1\le M_{\mathrm{sc}}\le 1+\frac{2\varepsilon}{S_{\min}}=1+\frac2{165}=:1+\eta$. Whenever $P_{\min}\le C_{\mathrm{prev}}\delta$ gives $m\le m_{\mathrm{hi}}:=\frac{2C_{\mathrm{prev}}\varepsilon}{S_{\min}}<\frac{1-\eta}2$, applying~\eqref{eq:sixpt-conv} with $s=2-c_1\ge 1-\eta$ and~\eqref{eq:bowtie-lin} yields
\[
P_{\min}(A,B)\;\le\;\frac2{\frac12-\frac{m_{\mathrm{hi}}}{1-\eta}}\,\delta.
\]
Four iterations from $C_0$ (checked by the companion script) give $C_0<13.62\to C_1<6.01\to C_2<4.70\to C_3<4.53\to C_4<4.4991<\frac92$. Thus $P_{\min}(A,B)\le\frac92(\delta_1+\delta_2)$.
\end{proof}

Let $\mathcal O_4(G)$ denote the family of all nonempty subcollections $\mathcal F\subseteq\mathcal K$ such that $G[\mathcal F]:=(\bigcup_{K\in\mathcal F}K,\bigcup_{K\in\mathcal F}E(K))$ admits no $(2,2)$-bipartition relative to $\mathcal F$, and define the \emph{fractional obstruction packing number}
\[
\nu_4^*(G)\;:=\;\max\Bigl\{\sum_{\mathcal F\in\mathcal O_4(G)}w_{\mathcal F}:w_{\mathcal F}\ge0,\ \sum_{\mathcal F\ni K}w_{\mathcal F}\le1\ \text{for all }K\in\mathcal K\Bigr\}.
\]
The next theorem gives the analogue for $s=4$ of Lepiarz's theorems for $s=3$ on the uniform gap and on fractional packing~\cite{Lepiarz26a,Lepiarz26b}.

\begin{theorem}[Uniform gap and packing for $s=4$]\label{thm:uniform}
Let $G=(V,E)$ be any finite simple graph whose edges partition into $t\ge1$ cliques $\mathcal K=\{K_1,\dots,K_t\}$ of size~$4$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Computer-assisted.)} If $G$ admits no $(2,2)$-bipartition, then
\[
\kappa(G)\;\le\;\kappa_P(G)\;\le\;4t-\frac1{44}.
\]
Moreover, the infimum $c_4^*:=\inf_G(4t(G)-\kappa_P(G))$ over all non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs satisfies $\frac1{44}\le c_4^*\le\frac{1167}{1456}<0.802$. The upper bound is witnessed at $t=7$ by the padded Fano plane $F_7$, and $4t-\kappa_P(G)\le1$ holds for arbitrarily large connected~$t$.
\item For every $K_4$-decomposed simple graph $G$,
\[
4t-\kappa(G)\;\ge\;4t-\kappa_P(G)\;\ge\;\frac1{44}\,\nu_4^*(G).
\]
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:c4_30} in Section~\ref{sec:further} improves the constant $\frac1{44}$ to $\frac1{30}$ in both parts.

\begin{proof}
\emph{Part~\textup{(1)}.} Let $d$ be any Ptolemaic pseudometric on $V$ with $\Cq(d)\le1$. Passing to a connected non-$(2,2)$-bipartitionable component $H$ of $G$, on which $\Cq(d|_{V(H)})\le1$ and $\sum_{K\in\mathcal K(G)}\delta_K\ge\sum_{K\in\mathcal K(H)}\delta_K$, we may assume that $G$ is connected. Suppose for contradiction that $\Delta:=4t-\sum_Ed=\sum_{K\in\mathcal K}\delta_K<\varepsilon:=\frac1{44}$. By Theorem~\ref{thm:min_t7}(1) below, whose proof is independent of Theorem~\ref{thm:uniform}, we have $t\ge7$. Choosing $Q_0=\{z_1,z_2,z_3,z_4\}\in\mathcal K$ minimizing $\delta_{Q_0}$ gives $\delta_0:=\delta_{Q_0}\le\frac\Delta7<\frac1{308}$, and hence $\sqrt{\delta_0}<\frac2{35}$ since $4\cdot 308=1232>1225$.

Label $Q_0$ so that the three opposite-pair averages $a:=\frac{d(z_1,z_2)+d(z_3,z_4)}2$, $b:=\frac{d(z_1,z_3)+d(z_2,z_4)}2$, $c:=\frac{d(z_1,z_4)+d(z_2,z_3)}2$ satisfy $a\ge b\ge c$. Since $d\le1$ gives $a\le1$ and $a+b+c=\frac{4-\delta_0}2=2-\frac{\delta_0}2$, we have $2b\ge b+c\ge 1-\frac{\delta_0}2$, i.e.\ $b\ge\frac12-\frac{\delta_0}4$. By Lemma~\ref{lem:ks_kkt}(3), opposite edges of $Q_0$ differ by at most $2\sqrt{\delta_0}$, so all four cross-edges between $S_0:=\{z_1,z_4\}$ and $S_1:=\{z_2,z_3\}$ have length at least
\[
b-\sqrt{\delta_0}\;\ge\;\frac12-\frac{\delta_0}4-\sqrt{\delta_0}\;>\;\frac12-\frac1{1232}-\frac2{35}\;=\;\frac{389}{880}\;=:\;2r,
\]
where $r:=\frac{389}{1760}$. Hence the open balls $B^\circ(S_0,r):=\{w\in V:d(w,S_0)<r\}$ and $B^\circ(S_1,r):=\{w\in V:d(w,S_1)<r\}$ are disjoint, and the $1$-Lipschitz bump functions $f_i(w):=\max(0,r-d(w,S_i))$ ($i\in\{0,1\}$) satisfy $\sum_{w\in Q_0}f_i(w)=2r$.

For any clique $K\in\mathcal K$, pick a simple path $Q_0,Q_1,\dots,Q_\ell=K$ of distinct cliques in $\mathcal K$ with consecutive cliques sharing a unique vertex $v_j$. Each consecutive pair has $\delta_{Q_{j-1}}+\delta_{Q_j}\le\Delta<\frac1{44}$, so Theorem~\ref{thm:bowtie}(2) gives $P_{\min}(Q_{j-1}\setminus\{v_j\},Q_j\setminus\{v_j\})\le\frac92(\delta_{Q_{j-1}}+\delta_{Q_j})$. For any $1$-Lipschitz function $f$ on $(V,d)$, choosing the minimizing bijection $\sigma_j\colon Q_{j-1}\setminus\{v_j\}\to Q_j\setminus\{v_j\}$ gives $|\sum_{Q_{j-1}}f-\sum_{Q_j}f|\le P_{\min}(Q_{j-1}\setminus\{v_j\},Q_j\setminus\{v_j\})$. Each clique appears in at most two consecutive pairs along the simple path, so telescoping yields
\[
\Bigl|\sum_{w\in K}f(w)-\sum_{w\in Q_0}f(w)\Bigr|\;\le\;\frac92\sum_{j=1}^\ell(\delta_{Q_{j-1}}+\delta_{Q_j})\;\le\;9\Delta\;<\;\frac9{44}\;=\;\frac{360}{1760}\;<\;\frac{389}{1760}\;=\;r.
\]
Hence $\sum_{w\in K}f_i(w)>2r-r=r$ for $i\in\{0,1\}$. Since $0\le f_i\le r$ and $f_i=0$ outside $B^\circ(S_i,r)$, we get $r|K\cap B^\circ(S_i,r)|>r$, so $|K\cap B^\circ(S_i,r)|\ge2$ for $i=0,1$. Disjointness of $B^\circ(S_0,r),B^\circ(S_1,r)$ and $|K|=4$ force $|K\cap B^\circ(S_0,r)|=|K\cap B^\circ(S_1,r)|=2$. Defining $\pi(w):=0$ for $w\in B^\circ(S_0,r)$ and $\pi(w):=1$ otherwise produces a $(2,2)$-bipartition of $G$, a contradiction.

For $c_4^*\le\frac{1167}{1456}$, form the \emph{padded Fano plane} $F_7$, a simple $K_4$-decomposed graph with $14$ vertices and $7$ cliques, from the $7$ lines $L_0,\dots,L_6$ of $\mathrm{PG}(2,2)$ on $\{0,\dots,6\}$ by adjoining one private vertex $w_i$ to each line ($Q_i:=L_i\cup\{w_i\}$). Because distinct lines of $\mathrm{PG}(2,2)$ share one point and the $w_i$ are private, $Q_0,\dots,Q_6$ are pairwise edge-disjoint. Any $(2,2)$-bipartition of $F_7$ restricts to a $2$-colouring of $\mathrm{PG}(2,2)$ with no monochromatic line. However, the majority colour class $S$ satisfies $|S|\ge4$. If $|S|\ge5$, then picking $p\in S$ off the line through the at most two points of $S^c$ produces three lines through $p$ partitioning $\mathrm{PG}(2,2)\setminus\{p\}$ into three pairs, at least one contained in $S$; if $|S|=4$ and $S$ contains no line, then its $\binom42=6$ pairs lie on $6$ distinct lines, leaving the $7$th line inside $S^c$. Thus $F_7$ admits no $(2,2)$-bipartition. On the other hand, let $H:=\mathrm{PG}(2,2)\setminus L_0$, which has size~$4$ and meets each $L_i$ ($i\ge1$) in two points. Colour $H$ by $0$, colour $L_0$ by $(1,1,2)$ with $\pi(w_0):=0$ so that $Q_0$ has profile $(1,2,1)$ and cross-edges $(2,1,2)$, and for each $i\ge1$ set $\pi(w_i)$ to the unique colour in $\{1,2\}$ missing from $L_i\cap L_0$, so that each $Q_i$ has profile $(2,1,1)$ and cross-edges $(2,2,1)$. This colouring has total cross-edge counts $(14,13,8)$ with $(14+13)\cdot 8=216>182=14\cdot 13$; therefore
\[
\kappa_P(F_7)\;\ge\;L(F_7)\;\ge\;\omega(14,13,8)\;=\;\frac{(14\cdot 13+13\cdot 8+8\cdot 14)^2}{4\cdot 14\cdot 13\cdot 8}\;=\;\frac{39601}{1456}\;=\;28-\frac{1167}{1456}.
\]
To witness $4t-\kappa_P(G)\le 1$ for arbitrarily large connected $t$, let $K_{3,3,3,3}$ have vertex parts $P_r=\{(r,a):a\in\Z_3\}$ ($r\in\{0,1,2,3\}$) and $9$-clique partition
\begin{equation}\label{eq:k3333}
L(a,b)\;:=\;\bigl\{(0,a),(1,b),(2,a+b),(3,a+2b)\bigr\}\qquad\bigl((a,b)\in\Z_3^2\bigr).
\end{equation}
Any $(2,2)$-bipartition $\pi\colon V(K_{3,3,3,3})\to\{-1,+1\}$ satisfies $\sum_{b\in\Z_3}\sum_{v\in L(a,b)}\pi(v)=3\pi(0,a)+\sum_{P_1}\pi+\sum_{P_2}\pi+\sum_{P_3}\pi=0$ independent of $a$; hence $P_0$ is monochromatic. Adjoining a fresh vertex $u$ and the $10$th clique $Q':=\{(0,0),(0,1),(0,2),u\}$ produces a simple $K_4$-decomposed graph $G_{10}$ with $13$ vertices and $10$ cliques admitting no $(2,2)$-bipartition. Colouring $P_0\cup P_1$ with $0$ and $P_2\cup P_3\cup\{u\}$ with $1$ shows $\maxcut(G_{10})=39=4\cdot 10-1$; attaching arbitrary chains of vertex-sharing $K_4$'s to $u$ yields arbitrarily large connected graphs with $4t-\kappa_P(G)\le 4t-\maxcut(G)=1$.

\emph{Part~\textup{(2)}.} Let $d$ be Ptolemaic on $V$ with $\Cq(d)=1$, and let $(w_{\mathcal F})$ be feasible for $\nu_4^*(G)$. For each $\mathcal F\in\mathcal O_4(G)$, $\Cq(d|_{V(\mathcal F)})\le1$, so Part~(1) applied to $d|_{V(\mathcal F)}$ directly yields $\sum_{K\in\mathcal F}\delta_K\ge\frac1{44}$. Thus
\[
4t-\sum_Ed\;=\;\sum_{K\in\mathcal K}\delta_K\;\ge\;\sum_{K\in\mathcal K}\Bigl(\sum_{\mathcal F\ni K}w_{\mathcal F}\Bigr)\delta_K\;=\;\sum_{\mathcal F\in\mathcal O_4(G)}w_{\mathcal F}\sum_{K\in\mathcal F}\delta_K\;\ge\;\frac1{44}\sum_{\mathcal F\in\mathcal O_4(G)}w_{\mathcal F}. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:deg2}
If every vertex $v\in V$ belongs to at most two cliques of the $K_4$-partition $\mathcal K=\{K_1,\dots,K_t\}$ ($t\ge1$), then $G$ admits a $(2,2)$-bipartition.
\end{lemma}

\begin{proof}
Call a vertex \emph{shared} if it belongs to $2$ cliques and \emph{free} if it belongs to $1$ clique; isolated vertices are coloured arbitrarily. Let $H$ be the dual simple graph on $\{1,\dots,t\}$ with one edge $e_v=\{a,b\}$ per shared vertex $v\in K_a\cap K_b$, so $\Delta(H)\le4$. A $2$-colouring of $E(H)$ extends via the $4-\deg_H(a)$ free vertices of each $K_a$ to a $(2,2)$-bipartition of $G$ iff every degree-$4$ vertex of $H$ has $(2,2)$ incident edge colours and every degree-$3$ vertex has $(2,1)$ or $(1,2)$, since vertices of degree at most~$2$ have at least two free vertices and always extend.

Adjoin a single auxiliary vertex $v_{\mathrm{odd}}$ joined to every odd-degree vertex of $H$, forming a simple graph $H'$ whose degrees are all even. On each connected component $C$ of $H'$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item if $C$ is an isolated vertex of degree~$0$ in $H$, there are no edges to colour;
\item if $C$ contains $v_{\mathrm{odd}}$, start an Eulerian circuit of $C$ at $v_{\mathrm{odd}}$ and colour its edges alternatingly $0,1,0,1,\dots$;
\item if $v_{\mathrm{odd}}\notin C$ and $C$ contains a vertex $u$ of degree~$2$ in $H$, start an Eulerian circuit at $u$ and colour alternatingly;
\item if $v_{\mathrm{odd}}\notin C$ and every vertex of $C$ has degree~$4$ in $H$, then $|E(C)|=2|V(C)|$ is even, so any alternating Eulerian circuit gives counts $(2,2)$ at every vertex, including the start vertex.
\end{itemize}
In every case, every degree-$4$ vertex of $H$ receives counts $(2,2)$. Every degree-$3$ vertex of $H$ has degree~$4$ in $H'$ with one dummy edge to $v_{\mathrm{odd}}$ and therefore receives counts $(2,2)$ in $H'$, hence $(2,1)$ or $(1,2)$ in $H$. Restricting to $E(H)$ and extending to the free vertices gives a $(2,2)$-bipartition of $G$.
\end{proof}

\begin{theorem}\label{thm:min_t7}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textup{(Computer-assisted.)} Every finite simple $K_4$-decomposed graph with $t\le6$ cliques of size~$4$ admits a $(2,2)$-bipartition.
\item For every integer $t\ge7$, there exists a connected non-$(2,2)$-bipartitionable $K_4$-decomposed simple graph $G_t$ with $t$ cliques of size~$4$ satisfying
\[
4t-\kappa_P(G_t)\;\le\;4t-L(G_t)\;\le\;1-\frac{(5t-1)^2}{8t(t+1)(2t-1)}\;<\;1,
\]
with equality $28-L(F_7)=\frac{1167}{1456}$ at the minimum order $t=7$ \textup{(computer-assisted)} and $4t-L(G_t)\le 1-\frac{25}{16t}+O(t^{-2})$ as $t\to\infty$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Let $G$ be a minimal counterexample with $t\le6$ cliques $K_1,\dots,K_t$. Call a vertex \emph{core} if it lies in $\ge2$ cliques and \emph{free} if it lies in $1$ clique. By minimality, every clique contains $3$ or $4$ core vertices, since a clique with at least two free vertices can be deleted and extended. In the dual linear hypergraph on $[t]$, each core vertex $v$ of multiplicity $r\ge2$ yields an $r$-clique $e_v\subseteq[t]$, and these cliques are pairwise edge-disjoint cliques of size $\ge2$ in $K_t$ such that every $a\in[t]$ belongs to $3$ or $4$ of them ($\sum_v|e_v|\ge3t$).
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item $t\le4$: every $a\in[t]$ has degree $\le t-1\le3$ in $K_t$, so belonging to $\ge3$ edge-disjoint cliques forces $t=4$ and $|e_v|=2$ for all $v$, handled by Lemma~\ref{lem:deg2}.
\item $t=5$: any $e_v$ of size $\ge4$ consumes $\ge3$ of the $4$ edges at each of its vertices, leaving $\le2$ cliques ($<3$). Any two edge-disjoint triangles in $K_5$ share a vertex and leave the bipartite graph $K_{2,2}$; thus at most two triangles occur, leaving $4$ edges and $\sum|e_v|\le 6+8=14<15$. Since Lemma~\ref{lem:deg2} rules out $0$ triangles, the unique remaining dual structure has $1$ triangle ($\{0,1,2\}$ up to $S_5$) plus a subset of the other $7$ edges.
\item $t=6$: no $e_v$ can have size $5$ or $6$, as this leaves at most one edge at its vertices. At most one $K_4$ can appear: if one $K_4$ ($\{0,1,2,3\}$) occurs, any edge-disjoint triangle must share one vertex (say $0$) with it and use $\{4,5\}$, consuming all $3+2=5$ edges at vertex~$0$ in only $2<3$ cliques, which is impossible. Thus a $K_4$ is accompanied by $0$ triangles, leaving $9$ edges. If no $K_4$ occurs, Lemma~\ref{lem:deg2} leaves $k_3\in\{1,2,3,4\}$ edge-disjoint triangles in $K_6$ (at most $4$, since every vertex of $K_6$ has odd degree~$5$); up to $S_6$-isomorphism there are five packings ($1$ for $k_3=1$, $2$ for $k_3=2$, $1$ for $k_3=3$, and $1$ for $k_3=4$, verified exhaustively).
\end{itemize}
Exhaustive checking by the companion script over all edge completions in all $1+1+5=7$ non-vacuous dual-packing classes at $t=5,6$ ($200$ valid degree-$\{3,4\}$ configurations total) confirms that every one admits a $(2,2)$-bipartition.

\emph{Part~\textup{(2)}.} Start from the padded Fano plane $F_7$ and its $3$-colouring in Theorem~\ref{thm:uniform}(1), which has cross-edges $(14,13,8)$; dynamic programming over all $3^{14}$ colourings confirms $L(F_7)=\frac{39601}{1456}$. Attach $t-7$ fresh $K_4$'s sequentially, each sharing one colour-$0$ vertex with the existing graph and introducing three fresh vertices coloured $(0,1,2)$, so each new clique has profile $(2,1,1)$ and adds $(2,2,1)$ to the cross-edge counts. Then $G_t$ is connected, simple, $K_4$-decomposed into $t$ cliques, and contains $F_7$, so it admits no $(2,2)$-bipartition. Its cross-edge counts are $(x,y,z)=(2t,2t-1,t+1)$ with $(x+y)z-xy=5t-1>0$; hence
\[
4t-L(G_t)\;\le\;4t-\omega(2t,2t-1,t+1)\;=\;\frac{(t-1)(16t^2-t+1)}{8t(t+1)(2t-1)}\;=\;1-\frac{(5t-1)^2}{8t(t+1)(2t-1)}\;<\;1. \qedhere
\]
\end{proof}

Next, we derive an explicit linear defect bound and APX-hardness for $\kappa_P$ and $\kappa$ on $K_4$-decomposed graphs. Define the \emph{negation/anchor gadget} $A_0:=K_{3,3,3,3}\cup\{Q_0\}$ from~\eqref{eq:k3333} by adjoining two fresh vertices $u,w$ and $Q_0:=\{(0,0),(0,1),u,w\}$; it is a simple $K_4$-decomposed graph with $14$ vertices and $10$ cliques. Every $(2,2)$-bipartition $\pi\colon V(A_0)\to\{0,1\}$ makes $P_0$ monochromatic and forces $\pi(u)=\pi(w)=1-\pi(0,0)$, with valid $(2,2)$-bipartitions for both values of $\pi(0,0)$. Meanwhile, in any proper $4$-colouring of $K_{3,3,3,3}$ the four colour sets $\col(P_r)$ are nonempty and pairwise disjoint, so $\col(0,0)=\col(0,1)$; thus $A_0$ admits \emph{no} proper $4$-colouring. Let $\beta_4(G)$ be the minimum number of cliques of $\mathcal K$ not $(2,2)$-split by a map $\pi\colon V\to\{0,1\}$.

\begin{theorem}\label{thm:apx}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $G$ contains $m\ge1$ pairwise clique-disjoint copies $A_0^{(1)},\dots,A_0^{(m)}$ of $A_0$, each formed from $10$ cliques of the given $K_4$-partition $\mathcal K=\{K_1,\dots,K_t\}$, then
\[
4t-\kappa_P(G)\;\ge\;\min\!\Bigl(\frac1{25}\,\beta_4(G),\;\;\frac1{14400}\,m\Bigr).
\]
\item It is NP-hard, given a simple graph $G$ together with a partition of $E(G)$ into $t$ cliques of size~$4$, to distinguish between
\begin{gather*}
\maxcut(G)=L(G)=\kappa(G)=\kappa_P(G)=4t\\
\text{and}\qquad \kappa(G)\le\kappa_P(G)\le\Bigl(4-\frac1{734400}\Bigr)t<(4-10^{-6})t.
\end{gather*}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Set $\varepsilon_A:=\frac1{14400}=\frac1{120^2}$ and $\varepsilon_1:=\frac1{25}$, and let $d$ be Ptolemaic on $V$ with $\Cq(d)=1$. If every copy $A_0^{(r)}$ satisfies $\sum_{Q\in A_0^{(r)}}\delta_Q>\varepsilon_A$, then $4t-\sum_Ed>\varepsilon_A m$. Otherwise some copy $A_0$ satisfies $\sum_{Q\in A_0}\delta_Q\le\varepsilon_A<\frac1{44}$.

\emph{Step 1.} Put $e_1:=\min_{x\ne y\in Q_0}d(x,y)$. If $e_1>20\varepsilon_A=\frac1{720}$, put $r:=\frac12e_1>10\varepsilon_A$; then the four open balls $B^\circ(z,r)$ ($z\in Q_0$) are pairwise disjoint, and the $1$-Lipschitz bump functions $f_z(x):=\max(0,r-d(x,z))$ satisfy $\sum_{Q_0}f_z=r$. The clique-intersection graph of $A_0$ is connected: $Q_0$ meets $L(0,0)$ at $(0,0)$, and $L(a,b)$ meets $L(a,0)$ at $(0,a)$, which meets $L(0,0)$ at $(1,0)$. Hence Theorem~\ref{thm:bowtie}(2) and telescoping along a simple path give $\sum_{x\in Q}f_z(x)\ge r-9\sum_{Q'\in A_0}\delta_{Q'}\ge r-9\varepsilon_A>0$ for every $Q\in A_0$ and $z\in Q_0$. Since $|Q|=4$, every $Q\in A_0$ meets each $B^\circ(z,r)$ in a unique vertex; this produces a proper $4$-colouring of $A_0$, which is impossible. Thus $e_1\le\eta_1:=\frac1{720}$. Label $Q_0=\{z_0,z_0',z_1,z_1'\}$ with $d(z_0,z_0')=e_1\le\eta_1$. Since $\delta_{Q_0}\le\varepsilon_A=\frac1{120^2}\le\frac14$, Lemma~\ref{lem:ks_kkt}(2)--(3) give $d(z_1,z_1')\le\eta_1+\frac2{120}=\frac{13}{720}=:\eta_2$ and $d(z_0,z_1)+d(z_0,z_1')\ge 2-\frac1{120}-\frac1{720}=2-\frac7{720}$, hence $d(z_0,z_1)\ge 1-\frac7{720}=:1-\eta_3$.

\emph{Step 2.} Define $\pi\colon V\to\{0,1\}$ by $\pi(v):=0$ if $d(v,z_0)<\frac12$ and $\pi(v):=1$ otherwise. Let $Q_1=\{y_1,y_2,y_3,y_4\}\in\mathcal K$ have $\delta_{Q_1}\le\varepsilon_1=\frac1{25}$, and set $t_i:=d(y_i,z_0)\in[0,1]$. By Lemma~\ref{lem:ks_kkt}(1) on $Q_0$, $r_{Q_0}(y_i)\le 2+\frac1{120}$, while $d(y_i,z_0')\ge t_i-\eta_1$ and $d(y_i,z_1')\ge d(y_i,z_1)-\eta_2$; hence $d(y_i,z_1)\le 1-t_i+\alpha$ where $\alpha:=\frac{1/120+\eta_1+\eta_2}2=\frac1{72}$. Ptolemy on $\{y_i,y_j,z_0,z_1\}$ gives
\[
(1-\eta_3)\,d(y_i,y_j)\;\le\;d(z_0,z_1)\,d(y_i,y_j)\;\le\;t_i(1-t_j+\alpha)+t_j(1-t_i+\alpha)\;\le\;(t_i+t_j-2t_it_j)+2\alpha.
\]
Summing over all $6$ pairs $i<j$ and using the identity $\sum_{i<j}(t_i+t_j-2t_it_j)=4-(\sum t_i-2)^2-\sum t_i(1-t_i)$ gives
\[
\Bigl(\sum_{i=1}^4 t_i-2\Bigr)^2+\sum_{i=1}^4 t_i(1-t_i)\;\le\;\delta_{Q_1}+4\eta_3+12\alpha\;\le\;\frac1{25}+\frac{28}{720}+\frac{12}{72}\;=\;\frac{221}{900}\;<\;\frac14.
\]
Consequently, no $t_i$ equals $\frac12$, since then $t_i(1-t_i)=\frac14$. At most two $t_i$ are strictly less than $\frac12$: if $t_1,t_2,t_3<\frac12$ with $t_1+t_2+t_3\le\frac12$ then $(\sum t_i-2)^2\ge\frac14$, while if $t_1+t_2+t_3>\frac12$ then $\sum_{i=1}^3 t_i(1-t_i)>\frac12(t_1+t_2+t_3)>\frac14$. Symmetrically via $t_i\mapsto 1-t_i$, at most two $t_i$ exceed $\frac12$. Thus $\pi$ splits every clique $Q_1$ with $\delta_{Q_1}\le\varepsilon_1$ into $(2,2)$; it follows that $4t-\sum_Ed\ge\varepsilon_1\beta_4(G)$.

\emph{Part~\textup{(2)}.} By H{\aa}stad~\cite[Theorem~6.5]{Hastad01} with $\varepsilon=\frac1{72}$, it is NP-hard to distinguish satisfiable E3-SAT formulas $\Phi$ on $N$ variables and $m\ge1$ clauses (each clause an OR of $3$ literals over $3$ distinct variables, repeated clauses allowed) from formulas where every truth assignment leaves at least $\frac19m$ clauses unsatisfied. Given $\Phi$ with variables $x_1,\dots,x_N$ and clauses $C_1,\dots,C_m$, form $G$ in polynomial time:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item create base vertices $v_{x_1},\dots,v_{x_N}$ and $v_z$ (representing $\mathrm{FALSE}$);
\item for each clause $C_r=(\ell_{r,1}\vee\ell_{r,2}\vee\ell_{r,3})$, build a private block: (i)~a fresh vertex $z_r$ linked to $v_z$ by a fresh $9$-clique equality gadget $K_{3,3,3,3}$ ($v_z=(0,0)$, $z_r=(0,1)$); (ii)~fresh literal vertices $w_{r,1},w_{r,2},w_{r,3}$, each linked to $v_{x_i}$ by a fresh $K_{3,3,3,3}$ if $\ell_{r,j}=x_i$ or a fresh $10$-clique $A_0$ ($v_{x_i}=(0,0)$, $w_{r,j}=u$) if $\ell_{r,j}=\bar x_i$; (iii)~fresh vertices $y_r,\bar y_r,a_r,b_r$ with $y_r=(0,0)$ linked to $\bar y_r=u$ by a fresh $A_0^{(r)}$; and (iv)~two clause cliques $Q_{r,1}:=\{w_{r,1},w_{r,2},a_r,\bar y_r\}$ and $Q_{r,2}:=\{y_r,w_{r,3},b_r,z_r\}$.
\end{itemize}
All cliques are pairwise edge-disjoint, $G$ is simple, $48m\le t\le 51m$, and $A_0^{(1)},\dots,A_0^{(m)}$ are pairwise clique-disjoint. For $(\ell_1,\ell_2,\ell_3)\in\{0,1\}^3$ with $z=0$, there exist $y,a,b\in\{0,1\}$ with $\ell_1+\ell_2+a+(1-y)=2$ and $y+\ell_3+b=2$ iff $\ell_1+\ell_2+\ell_3\ge1$ (if $\ell_1=\ell_2=\ell_3=0$, the first equation forces $a=1+y\implies y=0\implies y+b\le1$; if $\ell_3=1$, put $y=\min(1,\ell_1+\ell_2)$, $a=1+y-\ell_1-\ell_2$, $b=1-y$; if $\ell_3=0$ and $\ell_1+\ell_2\ge1$, put $y=1$, $a=2-\ell_1-\ell_2$, $b=1$).
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \emph{YES-case:} a satisfying assignment gives a $(2,2)$-bipartition of $G$, so $\maxcut(G)=L(G)=\kappa(G)=\kappa_P(G)=4t$.
\item \emph{NO-case:} for any $\pi\colon V\to\{0,1\}$, setting $\sigma(x_i):=\pi(v_{x_i})\oplus\pi(v_z)$ shows that every unsatisfied clause $C_r$ must contain a non-$(2,2)$-split clique in its private block, so $\beta_4(G)\ge\frac19m$. By Part~(1),
\[
4t-\kappa_P(G)\;\ge\;\min\!\Bigl(\frac1{25}\cdot\frac m9,\;\frac1{14400}\,m\Bigr)\;=\;\frac m{14400}\;\ge\;\frac t{14400\cdot 51}\;=\;\frac t{734400}\;>\;10^{-6}t. \qedhere
\]
\end{itemize}
\end{proof}

\section{Johnson Graphs}\label{sec:johnson}

For $1\le k\le n-1$, the \emph{Johnson graph} $J(n,k)$ has vertex set $\binom{[n]}k$, with $A,B$ adjacent when $|A\cap B|=k-1$ (equivalently $|A\setminus B|=1$). Since $J(n,k)\cong J(n,n-k)$ via $A\mapsto[n]\setminus A$, we restrict to $1\le k\le n/2$. Its edges partition into $t=\binom n{k-1}$ cliques $K_S:=\{T\in\binom{[n]}k:S\subset T\}\cong K_s$ ($S\in\binom{[n]}{k-1}$), each of size $s:=n-k+1$.

\begin{theorem}\label{thm:polytabloid}
Let $1\le k\le n/2$, put $m:=n-k\ge k$ and $s:=m+1=n-k+1$, and define $G_0,D_0\in\R^{\binom{[n]}k\times\binom{[n]}k}$ by
\[
G_0(A,B)\;:=\;\frac{(-1)^{|A\setminus B|}}{\binom m{|A\setminus B|}},\qquad d_0(A,B)\;:=\;\frac{1-G_0(A,B)}2\;=\;\frac12\biggl(1-\frac{(-1)^{|A\setminus B|}}{\binom m{|A\setminus B|}}\biggr).
\]
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $G_0\succeq0$ has unit diagonal and lies in the kernel of the incidence operator $\partial\colon\R^{\binom{[n]}k}\to\R^{\binom{[n]}{k-1}}$ ($(\partial f)(S)=\sum_{T\supset S}f(T)$). Moreover, $d_0$ is a negative-type pseudometric on $V(J(n,k))$ (a metric unless $n=2k$ with $k$ even, where $d_0(A,B)=0\iff B\in\{A,[2k]\setminus A\}$), with $\Cq(d_0)=1$ and $\sum_{E(J(n,k))}d_0=\frac{s^2}4\binom n{k-1}$. Hence
\[
\SDP(J(n,k))\;=\;\kappa_m(J(n,k))\;=\;\frac{(n-k+1)^2}4\binom n{k-1}.
\]
\item Whenever $k\ge2$ and any one of the following holds:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $n-k\ge5$ and $n\ge 2k+2$,
\item $n=2k+1$ with $k\ge5$ odd or $k\ge6$ even,
\item $n=2k$ with $k=2$ or $k\ge6$ even,
\end{enumerate}
the positive values of $d_0$ satisfy $d_{\max}(d_0)\le\sqrt2\,d_{\min}(d_0)$. By Theorem~\ref{thm:sqrt2}\textup{(1)}, $d_0$ is induced by a configuration in a $\CAT$ space, and therefore
\begin{align*}
\kappa_{\CAT,\mathrm{neg}}(J(n,k))&\;=\;\kappa(J(n,k))\;=\;\kappa_P(J(n,k))\\
&\;=\;\SDP(J(n,k))\;=\;\kappa_m(J(n,k))\;=\;\frac{(n-k+1)^2}4\binom n{k-1}.
\end{align*}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Let $\mathcal M$ be the set of all ordered $k$-tuples $M=((x_1,y_1),\dots,(x_k,y_k))$ of $2k$ pairwise distinct elements of $[n]$. For each $M\in\mathcal M$, define $v_M\in\R^{\binom{[n]}k}$ by $v_M(T):=(-1)^{|T\cap\{y_1,\dots,y_k\}|}$ if $|T\cap\{x_r,y_r\}|=1$ for all $r\in[k]$, and $v_M(T):=0$ otherwise. For any $S\in\binom{[n]}{k-1}$, either no $T\supset S$ lies in $\supp(v_M)$, or $S$ misses one pair $\{x_j,y_j\}$ and meets the other $k-1$ pairs once each, so $v_M(S\cup\{x_j\})+v_M(S\cup\{y_j\})=0$; thus $\partial v_M=0$.

Fix $A,B\in\binom{[n]}k$ with $|A\setminus B|=i\in\{0,\dots,k\}$. We have $A,B\in\supp(v_M)$ iff $i$ slots pair $A\setminus B$ bijectively with $B\setminus A$ and the other $k-i$ slots pair each element of $A\cap B$ with an element of $[n]\setminus(A\cup B)$ (size $m-i\ge k-i$); then $v_M(A)v_M(B)=(-1)^i$. Counting such $M$ yields
\[
N(i)\;=\;\binom ki\,i!\,i!\,2^i\,(k-i)!\,\frac{(m-i)!}{(m-k)!}\,2^{k-i}\;=\;2^k\,k!\,\frac{i!\,(m-i)!}{(m-k)!},
\]
so $\frac1{N(0)}\sum_{M\in\mathcal M}v_M(A)v_M(B)=\frac{(-1)^iN(i)}{N(0)}=\frac{(-1)^i}{\binom mi}=G_0(A,B)$. Hence $G_0\succeq0$, $G_0(A,A)=1$, and $\partial G_0=0$.

To verify the triangle inequality for $\delta(i):=\frac12(1-(-1)^i/\binom mi)$:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item if $k=1$, $\delta(1)=\frac n{2(n-1)}$ is a constant metric;
\item if $m>k\ge2$, then $m\ge3$ and $\binom mi\ge m$ for $1\le i\le k\le m-1$, so $\frac12(1-\frac1m)\le\delta(i)\le\frac12(1+\frac1m)\le 1-\frac1m$; hence $d_{\max}\le 2d_{\min}$;
\item if $m=k=2$ ($J(4,2)$), $\delta=(0,\frac34,0)$ identifies $A\sim A^c$ and is constant $\frac34$ on distinct classes;
\item if $m=k\ge4$ is even, $\delta(k)=0$ and $\delta(k-i)=\delta(i)$, descending to $Q=\binom{[2k]}k/(A\sim A^c)$ where $\delta_{\max}=\delta(1)=\frac{k+1}{2k}\le 1-\frac2{k(k-1)}=2\delta(2)=2\delta_{\min}$, since $(k-1)^2\ge4$;
\item if $m=k\ge3$ is odd, $\delta(k)=1$, $\delta(i)+\delta(k-i)=1$, and $\delta(k-1)=\frac{k-1}{2k}\le\delta(i)\le\frac{k+1}{2k}=\delta(1)$ for $1\le i\le k-1$; for distinct $A,B,C$, if $B=A^c$ then $d_0(A,C)+d_0(C,B)=\delta(i)+\delta(k-i)=1=d_0(A,B)$, else $d_0(A,B)\le\delta(1)\le 2\delta(k-1)\le d_0(A,C)+d_0(C,B)$ since $k\ge3$.
\end{itemize}
Since $J-2D_0=G_0\succeq0$, $d_0$ has negative type and $2\lambda^{\mathsf T}D_0\lambda=1-\lambda^{\mathsf T}G_0\lambda\le1$ for all $\lambda\in\Delta_V$; since $\partial G_0=0$, $\mu_S^{\mathsf T}G_0\mu_S=0$ and $2\mu_S^{\mathsf T}D_0\mu_S=1$, so $\Cq(d_0)=1$. Each clique $K_S$ has edge sum $\binom s2\delta(1)=\frac{s^2}4$; summing over all $S$ gives $\sum_Ed_0=\frac{s^2}4\binom n{k-1}$, which matches Lemma~\ref{lem:hierarchy}(2).

\emph{Part~\textup{(2)}.} On the positive values of $\delta(i)$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item in (a) ($m\ge k+2$, $m\ge5$): $\delta_{\max}=\delta(1)$, $\delta_{\min}=\delta(2)$, so $\frac{\delta_{\max}}{\delta_{\min}}=\frac{m-1}{m-2}\le\frac43<\sqrt2$;
\item in (b) ($m=k+1$): if $k\ge5$ is odd ($m\ge6$), $\frac{\delta_{\max}}{\delta_{\min}}=\frac{m-1}{m-2}\le\frac54<\sqrt2$; if $k\ge6$ is even ($m\ge7$), $\delta_{\min}=\delta(k)=\frac{m-1}{2m}$, so $\frac{\delta_{\max}}{\delta_{\min}}=\frac{m+1}{m-1}\le\frac43<\sqrt2$;
\item in (c) ($m=k$ even): $k=2$ has ratio~$1$; $k\ge6$ has $\frac{\delta_{\max}}{\delta_{\min}}=\frac{k-1}{k-2}\le\frac54<\sqrt2$.
\end{itemize}
Theorem~\ref{thm:sqrt2}(1) then realizes $d_0$ in a $\CAT$ space.
\end{proof}

Theorem~\ref{thm:polytabloid}(2) leaves unresolved $J(9,4)$ and the odd middle-layer family $J(2k,k)$ ($k\ge5$ odd), where $d_0$ has aspect ratio $>\sqrt2$. A single $\CAT$ cubical complex $K_{J(n,k)}(\rho)$ settles all cases with $n-k\ge5$ at once, by a KKT argument over maximal cliques; this yields the classification of $\kappa(J(n,k))$ and $\kappa_P(J(n,k))$ for every $(n,k)$.

\begin{lemma}\label{lem:kjnk_kkt}
Let $1\le k\le n/2$ with $n-k\ge5$, and put $s:=n-k+1\ge6$ and $\rho:=\frac s{4(s-1)}$. Then the metric $d$ induced on $V(J(n,k))=\binom{[n]}k$ by the $\CAT$ cubical complex $K_{J(n,k)}(\rho)$ (Proposition~\ref{prop:cubical}) satisfies $\Cq(d)=1$ and $\sum_{E(J(n,k))}d=\frac{s^2}4\binom n{k-1}$. Hence
\[
\kappa(J(n,k))\;=\;\kappa_P(J(n,k))\;=\;\SDP(J(n,k))\;=\;\kappa_m(J(n,k))\;=\;\frac{s^2}4\binom n{k-1}.
\]
\end{lemma}

\begin{proof}
Put $d_2:=2\rho=\frac s{2(s-1)}$, $d_1:=\rho\sqrt2=\frac{d_2}{\sqrt2}$, and $\alpha:=\frac{d_1}{d_2-d_1}=1+\sqrt2$. Then $\sum_Ed=\binom n{k-1}\binom s2 d_2=\frac{s^2}4\binom n{k-1}$, and for $\lambda\in\Delta_V$,
\[
2\lambda^{\mathsf T}D\lambda\;=\;2d_1+2(d_2-d_1)\,f(\lambda),\qquad f(\lambda)\;:=\;\lambda^{\mathsf T}A_{J(n,k)}\lambda-\alpha\sum_{T\in V}\lambda_T^2.
\]
On $\mu_S=\frac1s\mathbf 1_{K_S}$ we have $f(\mu_S)=1-\frac{1+\alpha}s=1-\frac{2+\sqrt2}s$ and $2\mu_S^{\mathsf T}D\mu_S=1$. If $k=1$, $J(n,1)\cong K_n$ has $f(\lambda)=1-(1+\alpha)\|\lambda\|_2^2\le 1-\frac{2+\sqrt2}n$. Assume $k\ge2$, so that $s\ge\max(6,k+1)$, and let $\lambda^*\in\Delta_V$ attain $M:=\max_{\Delta_V}f$; we show $M\le 1-\frac{2+\sqrt2}s$, which is at least $\frac{4-\sqrt2}6$ since $s\ge6$. First-order optimality gives $\sum_{T'\sim T}\lambda^*_{T'}-\alpha\lambda^*_T\le M$, with equality when $\lambda^*_T>0$.

Let $\mathcal C$ be the family of all maximal cliques of $J(n,k)$: the $(k-1)$-subset cliques $K_S$ of size~$s$ and the $(k+1)$-subset dual cliques $K^U:=\{T\in\binom{[n]}k:T\subset U\}$ of size $k+1\le s$. Put $y_C:=\sum_{T\in C}\lambda^*_T$, pick $C_0\in\mathcal C$ maximizing $y_C$ so that $y:=y_{C_0}>0$, and let $T_1,\dots,T_d\in C_0$ have $\lambda^*_{T_i}>0$, with $1\le d\le|C_0|\le s$ and $\sum_{i=1}^d\lambda^*_{T_i}=y$.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item If $C_0=K_{S_0}$ with $T_i=S_0\cup\{a_i\}$, any $T\notin K_{S_0}$ has neighbors in $K_{S_0}$ only when $|T\cap S_0|=k-2$, so that $T\setminus S_0=\{x,y\}$ has size~$2$ and $T$ has at most two neighbors $S_0\cup\{x\},S_0\cup\{y\}$ in $K_{S_0}$; it is adjacent to distinct $T_i,T_j$ ($i<j$) iff $T\in W_{ij}:=K^{S_0\cup\{a_i,a_j\}}\setminus\{T_i,T_j\}$. The sets $W_{ij}$ are pairwise disjoint since $T\setminus S_0=\{a_i,a_j\}$ recovers $\{i,j\}$, and maximality of $C_0$ gives $w_{ij}:=\sum_{W_{ij}}\lambda^*_T\le y-\lambda^*_{T_i}-\lambda^*_{T_j}$.
\item Symmetrically, if $C_0=K^{U_0}$ with $T_i=U_0\setminus\{a_i\}$, any $T\notin K^{U_0}$ has neighbors in $K^{U_0}$ only when $|U_0\setminus T|=2$, has at most two neighbors in $K^{U_0}$, and hits $T_i,T_j$ ($i<j$) iff $T\in W_{ij}:=K_{U_0\setminus\{a_i,a_j\}}\setminus\{T_i,T_j\}$; again the $W_{ij}$ are pairwise disjoint with $w_{ij}\le y-\lambda^*_{T_i}-\lambda^*_{T_j}$.
\end{itemize}
Putting $W_1:=\{T\notin C_0:|N(T)\cap\{T_1,\dots,T_d\}|=1\}$ and $W_2:=\bigsqcup_{i<j}W_{ij}$, we have $\sum_{W_1\cup W_2}\lambda^*_T\le 1-y$ and $\sum_{i<j}w_{ij}\le\min\bigl(1-y,\,\sum_{i<j}(y-\lambda^*_{T_i}-\lambda^*_{T_j})\bigr)=\min\bigl(1-y,\,\frac{(d-1)(d-2)}2y\bigr)$. Summing the KKT equality over $i=1,\dots,d$ yields
\begin{equation}\label{eq:jnk-kkt}
dM\;\le\;(d-1-\alpha)y+(1-y)+\min\!\Bigl(1-y,\;\frac{(d-1)(d-2)}2y\Bigr).
\end{equation}
We verify all six cases for $d\in\{1,\dots,s\}$:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item $d=1$: for any $T'\sim T_1$, $\{T_1,T'\}\subseteq K_{T_1\cap T'}\in\mathcal C$ gives $\lambda^*_{T_1}+\lambda^*_{T'}\le y=\lambda^*_{T_1}$, so $\lambda^*_{T'}=0$ and $M=-\alpha y<0$.
\item $d=2$: \eqref{eq:jnk-kkt} gives $2M\le 1-\alpha y$. Independently, for every $T\in V$, the $k$ sets $K_S\setminus\{T\}$ ($S\in\binom T{k-1}$) partition $N(T)$, so $M\le k(y-\lambda^*_{T_i})-\alpha\lambda^*_{T_i}$ ($i=1,2$); summing yields $2M\le(k-\alpha)y$. For $k=2$, $k-\alpha=1-\sqrt2<0\implies M<0$. For $k\ge3$, substituting $y\ge\frac{2M}{k-\alpha}$ into $2M\le 1-\alpha y$ gives $M\le\frac{k-\alpha}{2k}$. If $s\ge7$, $M<\frac12<1-\frac{2+\sqrt2}7\le 1-\frac{2+\sqrt2}s$; if $s=6$, $k\le n-k=5$ gives $M\le\frac{4-\sqrt2}{10}<\frac{4-\sqrt2}6$.
\item $d=3$: \eqref{eq:jnk-kkt} gives $3M\le 1-(\sqrt2-1)y<1$, so $M<\frac13<\frac{4-\sqrt2}6$.
\item $d=4$: \eqref{eq:jnk-kkt} gives $4M\le(2-\alpha)y+1+\min(1-y,3y)\le\frac{8-\sqrt2}4$, attained at $y=\frac14$; hence $M\le\frac{8-\sqrt2}{16}<\frac{4-\sqrt2}6$, since $\frac{4-\sqrt2}6-\frac{8-\sqrt2}{16}=\frac{8-5\sqrt2}{48}>0$.
\item $d=5$: \eqref{eq:jnk-kkt} gives $5M\le(3-\alpha)y+1+\min(1-y,6y)\le\frac{15-\sqrt2}7$, attained at $y=\frac17$; hence $M\le\frac{15-\sqrt2}{35}<\frac{4-\sqrt2}6$, since $\frac{4-\sqrt2}6-\frac{15-\sqrt2}{35}=\frac{50-29\sqrt2}{210}>0$.
\item $d\ge6$: retaining $1-y$ in~\eqref{eq:jnk-kkt} and using $d-3-\alpha=d-4-\sqrt2>0$ and $y\le1$ gives $dM\le(d-3-\alpha)y+2\le d-1-\alpha$, so $M\le 1-\frac{2+\sqrt2}d\le 1-\frac{2+\sqrt2}s$.
\end{itemize}
Thus $\Cq(d)=1$, and $\SDP(J(n,k))=\frac{s^2}4\binom n{k-1}$ follows from Theorem~\ref{thm:polytabloid}(1).
\end{proof}

\begin{theorem}[Johnson graphs]\label{thm:all_jnk}
Let $1\le k\le n-1$, and put $k':=\min(k,n-k)$ and $s:=n-k'+1$. Then
\[
\kappa(J(n,k))\;=\;\kappa_P(J(n,k))\;=\;\SDP(J(n,k))\;=\;\kappa_m(J(n,k))\;=\;\frac{s^2}4\binom n{k'-1}
\]
if and only if $(n,k')\notin\{(7,3),(8,4)\}$. For the two exceptions $J(7,3)\cong J(7,4)$ and $J(8,4)$ \textup{(computer-assisted)}, Theorem~\ref{thm:j73_gap} below gives $\kappa(J(7,3))\le\kappa_P(J(7,3))\le\frac{525}4-\frac1{45000}$ and $\kappa(J(8,4))\le\kappa_P(J(8,4))\le 350-\frac1{16875}$.
\end{theorem}

\begin{proof}
By complementation assume $k=k'\le n/2$. If $n-k\ge5$, Lemma~\ref{lem:kjnk_kkt} applies directly. The remaining regime $1\le k\le n-k\le 4$ consists of ten pairs $(n,k)$: for $k=1$, $K_2,K_3,K_4,K_5$ trivially attain $L=\SDP=\frac{s^2}4$; for $k=2$, $J(4,2)\cong K_{2,2,2}$ has a proper $3$-colouring with $L=\SDP=9$, $J(5,2)=\Lambda(K_5)$ has $\maxcut=\SDP=20$, and a $1$-factorization of $K_6$ gives $J(6,2)=\Lambda(K_6)$ profile $(2,2,1)$ and $L=\SDP=\frac{75}2$; for $k=3$, $J(6,3)$ has $\maxcut=\SDP=60$ by Theorem~\ref{thm:jn3} Case~2 and $J(7,3)$ is handled by Theorem~\ref{thm:j73_gap}; and for $k=4$, $J(8,4)$ is handled by Theorem~\ref{thm:j73_gap}.
\end{proof}

\begin{proposition}\label{prop:dom}
Independently of Lemma~\ref{lem:kjnk_kkt}, two explicit $\CAT$ metrics satisfy $0\le d\le d_0$ entrywise, so that $\Cq(d)\le\Cq(d_0)=1$ immediately, with equality on $E(J(n,k))$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{$J(9,4)$:} For each $x\in[9]$, let $H_x$ be the $35$-vertex simple graph on the antipodal pairs $\overline A:=\{A,([9]\setminus\{x\})\setminus A\}$ of $4$-subsets of $[9]\setminus\{x\}$, joining $\overline A,\overline B$ iff $|A\setminus B|\in\{1,3\}$. This is well-defined because, writing $B'_x:=([9]\setminus\{x\})\setminus B$, we have $|A\setminus B'_x|=4-|A\setminus B|$. Map $A\in\binom{[9]}4$ to $\prod_{x=1}^9 K_{H_x}(1/\sqrt{50})$ via $\Phi(A)_x:=0$ if $x\in A$ and $\frac1{\sqrt{50}}e_{\overline A}$ if $x\notin A$. By the segment $[0,\rho e_v]$ and the $1$-Lipschitz inclusion into $\R^{V(H_x)}$, we have $d_{K_{H_x}(\rho)}(0,\rho e_v)=\rho$, and this map induces squared distances $d(A,B)^2=\frac1{50}(18,10,14,8)=\frac1{400}(144,80,112,64)\le\frac1{400}(144,81,121,64)=d_0(A,B)^2$ on $|A\setminus B|=1,2,3,4$, with equality $d=\frac35=d_0$ on $E(J(9,4))$.
\item \textbf{Odd $J(2k,k)$ ($k\ge7$):} Setting $\tilde d(A,B):=d_0(A,B)$ for $|A\setminus B|\le k-1$ and $\tilde d(A,[2k]\setminus A):=\frac{k+1}{2k}<1=d_0(A,[2k]\setminus A)$ gives $0\le\tilde d\le d_0$ with equality on $E(J(2k,k))$ and positive aspect ratio $\frac{k+1}{k-1}\le\frac43<\sqrt2$, so $\tilde d$ is a metric and embeds isometrically into a $\CAT$ space by Theorem~\ref{thm:sqrt2}\textup{(1)}.
\end{enumerate}
\end{proposition}

\begin{proof}
In~(1), when $|A\setminus B|=i\in\{1,2,3,4\}$, we have $|A\cup B|=4+i$. Thus $5-i$ coordinates $x\notin A\cup B$ have both images at tips, contributing $4\rho^2$ for $i\in\{1,3\}$, $2\rho^2$ for $i=2$, and $0$ for $i=4$ since $\overline A=\overline B$, while $2i$ coordinates $x\in A\triangle B$ have one at $0$ and one at a tip, contributing $\rho^2$ each; the sum is $(18,10,14,8)\rho^2$. Part~(2) is immediate from $\frac{k+1}{k-1}\le\frac43<\sqrt2<2$.
\end{proof}

Next we characterize all divisibility obstructions to strict negative type on $J(n,k)$. For $1\le k\le n/2$ and $s:=n-k+1$, put (with $\lcm(\emptyset):=1$ for $k=1$)
\[
L(n,k)\;:=\;\lcm_{0\le r\le k-2}\frac{k-r}{\gcd\!\bigl(k-r,\binom{n-r}{k-1-r}\bigr)}.
\]

\begin{theorem}\label{thm:divisibility}
Let $1\le k\le n/2$ and $s:=n-k+1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $L(n,k)\mid s$, and every map $\pi\colon\binom{[n]}k\to\{1,2,3\}$ giving all $(k-1)$-subset cliques $K_S$ the same profile $(m_1,m_2,m_3)$ satisfies $L(n,k)\mid m_c$ ($c=1,2,3$). Thus the divisibility conditions $L(n,k)\mid m_c$ admit no balanced $3$-profile ($0\le m_c\le\lfloor s/2\rfloor$, $\sum m_c=s$) if and only if $L(n,k)=s$.
\item Whenever $n-k\ge5$ and $L(n,k)=s$,
\begin{align*}
L,\,\kappa_{\mathrm{tree}},\,\kappa_{\mathrm{Hilb}},\,\kappa_{\HH}\bigl(J(n,k)\bigr)&\;<\;\frac{s^2}4\binom n{k-1}\\
&\;=\;\kappa\bigl(J(n,k)\bigr)\;=\;\kappa_P\bigl(J(n,k)\bigr)\;=\;\SDP\bigl(J(n,k)\bigr)\;=\;\kappa_m\bigl(J(n,k)\bigr).
\end{align*}
\item For every integer $k\ge3$, put $L_k:=\lcm(1,2,\dots,k)$. Every divisor $s\mid L_k$ with $s\ge\max(6,k+1)$, in particular $s=L_k$ since $L_k\ge k(k-1)>k$ and $L_k\ge6$, gives $n:=s+k-1$ satisfying $k\le n/2$, $n-k=s-1\ge5$, and $L(n,k)=s$. Consequently part~\textup{(2)} holds for $J(s+k-1,k)$, including $J(L_k+k-1,k)$ starting at $J(8,3)$, $J(15,4)$, $J(64,5)$, $J(65,6)$, as well as $J(9,4)$ and $J(10,5)$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} Since $(k-r)\binom{n-r}{k-r}=\binom{n-r}{k-1-r}s$, each term in $L(n,k)$ divides $s$, so $L(n,k)\mid s$. Fixing $R\in\binom{[n]}r$ ($0\le r\le k-2$) and $W:=[n]\setminus R$, double-counting pairs $(U,T')$ with $U\in\binom W{k-1-r}$, $U\subset T'\in\binom W{k-r}$, and $R\cup T'\in\pi^{-1}(c)$ gives $(k-r)|\{T'\in\binom W{k-r}:R\cup T'\in\pi^{-1}(c)\}|=\binom{n-r}{k-1-r}m_c$; hence $L(n,k)\mid m_c$. Put $M:=s/L(n,k)\ge1$: if $M=1$, $0\le m_c\le\lfloor s/2\rfloor<s$ forces $m_c=0$, impossible; if $M=2$, $(L(n,k),L(n,k),0)$ is balanced; if $M\ge3$, $\lceil M/3\rceil\le\lfloor M/2\rfloor$ gives a balanced split of $M$ multiplied by $L(n,k)$.

\emph{Part~\textup{(2)}.} Immediate from part~(1), Theorem~\ref{thm:sntks}(2), and Lemma~\ref{lem:kjnk_kkt}.

\emph{Part~\textup{(3)}.} For $k\ge3$, $L_k\ge k(k-1)>k$ and $L_k\ge6$. For any divisor $s\mid L_k$ with $s\ge\max(6,k+1)$, $n:=s+k-1$ satisfies $n\ge2k$ and $n-k=s-1\ge5$. For every maximal prime power $p^e\parallel s$, since $s\mid L_k$ we have $2\le p^e\le k$, so $r:=k-p^e\in\{0,\dots,k-2\}$. Because $p^e\mid s$, the integer $n-r=s+p^e-1$ has lowest $e$ base-$p$ digits $(p-1,\dots,p-1)$, so Lucas's theorem~\cite{Lucas1878} gives $\binom{s+p^e-1}{p^e-1}\equiv\binom{p-1}{p-1}^e=1\pmod p$. Therefore $p^e\mid L(n,k)$, and hence $L(n,k)=s$.
\end{proof}

Inside the class of \emph{negative-type} $\CAT$ spaces, Theorem~\ref{thm:polytabloid}(2)(a) further yields infinitely many separations, one for each pair of distinct primes, with clique sizes of both parities.

\begin{theorem}\label{thm:twoprime}
For every pair of distinct primes $2\le q<p$, let $n=pq+p-1$ and $k=p$, so that $J(n,k)$ decomposes into $\binom{pq+p-1}{p-1}$ cliques of size $s=pq$. Then
\begin{align*}
L,\,\kappa_{\mathrm{tree}},\,\kappa_{\mathrm{Hilb}},\,\kappa_{\HH}\bigl(J(pq+p-1,p)\bigr)
&\;<\;\frac{p^2q^2}4\binom{pq+p-1}{p-1}\\
&\;=\;\kappa_{\CAT,\mathrm{neg}}\;=\;\kappa\;=\;\kappa_P\;=\;\SDP\;=\;\kappa_m.
\end{align*}
The smallest even-$s$ instance is $J(8,3)$ ($q=2,p=3,s=6$, value $252$); the smallest odd-$s$ instance is $J(19,5)$ ($q=3,p=5,s=15$, value $218025$).
\end{theorem}

\begin{proof}
Since $m=n-k=pq-1\ge5$ and $n-(2k+2)=p(q-1)-3\ge0$, Theorem~\ref{thm:polytabloid}(2)(a) gives all equalities on the right. For the strict inequalities, suppose by Theorem~\ref{thm:sntks}(2) that $\pi\colon\binom{[n]}p\to\{1,2,3\}$ gives every $(p-1)$-subset clique $K_S$ the same balanced profile $(m_1,m_2,m_3)$ ($0\le m_c\le\lfloor pq/2\rfloor$, $\sum m_c=pq$). Fix $c\in\{1,2,3\}$:
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em,itemsep=2pt]
\item Double-counting $(S,T)$ with $S\subset T\in\pi^{-1}(c)$ gives $p|\pi^{-1}(c)|=\binom n{p-1}m_c$. Since $n=qp+(p-1)$ in base~$p$, Lucas's theorem~\cite{Lucas1878} gives $\binom n{p-1}\equiv\binom q0\binom{p-1}{p-1}=1\pmod p$; hence $p\mid m_c$.
\item Fix $R\in\binom{[n]}{p-q}$ and put $W:=[n]\setminus R$, which has size $pq+q-1$. Every $U\in\binom W{q-1}$ yields $R\cup U\in\binom{[n]}{p-1}$, lying in $m_c$ sets $R\cup T'$ of colour $c$ ($T'\in\binom Wq$). Double-counting gives $q\mid\binom{pq+q-1}{q-1}m_c$. Writing $p=\sum_{j=0}^r a_jq^j$ in base~$q$, $pq+(q-1)$ has units digit $q-1$ and higher digits $a_0,\dots,a_r$, so Lucas's theorem~\cite{Lucas1878} gives $\binom{pq+q-1}{q-1}\equiv\binom{q-1}{q-1}\prod_j\binom{a_j}0=1\pmod q$; hence $q\mid m_c$.
\end{enumerate}
Hence $pq\mid m_c$ for each $c$, contradicting $0\le m_c\le\lfloor pq/2\rfloor<pq$ and $\sum m_c=pq$.
\end{proof}

In the $k=4$ family, Theorem~\ref{thm:divisibility} rules out strict negative type on $J(9,4)$ and $J(15,4)$, and Theorem~\ref{thm:j73_gap} gives $\kappa_P<\SDP$ for $J(8,4)$. By contrast, the next two orders $J(10,4)$ and $J(11,4)$ attain $L=\SDP$ via small affine-orbit constructions.

\begin{proposition}\label{prop:j104_j114}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Under $\mathrm{Aff}(\Z_{10})=\langle x\mapsto x+1,\,x\mapsto 3x\rangle$ (order~$40$), $\binom{\Z_{10}}4$ splits into $9$ orbits. Assigning colour~$0$ to the orbits of $\{0,1,2,3\}$ ($20$) and $\{0,1,3,5\}$ ($40$), colour~$1$ to $\{0,1,2,5\}$ ($40$), $\{0,1,3,4\}$ ($10$), and $\{0,2,4,6\}$ ($10$), and colour~$2$ to $\{0,1,2,4\}$ ($40$), $\{0,1,2,6\}$ ($20$), $\{0,1,3,8\}$ ($20$), and $\{0,1,5,6\}$ ($10$) gives every $3$-subset of $\Z_{10}$ the balanced profile $(2,2,3)$, hence $L(J(10,4))=\kappa_{\mathrm{tree}}=\kappa_{\mathrm{Hilb}}=\kappa_{\HH}=\kappa=\kappa_P=\SDP=\kappa_m=1470$.
\item Under $G_{55}=\langle x\mapsto x+1,\,x\mapsto 3x\rangle$ on $\F_{11}$ (order~$55$), $\binom{\F_{11}}4$ splits into $6$ orbits of size~$55$. Assigning colour~$0$ to the orbits of $\{0,1,2,3\}$, $\{0,1,2,5\}$, and $\{0,1,2,8\}$, and colour~$1$ to $\{0,1,2,4\}$, $\{0,1,2,6\}$, and $\{0,1,3,4\}$, gives every $3$-subset of $\F_{11}$ profile $(4,4,0)$, hence $\maxcut(J(11,4))=L=\kappa_{\mathrm{tree}}=\kappa_{\mathrm{Hilb}}=\kappa_{\HH}=\kappa=\kappa_P=\SDP=\kappa_m=2640$.
\end{enumerate}
\end{proposition}

\begin{proof}
Direct check on the $4$ triple-orbits under $\mathrm{Aff}(\Z_{10})$ (representatives $\{0,1,2\}$, $\{0,1,3\}$, $\{0,1,5\}$, $\{0,2,4\}$) and $3$ triple-orbits under $G_{55}$ ($\{0,1,2\}$, $\{0,1,3\}$, $\{0,1,5\}$), checked exhaustively across all $120$ and $165$ triples by the companion script, together with Theorem~\ref{thm:sntks}(2) and Lemma~\ref{lem:hierarchy}.
\end{proof}

We now classify all Johnson graphs $J(n,3)$ ($n\ge4$) without using the Lu--Teirlinck large-set theorem~\cite{Lu83,Lu84,Teirlinck91}, which only covers $n\equiv1,3\pmod6$. We first prove a difference-decomposition lemma.

\begin{lemma}\label{lem:oddeven}
For every integer $m\ge3$, there exist $m$ pairwise distinct triples $(a_j,b_j,c_j)$ ($1\le j\le m$) with $1\le a_j<b_j<c_j\le 2m$ such that:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item each $(a_j,b_j,c_j)$ contains the even integer $2j$ and two distinct odd integers in $\{1,3,\dots,2m-1\}$, and satisfies either $a_j+b_j=c_j$ or $a_j+b_j+c_j=4m$;
\item each odd integer $2x+1$ ($0\le x\le m-1$) appears in exactly two triples, and each even integer $2j$ ($1\le j\le m$) appears in exactly one.
\end{enumerate}
\end{lemma}

\begin{proof}
Represent $2x+1$ by vertex $x\in\{0,\dots,m-1\}$. An edge $(x,y)$ ($0\le x<y\le m-1$) with tag in $\{\mathrm D,\mathrm S,\mathrm W\}$ produces $j\in\{1,\dots,m\}$ (representing $2j$) via: tag $\mathrm D$, $j=y-x$ (so $(2x+1)+2j=2y+1$); tag $\mathrm S$, $j=x+y+1$ (so $(2x+1)+(2y+1)=2j$); tag $\mathrm W$, $j=2m-1-x-y$ (so $(2x+1)+(2y+1)+2j=4m$).

Put $\mathrm{mid}:=\lfloor(m-1)/2\rfloor$, $c_{\mathrm D}:=(m-1)-\mathrm{mid}=\lceil(m-1)/2\rceil$, and $c_{\mathrm W}:=m-\mathrm{mid}=\lceil(m+1)/2\rceil$. Exactly one of $c_{\mathrm D},c_{\mathrm W}$ has the same parity as $m-1$; call it $j_{\mathrm{rep}}$, with tag $\tau\in\{\mathrm D,\mathrm W\}$. Then $t_{\mathrm{flip}}:=(m-1-j_{\mathrm{rep}})/2$ is an integer with $0\le t_{\mathrm{flip}}<\lfloor m/2\rfloor$ for all $m\ge3$ (writing $m=4k+r$, $r\in\{0,1,2,3\}$: $t_{\mathrm{flip}}=k-1$ for $r=0$ and $t_{\mathrm{flip}}=k$ for $r\in\{1,2,3\}$). Take the $m$ tagged edges:
\begin{enumerate}[label=\textup{\arabic*.},leftmargin=2em,itemsep=1pt]
\item $(t,m-1-t)$ for $0\le t\le\lfloor m/2\rfloor-1$, tagged $\mathrm D$ for $t\ne t_{\mathrm{flip}}$ (producing all $j\equiv m-1\pmod2$ in $\{1,\dots,m-1\}\setminus\{j_{\mathrm{rep}}\}$) and $\mathrm S$ for $t=t_{\mathrm{flip}}$ (producing $j=m$);
\item $(t,m-2-t)$ for $0\le t\le\lfloor(m-1)/2\rfloor-1$, tagged $\mathrm D$ (producing all $j\equiv m\pmod2$ in $\{1,\dots,m-2\}$);
\item $(\mathrm{mid},m-1)$, tagged $\tau$ (producing $j_{\mathrm{rep}}$, with $\mathrm{mid}<m-1$ as $m\ge3$).
\end{enumerate}
Every $j\in\{1,\dots,m\}$ occurs exactly once. In~(1), every vertex has degree~$1$ if $m$ is even, and every vertex except $\mathrm{mid}$ has degree~$1$ (degree~$0$ at $\mathrm{mid}$) if $m$ is odd. In~(2), $m-1$ has degree~$0$; among $\{0,\dots,m-2\}$, every vertex has degree~$1$ if $m$ is odd, and every vertex except $\mathrm{mid}$ has degree~$1$ (degree~$0$ at $\mathrm{mid}$) if $m$ is even. Adding~(3) raises the degrees of $\mathrm{mid}$ and $m-1$ by~$1$, making every vertex have degree~$2$. Sorting $\{2x+1,2y+1,2j\}$ for each edge yields the desired $m$ distinct triples.
\end{proof}

\begin{theorem}\label{thm:jn3}
Put $B(n):=\frac{(n-2)^2}4\binom n2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \textbf{Small orders $n\in\{4,5\}$:} $J(4,3)\cong K_4$ satisfies $\maxcut=L=\kappa=\kappa_P=\SDP=\kappa_m=4$, and $J(5,3)\cong\Lambda(K_5)$ satisfies $\maxcut=L=\kappa=\kappa_P=\SDP=\kappa_m=20$.
\item \textbf{All $n\in\{6\}\cup\{n\ge9\}$:}
\[
L(J(n,3))\;=\;\kappa_{\mathrm{tree}}\;=\;\kappa_{\mathrm{Hilb}}\;=\;\kappa_{\HH}\;=\;\kappa\;=\;\kappa_P\;=\;\SDP\;=\;\kappa_m\;=\;B(n).
\]
Furthermore, $\maxcut(J(n,3))=B(n)$ whenever $n\equiv2\pmod4$ ($n\ge6$), whereas whenever $n\equiv0\pmod4$ ($n\ge12$) we have $\maxcut(J(n,3))<L(J(n,3))=B(n)$ despite even clique size $s=n-2$.
\item \textbf{The two exceptions among $n\ge6$ ($n=7$ and $n=8$):}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item $n=7$ \textup{(computer-assisted; quantitative gap in Theorem~\ref{thm:j73_gap})}: $\kappa(J(7,3))\le\kappa_P(J(7,3))\le\frac{525}4-\frac1{45000}<\frac{525}4=\SDP(J(7,3))=\kappa_m(J(7,3))=B(7)$;
\item $n=8$: $L,\kappa_{\mathrm{tree}},\kappa_{\mathrm{Hilb}},\kappa_{\HH}(J(8,3))<252$, whereas $\kappa_{\CAT,\mathrm{neg}}(J(8,3))=\kappa=\kappa_P=\SDP=\kappa_m=B(8)=252$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} $J(4,3)\cong K_4$ has $\maxcut=4=\frac{4^2}4\cdot 1$; $J(5,3)\cong J(5,2)=\Lambda(K_5)$ decomposes into five $K_4$ stars, and decomposing $K_5$ into two $5$-cycles gives a $(2,2)$-bipartition of $\Lambda(K_5)$, hence $\maxcut=20=4\cdot 5$.

\emph{Part~\textup{(3)}.} $n=8$ is Theorem~\ref{thm:twoprime} ($q=2,p=3$); $n=7$ is Theorem~\ref{thm:j73_gap} below.

\emph{Part~\textup{(2)}.} By Theorem~\ref{thm:sntks}(2) and Lemma~\ref{lem:hierarchy}, it suffices to exhibit a map $\pi\colon\binom{[n]}3\to\{0,1,2\}$ giving every pair-clique $K_{ab}\cong K_{n-2}$ the same balanced profile $(m_0,m_1,m_2)$ ($0\le m_i\le\lfloor(n-2)/2\rfloor$) in four cases covering all $n\in\{6\}\cup\{n\ge9\}$:
\begin{itemize}[leftmargin=1.5em,itemsep=3pt]
\item \emph{Case 1: $n=3q$ ($q\ge2$).} Identify $[n]=\Z_3\times\Z_q$ with parts $A_i=\{i\}\times\Z_q$. Set $\pi(T)=0$ if $T\subset A_i$; if $T=\{(0,x),(1,y),(2,z)\}$, set $\pi(T)=1$ if $x+y+z\equiv0\pmod q$, $\pi(T)=2$ if $x+y+z\equiv1\pmod q$, and $0$ otherwise; if $T$ has $2$ vertices in $A_i$ and $1$ in $A_j$ ($j\ne i$), set $\pi(T)=1$ if $j\equiv i+1\pmod3$ and $2$ if $j\equiv i-1\pmod3$. Every pair, whether same-part or cross-part, receives profile $(q-2,q,q)$, which is balanced for $q\ge2$.
\item \emph{Case 2: $n=4k+2$ ($k\ge1$).} Put $r=2k+1$ and identify $[n]=\Z_r\times\Z_2$. Define $\pi(T)\in\{0,1\}$ by $\pi(\{(i,x),(j,y),(l,z)\})=(x+y+z)\bmod2$ for distinct $i,j,l\in\Z_r$, and $\pi(\{(i,0),(i,1),(j,y)\})=0$ if $1\le(j-i)\bmod r\le k$ and $1$ otherwise. Every pair receives profile $(2k,2k,0)$; thus $\maxcut(J(4k+2,3))=B(4k+2)$.
\item \emph{Case 3: $n\ge11$ odd, $3\nmid n$.} On $\Z_n$, each $T=\{a,b,c\}$ ($0\le a<b<c<n$) has cyclic gap triple $g(T)=(b-a,c-b,n+a-c)$, never equilateral as $3\nmid n$. Set $\pi(T)=0$ if $g(T)$ is isosceles; otherwise rotate $g(T)$ cyclically so its unique smallest gap comes first as $(g_{\min},g',g'')$, and set $\pi(T)=1$ if $g'<g''$ (CW) and $2$ if $g'>g''$ (CCW). For $\{0,d\}$ ($1\le d\le(n-1)/2$), reflection $z\mapsto d-z$ pairs CW and CCW scalene triples, while the three isosceles completions $z\in\{-d,2d,d\cdot 2^{-1}\bmod n\}$ are distinct and avoid $\{0,d\}$. Every pair gets profile $(3,\frac{n-5}2,\frac{n-5}2)$, balanced for $n\ge9$.
\item \emph{Case 4: $n=4m$ ($m\ge4$, $3\nmid m$).} On $\Z_{4m}$, start with the chiral map $\pi_0$ of Case~3 and let $\diffs(T)$ be the sorted triple of cyclic pair-distances $\min(g_i,4m-g_i)\in\{1,\dots,2m\}$. For $\{0,d\}$, counting isosceles completions gives $\pi_0$-profile $(2,2m-2,2m-2)$ when $d=2m$ or $d$ is odd, and $(4,2m-3,2m-3)$ when $1\le d<2m$ is even ($z\in\{-d,2d,d/2,d/2+2m\}$). Let $\mathcal S_m$ be the $m$ scalene triples of Lemma~\ref{lem:oddeven}, and set $\pi(T):=0$ if $\diffs(T)\in\mathcal S_m$ and $\pi(T):=\pi_0(T)$ otherwise. Each $(d_1,d_2,d_3)\in\mathcal S_m$ comprises two $\Z_{4m}$-orbits of size $4m$ (one CW and one CCW), shifting every pair of distance $d_i<2m$ by $(+2,-1,-1)$ and every antipodal pair ($d_3=2m$, $2m$ pairs) by $(+4,-2,-2)$. By Lemma~\ref{lem:oddeven}(2), every odd $d$ shifts by $(+4,-2,-2)$, every even $d<2m$ by $(+2,-1,-1)$, and $d=2m$ by $(+4,-2,-2)$. Every pair therefore receives the profile $(6,2m-4,2m-4)$, which is balanced for $m\ge4$.
\end{itemize}
Cases~1--4 cover all residue classes mod~$12$ for $n\in\{6\}\cup\{n\ge9\}$. Finally, if $n=4m\ge12$ had $\maxcut(J(n,3))=B(n)$, a $2$-colouring cutting every $K_{ab}$ in $(2m-1,2m-1)$ would induce, at any fixed $v\in[n]$, a $(2m-1)$-regular graph on the $4m-1$ vertices $[n]\setminus\{v\}$, impossible since $(4m-1)(2m-1)$ is odd.
\end{proof}

Finally, we upgrade the qualitative separations $\kappa_P(J(7,3))<\frac{525}4$ and $\kappa_P(J(8,4))<350$ to rational gaps via quantitative $1$-Lipschitz stability on $\Lambda(K_6)$.

\begin{lemma}\label{lem:lk6_quant}
Let $d$ be any Ptolemaic pseudometric on $E(K_6)=V(\Lambda(K_6))$ with $\Cq(d)\le1$, and let $D_\Lambda:=\frac{75}2-\sum_{E(\Lambda(K_6))}d=\sum_{v=1}^6\delta_v\ge0$, where $\delta_v:=\frac{25}4-\sum_{E(K_v)}d\ge0$ is the defect of the vertex star $K_v\cong K_5$. Then \textup{(computer-assisted, via Theorem~\ref{thm:sixpt}(3))} for any distinct $u,v\in[6]$ and any $1$-Lipschitz function $f\colon E(K_6)\to\R$,
\begin{equation}\label{eq:lk6-lip}
\Bigl|\sum_{e\in K_u}f(e)-\sum_{e\in K_v}f(e)\Bigr|\;\le\;\frac1{3\sqrt{6\sqrt2-8}}\Bigl(9\sqrt3+\frac{25}2\sqrt6\Bigr)\sqrt{D_\Lambda}+\Bigl(3+2\sqrt2+\frac5{3\sqrt{6\sqrt2-8}}\Bigr)D_\Lambda.
\end{equation}
\end{lemma}

\begin{proof}
Let $\mathcal P$ be the $10$ unordered partitions $\{A,B\}$ of $[6]$ into two $3$-sets. For each $\{A,B\}\in\mathcal P$, write $S_{AA},S_{BB},S_{AB}$ for the sums of $d$ on $E(A),E(B)$ and between them, and set $\varepsilon_{AB}:=S_{AB}-S_{AA}-S_{BB}\ge0$ by~\eqref{eq:sixpt-rat}. Put $E=E(\Lambda(K_6))$ and $\overline E=\overline E(\Lambda(K_6))$.

\emph{Step 1.} Testing $\mu_{\mathrm{all}}:=\frac1{15}\mathbf 1_{E(K_6)}$ in $2\mu_{\mathrm{all}}^{\mathsf T}D\mu_{\mathrm{all}}\le1$ gives $\frac4{225}(\sum_Ed+\sum_{\overline E}d)\le1$, so $\sum_{\overline E}d\le\frac{225}4-(\frac{75}2-D_\Lambda)=\frac{75}4+D_\Lambda$. Every edge $\{e,f\}\in E$ spans a unique triangle $e\cup f$ and thus appears once in $E(A)$ or $E(B)$ across $\mathcal P$, while every non-edge $\{e,f\}\in\overline E$ spans a $4$-set and appears between $E(A)$ and $E(B)$ in two partitions of $\mathcal P$. Hence
\begin{equation}\label{eq:lk6-p10}
\sum_{\{A,B\}\in\mathcal P}\varepsilon_{AB}\;=\;2\sum_{\overline E}d-\sum_Ed\;\le\;2\Bigl(\frac{75}4+D_\Lambda\Bigr)-\Bigl(\frac{75}2-D_\Lambda\Bigr)\;=\;3D_\Lambda.
\end{equation}

\emph{Step 2.} By Lemma~\ref{lem:ks_kkt}(1) at $s=5$, $\tau(x,e):=\frac52+\sqrt{\delta_x}-r_{K_x}(e)\ge0$ for all $(x,e)\in[6]\times E(K_6)$. Among the $30$ incident pairs with $x\in e$, we have $\sum_{x\in e}r_{K_x}(e)=2\sum_Ed=75-2D_\Lambda$, and therefore
\[
T_{\mathrm{inc}}:=\sum_{x\in e}\tau(x,e)=5\sum_{x=1}^6\sqrt{\delta_x}+2D_\Lambda.
\]
Across all $90$ pairs $(x,e)$, each unordered $\{e,f\}$ is counted $4$ times; since $2\sum_{\overline E}d\ge\sum_Ed$ by~\eqref{eq:lk6-p10}, we have $\sum_{x\notin e}r_{K_x}(e)=2\sum_Ed+4\sum_{\overline E}d\ge 4\sum_Ed=150-4D_\Lambda$, and hence
\[
T_{\mathrm{noninc}}:=\sum_{x\notin e}\tau(x,e)\le 10\sum_{x=1}^6\sqrt{\delta_x}+4D_\Lambda.
\]

\emph{Step 3.} For $\{A,B\}\in\mathcal P$, put $X:=\sum_{e\in E(A),w\in E(A,B)}d(e,w)$ and $T(U,F):=\sum_{x\in U,e\in F}\tau(x,e)\ge0$. Double-counting gives
\begin{align*}
4S_{AA}+X&=\sum_{x\in A,\,e\in E(A)}r_{K_x}(e)=\frac{45}2+3\sum_{x\in A}\sqrt{\delta_x}-T(A,E(A)),\\
2S_{AB}+X&=\sum_{x\in B,\,e\in E(A)}r_{K_x}(e)=\frac{45}2+3\sum_{x\in B}\sqrt{\delta_x}-T(B,E(A)).
\end{align*}
Subtracting and using $2S_{AB}-4S_{AA}=2(S_{BB}-S_{AA})+2\varepsilon_{AB}$ yields
\begin{align*}
2(S_{BB}-S_{AA})
&\;=\;3\sum_{x\in B}\sqrt{\delta_x}-3\sum_{x\in A}\sqrt{\delta_x}+T(A,E(A))-T(B,E(A))-2\varepsilon_{AB}\\
&\;\le\;3\sum_{x\in B}\sqrt{\delta_x}+T(A,E(A)).
\end{align*}
Swapping $A$ and $B$ and using $\sum_{x\in A}\sqrt{\delta_x},\sum_{x\in B}\sqrt{\delta_x}\le\sqrt{3D_\Lambda}$ gives $2|S_{AA}-S_{BB}|\le 3\sqrt{3D_\Lambda}+T(A,E(A))+T(B,E(B))$.

Fix distinct $u,v\in[6]$, put $W:=[6]\setminus\{u,v\}$, and let $\mathcal P_{u,v}=\{\{A_S,B_S\}:S\in\binom W2\}$ where $A_S=\{u\}\cup S$, $B_S=\{v\}\cup(W\setminus S)$. Across the $6$ partitions in $\mathcal P_{u,v}$, each non-incident pair $(x,e)$ with $x\notin e$ appears in $(A_S\times E(A_S))\cup(B_S\times E(B_S))$ at most \emph{once}, since $e\cup\{x\}$ is a unique triangle; each incident pair $(x,e)$ with $x\in e$ appears at most \emph{three} times ($0$ for $\{u,v\}$, $3$ for $\{u,w\},\{v,w\}$, and $2$ for $\{w_1,w_2\}\subset W$). Summing over $\mathcal P_{u,v}$ and using $\sum_{x=1}^6\sqrt{\delta_x}\le\sqrt{6D_\Lambda}$ yields
\begin{equation}\label{eq:lk6-diff}
\sum_{\{A,B\}\in\mathcal P_{u,v}}|S_{AA}-S_{BB}|\;\le\;\frac12\bigl(18\sqrt{3D_\Lambda}+3T_{\mathrm{inc}}+T_{\mathrm{noninc}}\bigr)\;\le\;\Bigl(9\sqrt3+\frac{25}2\sqrt6\Bigr)\sqrt{D_\Lambda}+5D_\Lambda.
\end{equation}

\emph{Step 4.} Across $\mathcal P_{u,v}$, each $\{u,w\}$ appears thrice in $E(A_S)$, each $\{v,w\}$ thrice in $E(B_S)$, and each $\{w_1,w_2\}\subset W$ once in each, cancelling; adding and subtracting $3f(\{u,v\})$ yields $3(\sum_{K_u}f-\sum_{K_v}f)=\sum_{\mathcal P_{u,v}}(\sum_{E(A)}f-\sum_{E(B)}f)$. Applying $|\sum_{E(A)}f-\sum_{E(B)}f|\le P_{\min}(E(A),E(B))$ together with~\eqref{eq:sixpt-divfree},~\eqref{eq:lk6-p10}, and~\eqref{eq:lk6-diff} establishes~\eqref{eq:lk6-lip}.
\end{proof}

\begin{theorem}\label{thm:j73_gap}
For the two exceptions in Theorem~\ref{thm:all_jnk} \textup{(computer-assisted)},
\[
\kappa(J(7,3))\;\le\;\kappa_P(J(7,3))\;\le\;\frac{525}4-\frac1{45000}\;<\;\frac{525}4\;=\;\SDP(J(7,3))\;=\;\kappa_m(J(7,3)),
\]
\[
\kappa(J(8,4))\;\le\;\kappa_P(J(8,4))\;\le\;350-\frac1{16875}\;<\;350\;=\;\SDP(J(8,4))\;=\;\kappa_m(J(8,4)).
\]
\end{theorem}

\begin{proof}
\emph{Bound on $J(7,3)$:} The $210$ edges of $J(7,3)$ partition into $21$ pair-cliques $K_{ab}\cong K_5$, and each star $S_a=\{T\in\binom{[7]}3:a\in T\}$ induces $J(7,3)[S_a]\cong\Lambda(K_6)$. Let $d$ be Ptolemaic on $V(J(7,3))$ with $\Cq(d)=1$, and suppose for contradiction that $\Delta:=\frac{525}4-\sum_Ed=\sum_{\{a,b\}}\delta_{ab}<\frac1{45000}$. Let $D_a:=\sum_{b\ne a}\delta_{ab}$ be the defect of $S_a$, so $\sum_{a=1}^7 D_a=2\Delta$. Relabel $[7]$ so $D_1\le\dots\le D_7$. Then $5D_1+2D_6\le 2\Delta$, so $D_1+D_6\le\Delta$, and Cauchy--Schwarz gives
\[
\sqrt{D_1}+\sqrt{D_6}\;\le\;\sqrt{\Bigl(\frac15+\frac12\Bigr)(5D_1+2D_6)}\;\le\;\sqrt{\frac75\Delta}.
\]
Choosing $b^*\in[7]\setminus\{1\}$ minimizing $\delta_{1b^*}$ gives $K_0:=K_{1b^*}$ with $\delta_0:=\delta_{1b^*}\le\frac{D_1}6\le\frac\Delta{21}<\frac1{945000}<\frac1{970^2}$, so $\sqrt{\delta_0}<\frac1{970}$.

Put $\tau:=\frac12(\frac12-\sqrt{\delta_0})>\frac{242}{970}$ and $r:=\frac12\tau>\frac{121}{970}$. Form the auxiliary graph $H_\tau$ on $K_0$ joining distinct $x,y\in K_0$ iff $d(x,y)<\tau$. Every connected component of $H_\tau$ has size $\le2$: otherwise a spanning tree of a component of size $\ge3$ would have a vertex $x$ of degree $\ge2$ with $r_{K_0}(x)<2\tau+2=\frac52-\sqrt{\delta_0}$, contradicting Lemma~\ref{lem:ks_kkt}(2) at $s=5$ and $\delta_0<\frac14$. Thus $H_\tau$ partitions $K_0$ into $m\in\{3,4,5\}$ components $C_1,\dots,C_m$ of sizes $k_i:=|C_i|\in\{1,2\}$ ($\sum k_i=5$) with $d(C_i,C_j)\ge\tau=2r$ ($i\ne j$). The open balls $B^\circ(C_i,r)$ are pairwise disjoint, and the $1$-Lipschitz bump functions $f_i(w):=\max(0,r-d(w,C_i))$ satisfy $\sum_{K_0}f_i=k_ir$.

Let $K_{cd}$ ($c<d$) be any pair-clique of $J(7,3)$. If $c=1$, move $K_0\to K_{1d}$ inside $S_1$ (trivially $0$ if $d=b^*$, else via Lemma~\ref{lem:lk6_quant} on $d|_{S_1}$); if $c\ge2$, then $c\le6$ so $D_c\le D_6$, and move $K_0\to K_{1c}$ inside $S_1$ (trivially $0$ if $c=b^*$) and $K_{1c}\to K_{cd}$ inside $S_c$ via Lemma~\ref{lem:lk6_quant}. In either case,
\[
\Bigl|\sum_{w\in K_{cd}}f_i(w)-k_ir\Bigr|\;\le\;K_{\mathrm{sq}}\sqrt\Delta+K_{\mathrm{lin}}\Delta,
\]
where $K_{\mathrm{sq}}:=\frac1{\sqrt{6\sqrt2-8}}(\frac35\sqrt{105}+\frac56\sqrt{210})$ and $K_{\mathrm{lin}}:=3+2\sqrt2+\frac5{3\sqrt{6\sqrt2-8}}$. Using the rational upper bounds $3+2\sqrt2<\frac{204}{35}$, $\frac1{\sqrt{6\sqrt2-8}}<\frac{36}{25}$, $\sqrt{105}<\frac{41}4$, $\sqrt{210}<\frac{29}2$, and $\sqrt\Delta<\frac1{212}$ since $212^2=44944<45000$, we have $K_{\mathrm{sq}}<\frac{36}{25}\cdot\frac{547}{30}=\frac{3282}{125}$, $K_{\mathrm{lin}}<\frac{204}{35}+\frac{12}5=\frac{288}{35}$, and
\[
K_{\mathrm{sq}}\sqrt\Delta+K_{\mathrm{lin}}\Delta\;<\;\frac{3282}{125\cdot 212}+\frac{288}{35\cdot 45000}\;=\;\frac{287599}{2318750}\;<\;\frac{121}{970}\;<\;r.
\]
Hence $\sum_{K_{cd}}f_i>(k_i-1)r$, so $|K_{cd}\cap B^\circ(C_i,r)|\ge k_i$; by disjointness and $\sum k_i=5$, equality $|K_{cd}\cap B^\circ(C_i,r)|=k_i$ holds for every $i$ and every pair-clique $K_{cd}$. Thus the balls $B^\circ(C_i,r)$ partition $V(J(7,3))$; coarsening $(k_1,\dots,k_m)$ to $(2,2,1)$ yields a map $V(J(7,3))\to\{1,2,3\}$ giving every pair-clique $K_{ab}$ the ordered profile $(2,2,1)$. In any such map, colour~$3$ is a Steiner triple system $\mathrm{STS}(7)$ (a Fano plane, $30$ choices; cf.~\cite{Cayley1850}) and colours~$1,2$ must $(2,2)$-bipartition the remaining $28$ vertices across the $21$ $4$-sets $K_{ab}\setminus F$; exhaustive backtracking confirms that none of the $30$ Fano planes admits such a $(2,2)$-bipartition, a contradiction.

\emph{Bound on $J(8,4)$:} The $560$ edges of $J(8,4)$ partition into $56$ triple-cliques $K_T\cong K_5$ ($T\in\binom{[8]}3$), and each of the $8$ stars $S_a=\{A\in\binom{[8]}4:a\in A\}$ induces $J(8,4)[S_a]\cong J(7,3)$, with every triple-clique belonging to exactly~$3$ stars. For any Ptolemaic $d$ on $V(J(8,4))$ with $\Cq(d)=1$, applying the $J(7,3)$ bound to each $d|_{S_a}$ gives
\[
3\sum_{E(J(8,4))}d\;=\;\sum_{a=1}^8\sum_{E(S_a)}d\;\le\;8\,\kappa_P(J(7,3))\;\le\;8\Bigl(\frac{525}4-\frac1{45000}\Bigr)\;=\;1050-\frac1{5625},
\]
whence $\sum_{E(J(8,4))}d\le 350-\frac1{16875}$. The equalities $\SDP=\kappa_m$ come from Theorem~\ref{thm:polytabloid}(1).
\end{proof}

\begin{remark}
By the same induction, averaging over stars, every $J(k+4,k)$ ($k\ge3$) satisfies $\kappa_P(J(k+4,k))\le(\frac{25}4-\frac1{945000})\binom{k+4}{k-1}$. For $k\ge5$, complementation $J(k+4,k)\cong J(k+4,4)$ gives a strictly smaller $K_{k+1}$-clique bound, while $k=1,2$ ($K_5$ and $\Lambda(K_6)$) attain $L=\kappa_P=\SDP=\frac{25}4\binom n{k-1}$; hence $J(7,3)$ and $J(8,4)$ are the only two cases with $n-k=4$ where $\kappa_P<\SDP=\frac{25}4\binom n{k-1}$.
\end{remark}

\begin{corollary}\label{cor:j94}
For $J(9,4)$ ($s=6$, $t=84$),
\begin{align*}
L,\,\kappa_{\mathrm{tree}},\,\kappa_{\mathrm{Hilb}},\,\kappa_{\HH}(J(9,4))&\;<\;756\;=\;\kappa(J(9,4))\;=\;\kappa_{P,\mathrm{neg}}(J(9,4))\\
&\;=\;\kappa_P(J(9,4))\;=\;\SDP(J(9,4))\;=\;\kappa_m(J(9,4)).
\end{align*}
\end{corollary}

\begin{proof}
The strict inequalities and $\kappa=\kappa_P=\SDP=\kappa_m=756$ come from Theorem~\ref{thm:divisibility}(3) and Proposition~\ref{prop:dom}(1). It remains to verify that the negative-type metric $d_0$, with values $(\frac35,\frac9{20},\frac{11}{20},\frac25)$ on $|A\setminus B|=1,2,3,4$, is Ptolemaic on $\binom{[9]}4$, which implies $\kappa_{P,\mathrm{neg}}(J(9,4))=756$. Take four distinct $4$-sets $A,B,C,E\subset[9]$. We have $d_0(A,B)\,d_0(C,E)\le(\frac35)^2=0.36$, while $d_0(X,Y)=0.40$ if $X\cap Y=\emptyset$ and $\ge0.45$ otherwise. If at least two of the four cross-pairs $(A,C),(B,E),(A,E),(B,C)$ intersect, then $d_0(A,C)d_0(B,E)+d_0(A,E)d_0(B,C)\ge\min(2\cdot 0.45\cdot 0.40,\,0.45^2+0.40^2)=0.36$. Otherwise at least three cross-pairs are disjoint, say $A\cap C=B\cap E=A\cap E=\emptyset$. Then $C\cup E\subseteq[9]\setminus A$ (size~$5$) with $C\ne E$ forces $|C\cup E|=5$, $|C\cap E|=3$, and $A=[9]\setminus(C\cup E)$. Next, $B\subseteq[9]\setminus E=A\cup(C\setminus E)$ (size~$5$) with $B\ne A$ forces $B$ to contain the unique element of $C\setminus E$ and $3$ elements of $A$; hence $|B\cap C|=1$, $|B\setminus C|=3$, and $d_0(B,C)=0.55$, so $0.40^2+0.40\cdot 0.55=0.38>0.36$.
\end{proof}

\section{Further Results: the \texorpdfstring{$K_4$}{K4}-Gap Problem, the General-Metric Relaxation, and Exact Evaluations}\label{sec:further}

This section treats exact tripod gaps, quantitative versions of the $K_4$-gap results, Hilbertian stability, the general-metric relaxation $\kappa_m$, and exact values on named families. Each result has a write-up and a pure Python~3 standard-library verifier in a subdirectory of \texttt{anc/}, which we name in each proof. We give full proofs where they are short and proof sketches otherwise. No proof in this paper relies on unpublished work of other authors; where a proof uses a result of the author's preprint~\cite{Tomar26}, the citation says so.

For $t\ge7$ and $\kappa_{\mathcal M}$ as in Section~\ref{sec:intro}, let $g_4^{\mathcal M}(t)$ be the infimum of $4t-\kappa_{\mathcal M}(G)$ over all non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs $G$ with $t$ cliques; we write $g_4^L(t)$ when $\kappa_{\mathcal M}$ is replaced by $L$, and $g_4(t):=g_4^P(t)$. By Lemma~\ref{lem:hierarchy}(1), $g_4(t)\le g_4^{\mathrm{tree}}(t)\le g_4^L(t)$.

\subsection{Exact tripod gaps}\label{ssec:tripod}

\begin{lemma}\label{lem:omega_var}
For every $(x,y,z)\in\R_{\ge0}^3$,
\[
\omega(x,y,z)\;=\;\max\bigl\{xd_{12}+yd_{13}+zd_{23}:d\text{ a pseudometric on }\{1,2,3\},\ \Cq(d)=1\bigr\}.
\]
In particular, $\omega$ is convex.
\end{lemma}

\begin{proof}
The inequality $\ge$ is the construction in the proof of Lemma~\ref{lem:hierarchy}(1). For $\le$, assume $x\ge y\ge z$; if $x=0$ both sides vanish, so let $x>0$. Write $d_{ij}=a_i+a_j$ with $a_i\ge0$, so that the objective is $(x+y)a_1+(x+z)a_2+(y+z)a_3$ and $4\sum_ia_i\lambda_i(1-\lambda_i)=2\lambda^{\mathsf T}D\lambda\le1$ on $\Delta_3$. If $z>0$ and $(x+y)z>xy$, test $\lambda_i=\frac12(1-\frac{u_i}H)$ (notation of Lemma~\ref{lem:hierarchy}), for which $4\lambda_1(1-\lambda_1)=\frac{4xyz(x+y)}{H^2}$ and cyclically, giving the bound $\frac{H^2}{4xyz}$. Otherwise test $\lambda=(\frac12,\frac x{2(x+y)},\frac y{2(x+y)})$, for which $4\lambda_1(1-\lambda_1)=1$ and $4\lambda_2(1-\lambda_2)-\frac{x+z}{x+y}=4\lambda_3(1-\lambda_3)-\frac{y+z}{x+y}=\frac{xy-(x+y)z}{(x+y)^2}\ge0$, giving the bound $x+y$. Convexity holds because $\omega$ is a maximum of linear functions.
\end{proof}

\begin{theorem}\label{thm:g4L}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $t\ge7$, $g_4^L(t)=4t-\omega(2t,2t-1,t+1)=1-\frac{(5t-1)^2}{8t(t+1)(2t-1)}$. This is strictly increasing in $t$, its minimum over all orders is $\frac{1167}{1456}$, attained only at $t=7$, and $\lim_{t\to\infty}g_4^L(t)=1$.
\item Every non-$3$-colourable triangle-decomposed simple graph with $t\ge4$ triangles satisfies $\frac94t-L(G)\ge\frac94t-\omega(t+1,t-1,t-1)=\frac34-\frac1{t+1}$.
\end{enumerate}
\end{theorem}

The bound in~(2) tends to $\frac34$, the value of Grenfell's limiting Ptolemaic gap for triangle decompositions~\cite{Grenfell26a}.

\begin{proof}
\emph{Part~\textup{(1)}.} The upper bound is Theorem~\ref{thm:min_t7}(2). Let $G$ be non-$(2,2)$-bipartitionable and let $V=A\sqcup B\sqcup C$ have sorted cross-edge counts $x=e(A,B)\ge y=e(A,C)\ge z=e(B,C)$. Since $A\mid B\cup C$ fails to $(2,2)$-split some clique, $x+y\le4t-1$. On each $K_4$, the triple $(e_{AB},e_{AC},e_{BC})$ is a permutation of $(4,0,0)$, $(2,2,1)$, $(3,0,0)$, or $(0,0,0)$, so $e_{AB}+e_{AC}+e_{BC}\le5$ and $3e_{AB}+2e_{AC}+2e_{BC}\le12$. Thus $(x,y,z)$ lies in the polytope $\mathcal P_t$ given by $x\ge y\ge z\ge0$, $x+y\le4t-1$, $x+y+z\le5t$, and $3x+2y+2z\le12t$, and by Lemma~\ref{lem:omega_var} it suffices to compare $\omega$ at its vertices. For $t\ge7$ these are $(0,0,0)$, $(4t-1,0,0)$, $(2t-\frac12,2t-\frac12,0)$, $(\frac53t,\frac53t,\frac53t)$, $(2t,\frac32t,\frac32t)$, $(4t-4,3,3)$, $(2t-\frac12,2t-\frac12,t+1)$, and $(2t,2t-1,t+1)$, with $\omega$-values $0$, $4t-1$, $4t-1$, $\frac{15}4t$, $\frac{121}{32}t$, and $4t-1$ plus $\frac9{16(t-1)}$, $\frac{25}{16(t+1)}$, and $\frac{(5t-1)^2}{8t(t+1)(2t-1)}$, respectively. The differences $\frac{25}{16(t+1)}-\frac9{16(t-1)}=\frac{16t-34}{16(t^2-1)}$ and $\frac{(5t-1)^2}{8t(t+1)(2t-1)}-\frac{25}{16(t+1)}=\frac{5t+2}{16t(t+1)(2t-1)}$ are positive, so the last vertex maximizes $\omega$. Monotonicity follows from the logarithmic derivative $-\frac{10t^3-6t^2+3t+1}{t(t+1)(2t-1)(5t-1)}<0$ of $\frac{(5t-1)^2}{t(t+1)(2t-1)}$, and Theorem~\ref{thm:min_t7}(1) excludes $t\le6$.

\emph{Part~\textup{(2)}.} The same argument applies to the polytope $x\ge y\ge z\ge0$, $x+y\le2t$, $x+y+z\le3t-1$, $2x+y+z\le4t$, whose $\omega$-maximal vertex is $(t+1,t-1,t-1)$. The vertex enumerations, symbolic in $t$, are checked in \texttt{anc/tripod\_gaps}.
\end{proof}

\begin{proposition}[Computer-assisted]\label{prop:census7}
Up to isomorphism and isolated vertices, there are exactly seven non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs with $t=7$, with pairwise distinct degree sequences. Six of them, including $F_7$, have $\maxcut=27$ and $L=\frac{39601}{1456}=28-g_4^L(7)$. The seventh has $13$ vertices, one in four cliques and twelve in two cliques each, and has $\maxcut=26$ and $L=\frac{961}{36}=28-\frac{47}{36}$.
\end{proposition}

\begin{proof}[Proof sketch]
As in the proof of Theorem~\ref{thm:min_t7}(1), the dual linear hypergraph on $[7]$ covers every point $3$ or $4$ times; degree counts exclude dual cliques of size at least $5$ and allow at most one dual $K_4$. The remaining $528+10675$ completions are enumerated in \texttt{anc/tripod\_gaps}, with $\maxcut$ and $L$ computed by dynamic programming.
\end{proof}

\subsection{Diameter collapse, metric trees, and the constant \texorpdfstring{$\frac1{30}$}{1/30}}\label{ssec:trees}

For even $s=2m\ge2$, an $(m,m)$-bipartition of a $K_s$-decomposed graph splits every clique into halves, and $\nu_s^*(G)$ is defined as $\nu_4^*(G)$ in Section~\ref{sec:s4} with $(2,2)$ replaced by $(m,m)$. The defects $\delta_K$ are as in Lemma~\ref{lem:ks_kkt}. The following packing version of Theorem~\ref{thm:diam1} does not depend on~$t$.

\begin{theorem}\label{thm:diam_quant}
Let $s=2m\ge2$, let $G=(V,E)$ be $K_s$-decomposed with $t$ cliques, and let $d$ be a Ptolemaic pseudometric on $V$ with $\Cq(d)=1$ and $\diam(V,d)=1-\varepsilon$, $\varepsilon\in[0,1)$. Then
\[
\frac{s^2}4t-\sum_Ed\;\ge\;\sup_{\eta\in(0,\frac1{s+1}]}(1-\eta)^s\Bigl(1-\frac{s^2\sqrt\varepsilon}{2(1-\sqrt\varepsilon)\eta(1-\eta)}\Bigr)_+\nu_s^*(G)\;\ge\;\bigl(1-2s^{3/2}\varepsilon^{1/4}\bigr)_+\nu_s^*(G),
\]
and for $s=4$ the right-hand side can be replaced by $(1-13\,\varepsilon^{1/4})_+\,\nu_4^*(G)$.
\end{theorem}

\begin{proof}[Proof sketch]
With $d(p,q)=1-\varepsilon$, Lemma~\ref{lem:ks_kkt}(1) and Ptolemy's inequality, as in the proof of Theorem~\ref{thm:diam1}, give $d(u,v)\le(1+\rho)(x_u(1-x_v)+x_v(1-x_u))$ with $x_v=\frac{d(v,p)}{1+\sqrt\varepsilon}\in[0,1]$ and $\rho=\frac{2\sqrt\varepsilon}{1-\sqrt\varepsilon}$. On each clique, $\frac{s^2}4-\sum_{i<j}(x_i(1-x_j)+x_j(1-x_i))=\frac14(\sum_iy_i)^2+\frac14\sum_i(1-y_i^2)$ with $y_i=2x_i-1$ is nonnegative and multiaffine; rounding the coordinates within $\eta$ of $\{0,1\}$ and then rounding randomly shows that each obstruction carries defect at least the stated factor, and summing against a fractional packing concludes \textup{(}\texttt{anc/limiting\_gap}\textup{)}.
\end{proof}

\begin{theorem}\label{thm:tree_gap}
Let $G=(V,E)$ be $K_4$-decomposed with $t$ cliques.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $d$ is induced by a map into a metric tree, $\Cq(d)=1$, and some clique $Q^*$ has $\delta_{Q^*}=0$, then the subtree spanned by $Q^*$ is a double star whose four legs have mean length $x\in[0,\frac13]$, and $4t-\sum_Ed\ge(1+x)\nu_4^*(G)\ge\nu_4^*(G)$.
\item For every $W\in(0,\nu_4^*(G)]$, $4t-\kappa_{\mathrm{tree}}(G)\ge(1-15(W/t)^{1/12})_+W$. In particular, $4t-\kappa_{\mathrm{tree}}(G)\ge1-15t^{-1/12}$ if $G$ admits no $(2,2)$-bipartition, and $\lim_{t\to\infty}g_4^{\mathrm{tree}}(t)=1$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
By Buneman's four-point condition~\cite{Buneman74}, the subtree spanned by a clique $Q^*$ of minimum defect is a double star. The capacity bound keeps all vertices near it, and the edge sum of every clique splits into a bridge term, bounded as in Theorem~\ref{thm:diam_quant}, and a leg term, bounded by the expected number $\mathbb E[m_c(Q)]$ of monochromatic edges under a random $4$-colouring by legs. For any $4$-colouring, the three $(2,2)$-partitions $\sigma_r$ of the colours satisfy $\sum_{r=1}^3(4-\mathrm{cut}_{\sigma_r}(Q))=2m_c(Q)$, so each obstruction has at least two monochromatic edges. This gives~(1). For~(2), with $u=(W/t)^{1/12}$, either the legs are short and Theorem~\ref{thm:diam_quant} applies, or a rounding argument applies. The limit follows from~(2) with $W=1$ and $g_4^{\mathrm{tree}}\le g_4^L<1$ \textup{(}\texttt{anc/limiting\_gap}\textup{)}.
\end{proof}

\begin{theorem}[Computer-assisted]\label{thm:c4_30}
For every $K_4$-decomposed simple graph $G$ with $t$ cliques, $4t-\kappa(G)\ge4t-\kappa_P(G)\ge\frac1{30}\nu_4^*(G)$. In particular, $\kappa_P(G)\le4t-\frac1{30}$ if $G$ admits no $(2,2)$-bipartition, and $\frac1{30}\le c_4^*\le\frac{1167}{1456}$.
\end{theorem}

\begin{proof}[Proof sketch]
The packing statement follows from the uniform one as in Theorem~\ref{thm:uniform}(2). Suppose $G$ is connected and non-$(2,2)$-bipartitionable and $\Delta:=4t-\sum_Ed<\frac1{30}$. We modify the proof of Theorem~\ref{thm:uniform}(1) in three ways.
(i)~The bootstrap of Theorem~\ref{thm:bowtie}(2), rerun at $\varepsilon=\frac1{30}$ with nine iterations, gives $P_{\min}\le\frac{487}{100}(\delta_{K_1}+\delta_{K_2})$ for cliques sharing a vertex.
(ii)~The base clique is a weighted centroid $Q_c$ of a spanning tree of the clique-intersection graph with weights $\delta_K$, so that, with $x:=\delta_{Q_c}$, every tree path from $Q_c$ has $\sum_j(\delta_{Q_{j-1}}+\delta_{Q_j})\le\min(\Delta+x,2\Delta-x)$.
(iii)~For opposite-pair averages $a\ge b\ge c$ of a $4$-point set with $\Cq\le1$ and defect $x\le1$, testing $\lambda=(\frac14+\varepsilon,\frac14+\varepsilon,\frac14-\varepsilon,\frac14-\varepsilon)$ shows that opposite edges with average $\alpha$ differ by at most $2\max(\frac x4,\sqrt{x(1-\alpha)_+})$. Combined with Ptolemy's inequality this gives $2b^2\ge(2-\frac x2-2b)^2+x(2-\frac x2-2b)-x$ when $b\le1-\frac x4$; hence $b>\frac{291}{500}$ for $x\le\frac1{60}$ and $b>\frac{579}{1000}$ for $x<\frac1{30}$. The balls around the two opposite pairs of $Q_c$ then have radius exceeding $\frac{487}{100}\min(\Delta+x,2\Delta-x)$ on both ranges of~$x$, and telescoping gives a $(2,2)$-bipartition. Theorem~\ref{thm:bowtie}(2) rests on Theorem~\ref{thm:sixpt}(3), which is computer-assisted; the iterations and brackets are checked in \texttt{anc/limiting\_gap}.
\end{proof}

\subsection{Hilbert spaces}\label{ssec:hilbert}

Four points $z_0,\dots,z_3$ of a real Hilbert space $\mathcal H$ form a \emph{disphenoid} if opposite edges have equal lengths $a=\|z_0-z_1\|=\|z_2-z_3\|$, $b=\|z_0-z_2\|=\|z_1-z_3\|$, $c=\|z_0-z_3\|=\|z_1-z_2\|$, with $S_1:=a+b+c>0$. Its centroid $o$ satisfies $\|z_k-o\|=R:=\sqrt{(a^2+b^2+c^2)/8}$.

\begin{theorem}\label{thm:voronoi}
For every disphenoid $Q^*\subset\mathcal H$ and every $p\in\mathcal H$,
\[
R^2-\|p-o\|^2\;\ge\;\frac13\min_k\|p-z_k\|^2-2R^2\Bigl[\Bigl(\frac1{S_1}\sum_{k=0}^3\|p-z_k\|\Bigr)^2-1\Bigr].
\]
\end{theorem}

\begin{proof}[Proof sketch]
Since $\sum_k\|p-z_k\|^2=4(\|p-o\|^2+R^2)$, it suffices to show $(a^2+b^2+c^2)(\sum_kd_k)^2-S_1^2\sum_kd_k^2\ge\frac43S_1^2\min_kd_k^2$ on the cone of $(d_k)\in\R_{\ge0}^4$ satisfying the twelve Ptolemy inequalities on $\{p\}\cup Q^*$. Where $d_0$ is minimal this is a second-order cone condition, so it suffices to check the classified extreme rays \textup{(}\texttt{anc/hilbert\_k4\_gap}\textup{)}.
\end{proof}

\begin{theorem}\label{thm:hilb_gap}
Let $Q^*\subset\mathcal H$ be a regular tetrahedron of side $\frac23$ and $\mathcal W(Q^*):=\{p:\sum_{z\in Q^*}\|p-z\|\le2\}$. For every $K_4$-decomposed simple graph $G=(V,E)$ with $t$ cliques and every $f\colon V\to\mathcal W(Q^*)$, $4t-\sum_{uv\in E}\|f(u)-f(v)\|\ge\frac16\nu_4^*(G)$.
\end{theorem}

The hypothesis is natural: if $f(V)\cup Q^*$ has capacity at most~$1$, then testing $\lambda=(1-\alpha)\mu_{Q^*}+\alpha\delta_{f(v)}$ and letting $\alpha\to0^+$ shows $f(v)\in\mathcal W(Q^*)$ for every $v\in V$.

\begin{proof}
Put $o=0$ and $z_0=u+v+w$, $z_1=u-v-w$, $z_2=-u+v-w$, $z_3=-u-v+w$ with $u,v,w$ orthogonal of squared norm $\frac1{18}$, so $R^2=\frac16$. For the image $\{p_1,\dots,p_4\}$ of a clique $Q$, write $p_i=z_{\chi_i}+\xi_i$ with $z_{\chi_i}$ a nearest vertex, and $n_k:=|\{i:\chi_i=k\}|$. Cauchy--Schwarz and $\sqrt S\le4+\frac{S-16}8$ give $4-\sum_{i<j}\|p_i-p_j\|\ge3\sum_i(\frac16-\|p_i\|^2)+\frac34\|\sum_ip_i\|^2$, and Theorem~\ref{thm:voronoi} gives $3(\frac16-\|p_i\|^2)\ge\|\xi_i\|^2$. With $S_Z=\sum_kn_kz_k$ and $\Xi=\sum_i\xi_i$, we get $\sum_i\|\xi_i\|^2+\frac34\|S_Z+\Xi\|^2\ge\frac14\|\Xi\|^2+\frac34\|S_Z+\Xi\|^2\ge\frac3{16}\|S_Z\|^2$. For the three bipartitions $\sigma_r$ of $\{0,1,2,3\}$ into pairs, $(n_0+n_1-n_2-n_3)^2=4(4-\mathrm{cut}_{\sigma_1}(Q))$ and cyclically, so $\frac3{16}\|S_Z\|^2=\frac1{24}\sum_r(4-\mathrm{cut}_{\sigma_r}(Q))$. Each obstruction $\mathcal F$ has $\sum_{Q\in\mathcal F}(4-\mathrm{cut}_{\sigma_r}(Q))\ge1$ for each $r$, and $\sum_r(4-\mathrm{cut}_{\sigma_r}(Q))=\sum_kn_k^2-4$ is even, so $\sum_{Q\in\mathcal F}\sum_r(4-\mathrm{cut}_{\sigma_r}(Q))\ge4$. Summing against a fractional packing gives the bound $\frac4{24}\nu_4^*(G)$.
\end{proof}

\begin{theorem}\label{thm:hilb_rigid}
Let $Q_1,Q_2\subset\mathcal H$ be $4$-point multisets with $\Cq(Q_1\cup Q_2)\le1$ and $\sum_{\{q,q'\}\subseteq Q_i}\|q-q'\|=4-\delta_i$, $\delta_i\in[0,1]$. Then their Hausdorff distance is at most $6(\delta_1^{1/8}+\delta_2^{1/8})$.
\end{theorem}

\begin{proof}[Proof sketch]
Each $Q_i$ is within mean squared distance $\frac{3\sqrt2}4\sqrt{\delta_i}$ of a disphenoid with the same centroid and mean squared radius, constructed with the Powers--St{\o}rmer inequality; testing the capacity of $Q_1\cup Q_2$ and applying Theorem~\ref{thm:voronoi} to both disphenoids gives the rate \textup{(}\texttt{anc/hilbert\_k4\_gap}\textup{)}.
\end{proof}

\begin{theorem}\label{thm:hilb_all_s}
For $s\ge3$, put $M_s:=\lfloor(s+1)^2/4\rfloor$ and $c_s:=\frac\pi{32M_ss^2(s-1)^2}$. By Theorem~\ref{thm:sntks}(2), a $K_s$-decomposed simple graph $G$ without isolated vertices has $\kappa_{\mathrm{Hilb}}(G)<\frac{s^2}4t$ if and only if no map $V\to\{1,2,3\}$ gives all cliques the same profile $(m_1,m_2,m_3)$ with $\max_im_i\le\lfloor s/2\rfloor$. Then every such $G$ satisfies $\kappa_{\mathrm{Hilb}}(G)\le\frac{s^2}4t-c_s$.
\end{theorem}

\begin{proof}[Proof sketch]
The proof compares energy distance with $W_\infty$ distance in a dimension-free way, using Gaussian projections and Hall's theorem; see \texttt{anc/hilbert\_all\_s\_gap}.
\end{proof}

For $s\ge5$, some of these graphs have $\kappa=\kappa_P=\frac{s^2}4t$ by Theorem~\ref{thm:dichotomy} and Proposition~\ref{prop:counterex}, so Theorem~\ref{thm:hilb_all_s} separates $\kappa_{\mathrm{Hilb}}$ from $\kappa$ by a uniform constant.

\subsection{The general-metric relaxation \texorpdfstring{$\kappa_m$}{kappa\_m} and \texorpdfstring{$\CAT$}{CAT(0)} spaces on expanders}\label{ssec:kappam}

If $E\ne\emptyset$, then $\kappa_m(G)\le|E|$ (test $\lambda=\frac12(\mathbf 1_{\{u\}}+\mathbf 1_{\{v\}})$) and $\maxcut(G)>\frac12|E|$ (a random bipartition has expected cut $\frac12|E|$, and the empty cut has weight $0$). Hence for every $\kappa_{\mathcal M}\in\{\maxcut,L,\kappa_{\mathrm{tree}},\kappa_{\mathrm{Hilb}},\kappa_{\HH},\kappa_{\CAT,\mathrm{neg}},\kappa_{P,\mathrm{neg}},\SDP\}$,
\begin{equation}\label{eq:ceiling_ub}
\kappa_m(G)/\kappa_{\mathcal M}(G)\;\le\;\kappa_m(G)/\maxcut(G)\;<\;2.
\end{equation}
For integers $R\ge2$ and $r\in(0,1)$, with graph distance $\ell$, put $D_{r,R}(u,u)=0$, $D_{r,R}(u,v)=\frac12+(-1)^{\ell(u,v)-1}\frac{r^{\ell(u,v)}-r^R}{2(1-r^R)}$ if $1\le\ell(u,v)<R$, and $D_{r,R}(u,v)=\frac12$ if $\ell(u,v)\ge R$, including $\ell(u,v)=\infty$.

\begin{lemma}\label{lem:girth_metric}
Let $G=(V,E)$ have $E\ne\emptyset$, maximum degree at most $\Delta\ge2$, and girth at least $4(R-1)(M-1)+1$ with $R,M\ge2$, and let $r\in(0,1)$. Then $D_{r,R}$ is a metric, equal to $1-\frac{1-r}{2(1-r^R)}$ on edges, with $\Cq(D_{r,R})<1+r^R+\frac{4\Delta^{R-1}}M$. Hence $\kappa_m(G)/|E|>(1-\frac{1-r}{2(1-r^R)})/(1+r^R+\frac{4\Delta^{R-1}}M)$, and if $R\ge4$ and the girth is at least $16R^2\Delta^{R-1}$, then $\kappa_m(G)/|E|>1-\frac{\ln R+2}R$.
\end{lemma}

\begin{proof}[Proof sketch]
The triangle inequality reduces, using odd girth at least $2R+1$, to convexity of $t\mapsto r^t$. On a tree, $r^{\mathrm{dist}(u,v)}$ is a Gram matrix of unit vectors (add leaves via $x_v=rx_p+\sqrt{1-r^2}\,e_{\mathrm{new}}$), so trees have capacity at most $1+r^R$. For $\mu\in\Delta_V$, the at most $M$ vertices with $\mu_v\ge\frac1M$ form groups inside isometric tree balls, mutually at distance at least $R$, while the remaining mass contributes at most $\frac{4\Delta^{R-1}}M$. Choose $r=1-\frac{\ln R}R$ and $M=\lceil4R\Delta^{R-1}\rceil$ \textup{(}\texttt{anc/metric\_gap\_ceiling\_2}\textup{)}.
\end{proof}

\begin{theorem}\label{thm:ceiling2}
Let $p\equiv1\pmod4$ be prime and let $X^{p,q}$ be the non-bipartite $(p+1)$-regular Ramanujan graphs of Lubotzky, Phillips, and Sarnak~\cite{LPS88}, for primes $q\equiv1\pmod4$ with $(\frac pq)=1$ and $q>2\sqrt p$. Then $\kappa_m(X^{p,q})/|E(X^{p,q})|\to1$ and $\liminf_{q\to\infty}\kappa_m(X^{p,q})/\SDP(X^{p,q})\ge\frac{2(p+1)}{(\sqrt p+1)^2}$. Consequently, for every $\kappa_{\mathcal M}$ in~\eqref{eq:ceiling_ub}, $\sup_G\kappa_m(G)/\kappa_{\mathcal M}(G)=2$ over graphs with at least one edge, and the supremum is not attained.
\end{theorem}

\begin{proof}
By quadratic reciprocity and Dirichlet's theorem, every prime $q\equiv1\pmod{4p}$ is admissible. The graphs $X^{p,q}$ have girth at least $2\log_pq$ and smallest eigenvalue $\lambda_{\min}\ge-2\sqrt p$~\cite{LPS88}. For $X\succeq0$ with unit diagonal, $\sum_{uv\in E}\frac{1-X_{uv}}2=\frac{|E|}2-\frac14\langle A,X\rangle\le\frac{|E|}2-\frac n4\lambda_{\min}$, so $\SDP(X^{p,q})\le\frac{(\sqrt p+1)^2}{2(p+1)}|E|$, and Lemma~\ref{lem:girth_metric} gives $\kappa_m/|E|\to1$. Letting $p\to\infty$ and using $\maxcut\le\kappa_{\mathcal M}\le\SDP$ (Lemma~\ref{lem:hierarchy}) together with~\eqref{eq:ceiling_ub} concludes.
\end{proof}

By homogeneity, $\kappa_m(G)=\max\{\sum_Ed:\Cq(d)\le1\}$, where $\Cq(d)\le1$ means that $J-2D$ is copositive ($J$ the all-ones matrix). For an integer $r\ge0$ let $\Delta_V^{(r+2)}:=\Delta_V\cap\frac1{r+2}\Z^V$ and define the linear program
\[
\kappa_m^{(r)}(G)\;:=\;\max\Bigl\{\sum_Ed:d\text{ a pseudometric on }V,\ 2\mu^{\mathsf T}D\mu\le\tfrac{r+1}{r+2}\ \text{for all }\mu\in\Delta_V^{(r+2)}\Bigr\}.
\]

\begin{theorem}\label{thm:polya}
Let $G$ have $n\ge2$ vertices and let $r\ge0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every pseudometric $d$ and $\alpha\in\Z_{\ge0}^V$ with $|\alpha|=r+2$, the coefficient of $y^\alpha$ in $(\sum_ky_k)^r\,y^{\mathsf T}(J-2D)y$ is $\frac{r!}{\alpha!}((r+2)(r+1)-2\alpha^{\mathsf T}D\alpha)$.
\item $\kappa_m^{(r)}(G)\le\kappa_m(G)\le\frac{r+2}{r+1}\kappa_m^{(r)}(G)$, and $\kappa_m^{(r)}(K_{r+2})=\frac{r+1}{r+2}\kappa_m(K_{r+2})$.
\item For $\varepsilon\in(0,1)$ and $r=\lceil1/\varepsilon\rceil-1$, the linear program $\kappa_m^{(r)}(G)$ has $\binom n2$ variables and $\binom{n+r+1}{r+2}+3\binom n3$ constraints (grid and triangle inequalities, which imply nonnegativity for $n\ge3$), is solvable in time $n^{O(1/\varepsilon)}$, and satisfies $(1-\varepsilon)\kappa_m(G)\le\kappa_m^{(r)}(G)\le\kappa_m(G)$. Thus $\kappa_m$ admits a polynomial-time approximation scheme.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part~\textup{(1)}.} By the multinomial theorem the coefficient is $\frac{r!}{\alpha!}(\alpha^{\mathsf T}(J-2D)\alpha-\sum_i\alpha_i(J-2D)_{ii})$, and $D_{ii}=0$.
\emph{Part~\textup{(2)}.} If $d$ is feasible, all coefficients in~(1) are nonnegative, so $y^{\mathsf T}(J-2D)y\ge0$ on $\R^V_{\ge0}$, that is, $\Cq(d)\le1$. Conversely, if $\Cq(d)\le1$, then $\frac{r+1}{r+2}d$ is feasible. On $K_n$, symmetrization reduces both programs to uniform metrics $d\equiv\delta$; $\kappa_m(K_n)=\frac{n^2}4$ by Lemma~\ref{lem:hierarchy}(2) and $\delta=\frac n{2(n-1)}$, while for $n=r+2$ the binding grid point $\alpha=\mathbf 1$ gives $\delta\le\frac12$, that is, $\kappa_m^{(r)}(K_{r+2})=\frac{(r+2)(r+1)}4$.
\emph{Part~\textup{(3)}.} The grid constraints are $2\alpha^{\mathsf T}D\alpha\le(r+2)(r+1)$, and rational linear programs are solvable in polynomial time~\cite{Khachiyan79}; finally $\frac{r+1}{r+2}>1-\varepsilon$.
\end{proof}

Part~(1) is the description of P\'olya's inner approximation of the copositive cone by Bomze and de~Klerk~\cite{BdK02} and de~Klerk and Pasechnik~\cite{dKP02}, specialized to the zero-diagonal matrices $J-2D$, for which the diagonal correction is the constant $r+2$; Bomze and de~Klerk used such grids for standard quadratic optimization with a fixed matrix. Theorem~\ref{thm:polya} contrasts with Theorem~\ref{thm:apx}(2), by which $\kappa$ and $\kappa_P$ are APX-hard on $K_4$-decomposed graphs. These results on $\kappa_m$ hold for positive rational edge weights \textup{(}\texttt{anc/metric\_gap\_ceiling\_2}, \texttt{anc/polya\_parrilo\_ptas}\textup{)}.

In contrast with $\SDP$, the $\CAT$ relaxation stays well above $\frac12|E|$ on some spectral expanders. Write $\delta_{\min}(G)\ge1$ for the minimum degree and $\sigma(G):=\max(|\lambda_2(G)|,|\lambda_n(G)|)$, where $\lambda_1\ge\dots\ge\lambda_n$ are the adjacency eigenvalues. For a prime power $q$, the Erd\H{o}s--R\'enyi polarity graph $\mathrm{ER}_q$ has the $n=q^2+q+1$ points of $\mathrm{PG}(2,q)$ as vertices, with $x\sim y$ if and only if $x\ne y$ and $x^{\mathsf T}y=0$.

\begin{corollary}\label{cor:expander_cat0}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Every finite simple $C_4$-free graph $G$ with $E\ne\emptyset$ satisfies $\kappa(G)>\bigl(1-\frac{\sqrt2}4\bigr)|E|$.
\item For every prime power $q$, $\mathrm{ER}_q$ is $C_4$-free with $|E|=\frac{q(q+1)^2}2$, minimum degree $q$, $\sigma(\mathrm{ER}_q)\le\sqrt q+1$, and $\SDP(\mathrm{ER}_q)\le\frac{|E|}2+\frac{n(\sqrt q+1)}4$; hence
\[
\frac{\kappa(\mathrm{ER}_q)}{\SDP(\mathrm{ER}_q)}\;>\;\frac{2-\frac{\sqrt2}2}{1+\frac{(q^2+q+1)(\sqrt q+1)}{q(q+1)^2}}\;\longrightarrow\;2-\frac{\sqrt2}2,
\]
and $\kappa(\mathrm{ER}_q)>\SDP(\mathrm{ER}_q)$ for every prime power $q\ge17$.
\item Consequently, there is no constant $C$ such that $\kappa(G)\le\bigl(\frac12+C\,\sigma(G)/\delta_{\min}(G)\bigr)|E|$ for all finite simple graphs $G$ without isolated vertices. By contrast, $\SDP(G)\le\bigl(\frac12+\frac12\sigma(G)/\delta_{\min}(G)\bigr)|E|$ for every such $G$.
\end{enumerate}
\end{corollary}

\begin{proof}
\emph{Part~\textup{(1)}.} Fix $\delta\in(0,\sqrt2-1]$ and let $d_\delta(u,v):=1+\delta\,\mathbf 1_{uv\in E}$ for $u\ne v$. Choose $\rho,a\ge0$ with $2\rho^2=\delta(2+\delta)$ and $4a^2=2-(1+\delta)^2$. At $\delta=\sqrt2-1$ we have $a=0$ and the star factor is a single point. Map $v$ to $(\ell_v,\rho e_v)$ in the $\ell_2$-product of the metric star with $|V|$ legs of length $a$ (leaf $\ell_v$) and the complex $K_G(\rho)$ of Proposition~\ref{prop:cubical}. This product is $\CAT$~\cite[II.1.15]{BH99}, and by Proposition~\ref{prop:cubical} squared distances are $4a^2+4\rho^2=(1+\delta)^2$ on edges and $4a^2+2\rho^2=1$ on non-edges. Since $2\lambda^{\mathsf T}D_\delta\lambda=2(1-\|\lambda\|_2^2+\delta\lambda^{\mathsf T}A_G\lambda)$, it remains to show that $\delta\lambda^{\mathsf T}A_G\lambda-\|\lambda\|_2^2<\frac{\delta^2}{2\delta+1}$ on $\Delta_V$ for $\delta\in(0,1)$. At a maximizer $\lambda$ with value $M>0$, let $v_0$ carry the largest weight $\lambda_0$ and let $N$ be its neighbourhood in the support. The KKT conditions give $\lambda(N)=\frac{M+\lambda_0}\delta$. By $C_4$-freeness, $G[N]$ is a matching and every other support vertex has at most one neighbour in $N$; summing the KKT conditions over $N$ gives $M\lambda(N)<\delta\lambda_0(1-\lambda_0)$, hence $M^2+(M-\delta^2)\lambda_0+\delta^2\lambda_0^2<0$, which forces, after completing the square in $\lambda_0$, $M<\frac{\delta^2}{2\delta+1}$. Thus $\Cq(d_\delta)<2(1+\frac{\delta^2}{2\delta+1})$, and $\delta=\sqrt2-1$ gives $\kappa(G)>\frac{(1+\delta)(2\delta+1)}{2(1+\delta)^2}|E|=(1-\frac{\sqrt2}4)|E|$.

\emph{Part~\textup{(2)}.} The polarity matrix $B_{xy}:=\mathbf 1_{x^{\mathsf T}y=0}$ satisfies $B^2=qI+J$ and $B\mathbf 1=(q+1)\mathbf 1$, so its other eigenvalues are $\pm\sqrt q$, and $A_{\mathrm{ER}_q}=B-D_{\mathrm{abs}}$, where $D_{\mathrm{abs}}$ is the $0/1$ diagonal matrix of the $q+1$ absolute points. Two distinct points have exactly one common neighbour in $B$, so $\mathrm{ER}_q$ is $C_4$-free; absolute points have degree $q$ and the others $q+1$. Since $0\preceq D_{\mathrm{abs}}\preceq I$, Weyl's inequalities give $\lambda_i(B)-1\le\lambda_i(A_{\mathrm{ER}_q})\le\lambda_i(B)$, so $\sigma(\mathrm{ER}_q)\le\sqrt q+1$. For $X\succeq0$ with unit diagonal, $\sum_{uv\in E}\frac{1-X_{uv}}2=\frac{|E|}2-\frac14\langle A_{\mathrm{ER}_q},X\rangle\le\frac{|E|}2+\frac n4(\sqrt q+1)$. Dividing Part~(1) by this bound gives the ratio. Its denominator decreases in $q$ (\texttt{anc/c4free\_cat0\_k2t}), and the threshold $q\ge17$ is checked by squaring integers in \texttt{anc/c4free\_cat0\_k2t}.

\emph{Part~\textup{(3)}.} By Part~(2), $\sigma(\mathrm{ER}_q)/\delta_{\min}(\mathrm{ER}_q)\le(\sqrt q+1)/q\to0$, while $\kappa(\mathrm{ER}_q)/|E|>1-\frac{\sqrt2}4>\frac12$ by Part~(1). For the $\SDP$ bound, every $X\succeq0$ with unit diagonal satisfies $\langle A_G,X\rangle\ge\lambda_n(G)\operatorname{tr}X\ge-\sigma(G)\,n$, so $\SDP(G)=\max_X\bigl(\frac{|E|}2-\frac14\langle A_G,X\rangle\bigr)\le\frac{|E|}2+\frac{\sigma(G)n}4$, and $n\le2|E|/\delta_{\min}(G)$.
\end{proof}

Grenfell~\cite{Grenfell26b} studied asymptotic $\CAT$ edge sums on expanders and showed that $\frac1{\sqrt2}$ is the sharp limiting supremum of $\kappa/|E|$ over regular graphs whose normalized second eigenvalue tends to~$0$, attained when the girth also tends to infinity, which also excludes a constant~$C$ as in Corollary~\ref{cor:expander_cat0}(3); the contribution of~(3) here is the explicit girth-$3$ family $\mathrm{ER}_q$ with a self-contained proof.

For fixed girth the constant in Corollary~\ref{cor:expander_cat0}(1) also improves. Replacing the metric star by a Euclidean cone over an angular metric graph built from the bipartite double cover gives $\kappa(G)>\frac{500}{763}|E|$ for girth $g\ge9$, $\kappa(G)>\frac{250}{379}|E|$ for $g\ge11$, and $\kappa(G)>\frac23|E|$ for $g\ge27$, for every graph with $E\ne\emptyset$ \textup{(}\texttt{anc/cat0\_bipartite\_cone}, whose capacity bound uses the second-neighbourhood inequality in \texttt{anc/girth\_golden\_ratio}\textup{)}. These bounds hold at fixed girth and lie below Grenfell's asymptotic value $\frac1{\sqrt2}\approx0.707$, which requires the girth to tend to infinity.

\subsection{Exact evaluations on named families}\label{ssec:table}

Table~\ref{tab:families} uses two further invariants, $\kappa_{\mathrm{neg}}(G)$ and $\kappa_{L_1}(G)$, the suprema of $\sum_Ed/\Cq(d)$ over nonzero pseudometrics of negative type and over nonzero pseudometrics embeddable in $L_1$. Since $L_1$-embeddable pseudometrics have negative type~\cite{DL97} and the proof of Lemma~\ref{lem:hierarchy}(2) uses only negative type, $\maxcut\le\kappa_{L_1}\le\kappa_{\mathrm{neg}}\le\SDP$ and $\kappa_{\CAT,\mathrm{neg}}\le\kappa_{\mathrm{neg}}$. In the table, $K_{n/d}$ is the circular clique on $\Z_n$ with $i\sim j$ iff $d\le(i-j)\bmod n\le n-d$; $H(d,q)=K_q^{\square d}$; $KG(n,k)$ is the Kneser graph; conference graphs are strongly regular with parameters $(4m+1,2m,m-1,m)$; $J_q(n,k)$ is the Grassmann graph, with $[j]_q=\frac{q^j-1}{q-1}$; and for a Steiner $2$-$(v,k,1)$ design $\mathcal D$ with $b$ blocks, $F(\mathcal D)$ is the complete graph on the points together with one private vertex joined to each block, so $F_7=F(\mathrm{PG}(2,2))$. The source column names the subdirectory of \texttt{anc/} and the theorem of its write-up.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{8.9cm}>{\raggedright\arraybackslash}p{2.9cm}}
\hline
Family & Value chain & Source\\
\hline
$K_{2m/d}$, $m\ge2$, $1\le d\le m$ & $\maxcut=L=\kappa=\kappa_P=\kappa_{\mathrm{neg}}=\kappa_m=m^2-d(d-1)$ & \texttt{circular\_\allowbreak cliques\_\allowbreak mediant}, 1(1)\\
$C_{2k+1}$, $k\ge2$ & $\kappa_{\mathrm{neg}}=\kappa_m=\frac{(2k+1)^2}{2(k+1)}<\SDP=\frac{2k+1}2(1+\cos\frac\pi{2k+1})$ & \texttt{s1\_snt\_\allowbreak separation}, 1\\
$H(d,q)$, $q\ge3$ odd & $\maxcut=\frac{dq^{d-1}(q^2-1)}4<L=\kappa_{L_1}=\kappa_{\CAT,\mathrm{neg}}=\kappa_{\mathrm{neg}}=\kappa_m=\SDP=\frac{dq^{d+1}}4$ & \texttt{rook\_hamming\_\allowbreak gcd}, 2(2)\\
$KG(n,k)$, $k\ge2$, $n\ge2k+1$ & $L<\kappa_{L_1}=\kappa_{\mathrm{neg}}=\SDP=\frac n{4(n-k)}\binom nk\binom{n-k}k$ & \texttt{kneser\_l1\_sdp}, 1\\
Conference, $n\ge13$ not a square & $L<\kappa_{\mathrm{neg}}=\SDP=\frac{n(n+\sqrt n)}8\notin\mathbb Q$ & \texttt{srg\_sdp\_\allowbreak universal}, 3(1)\\
Conference, $n\ge37$ & $\kappa_{\CAT,\mathrm{neg}}=\SDP=\frac{n(n+\sqrt n)}8$ & \texttt{srg\_sdp\_\allowbreak universal}, 2(2)\\
Coxeter graph & $\kappa_{L_1}=\kappa_{\mathrm{neg}}=\frac{147}4<28+7\sqrt2=\SDP$ & \texttt{platonic\_drg\_\allowbreak neg}, 3(1)\\
$J_q(n,k)$, $k\ge2$, $n\ge2k$ & $\kappa_{\CAT,\mathrm{neg}}=\kappa_{\mathrm{neg}}=\SDP=\frac{[k]_q(q[n-k]_q+1)}4\binom nk_q$ & \texttt{classical\_drg\_\allowbreak cat0}, 2\\
$J(2k,k)$, $k\ge5$ odd, $k+1$ not a power of $2$ & $\kappa_{\CAT,\mathrm{neg}}\le\kappa_{P,\mathrm{neg}}<\kappa=\kappa_P=\kappa_{\mathrm{neg}}=\SDP=\frac{k(k+1)}4\binom{2k}k$ & \texttt{classical\_drg\_\allowbreak cat0}, 1(1), 1(3)\\
$F(\mathcal D)$, $\mathcal D$ a projective plane of order $q\ge7$ & $\kappa_{\CAT,\mathrm{neg}}=\kappa=\kappa_P=\SDP=\kappa_m=\frac{v^2+2bk}4+\frac b2\sqrt{\frac{k(v-k)}{v-1}}$, equal to $\frac{4161}4+\frac{57\sqrt7}2$ for $q=7$ & \texttt{steiner\_\allowbreak irrational}, 2(1)\\
$F_7$ & $\frac{39601}{1456}=L\le\kappa\le\kappa_P<\SDP=\kappa_m=\frac{91}4+\frac7{\sqrt2}<28$ & \texttt{steiner\_\allowbreak irrational}, 4\\
\hline
\end{tabular}
\caption{Exact evaluations on named families.}\label{tab:families}
\end{table}

For $d=2$ the first row concerns the even cycle complements $\overline{C_{2m}}$, for which $\kappa_m=m^2-2$ was obtained in~\cite{Tomar26}. The value $\kappa_m(C_5)=\frac{25}6$ is due to Zhou~\cite{Zhou26}, and van Dam and Sotirov~\cite{vDS16} observed the Coxeter value $36.75=\frac{147}4$ numerically for an $\SDP$ with triangle inequalities. In the Hamming row, $L=\kappa_m$ forces $\kappa$ and $\kappa_P$ to equal the clique-cover bound $\frac{dq^{d+1}}4$ of Lemma~\ref{lem:hierarchy}(2). The rows for conference graphs with $n\ge37$, $J_q(n,k)$, and $F(\mathcal D)$ use Theorem~\ref{thm:sqrt2}, since the relevant $\SDP$-optimal metrics have aspect ratio at most~$\sqrt2$; the row for $F(\mathcal D)$ also holds for all Steiner $2$-$(v,k,1)$ designs with $k\ge12$ and for affine planes of order $q\ge8$. The $J(2k,k)$ row combines Theorems~\ref{thm:all_jnk}, \ref{thm:divisibility}(3), and~\ref{thm:diam1}. The $F_7$ row shows that even $\SDP(F_7)$ lies strictly below $4t=28$.

\section{Separations, Computability, and Spherical Relaxations}\label{sec:sep}

This section compares the relaxations with each other and with $\SDP$, and studies when they can be computed. A \emph{weighted graph} $G=(V,E,w)$ has positive edge weights, the objective $\sum_{e\in E}d(e)$ is replaced by $\sum_{e\in E}w_ed(e)$, and $\SDP(G)$ is defined with the same weights. Besides $\kappa_{\mathrm{neg}}$ and $\kappa_{L_1}$ from Section~\ref{ssec:table}, we use $\kappa_{\mathrm{snt}}$ for pseudometrics of strict negative type and $\kappa_{\mathrm{BN}}$ for pseudometrics satisfying the Berg--Nikolaev four-point inequality
\[
d(a,c)^2+d(b,e)^2\;\le\;d(a,b)^2+d(b,c)^2+d(c,e)^2+d(e,a)^2\qquad\text{for all }a,b,c,e\in V,
\]
which holds in every $\CAT$ space~\cite{BN08}. The \emph{balanced blow-up} $G[I_m]$ replaces every vertex by an independent set of size $m$, with all edges between sets that correspond to adjacent vertices.

\subsection{A strict separation on seven vertices}\label{ssec:g7763}

Let $G_{763}:=\overline{K_2}\vee(K_3\sqcup K_2)$ be the join of an independent pair $\{a,b\}$ with the disjoint union of a triangle $\{1,2,3\}$ and an edge $\{4,5\}$; it has $7$ vertices and $14$ edges. Merging $a$ and $b$ gives the weighted graph $G_6$ on $\{0,1,\dots,5\}$ with weight $2$ on the five edges $0i$ and weight $1$ on the four edges inside $\{1,2,3\}$ and $\{4,5\}$. Write $H_6:=K_1\vee(K_3\sqcup K_2)$.

\begin{lemma}\label{lem:twins}
Let $G=(V,E,w)$ be a weighted graph with non-adjacent vertices $a,b$ and weights $w_u\ge0$ and $\alpha,\beta>0$ such that $w_{au}=\alpha w_u$ and $w_{bu}=\beta w_u$ for all $u\in V\setminus\{a,b\}$. Let $G'$ be obtained by merging $a$ and $b$ into one vertex $v_0$ with $w'_{v_0u}=(\alpha+\beta)w_u$. Then $\SDP(G)=\SDP(G')$, and $\kappa_{\mathcal M}(G)=\kappa_{\mathcal M}(G')$ for every class $\mathcal M$ closed under duplicating points and passing to subspaces, in particular for $\maxcut$, $L$, $\kappa_{\mathrm{tree}}$, $\kappa_{\mathrm{Hilb}}$, $\kappa_{\HH}$, $\kappa_{\CAT,\mathrm{neg}}$, $\kappa$, $\kappa_{P,\mathrm{neg}}$, $\kappa_P$, and $\kappa_m$.
\end{lemma}

\begin{proof}
For $\ge$, set $f(a)=f(b)=f'(v_0)$; the edge sum and the capacity are unchanged, and Ptolemy's inequality and negative type pass to the pullback because a quadruple containing $a$ and $b$ has opposite products $(0,M,M)$. For $\le$, put $t(v):=\sum_{u\ne a,b}w_ud(v,u)$ for $v\in\{a,b\}$ and assume $t(a)\ge t(b)$. Restricting $d$ to $V\setminus\{b\}$ does not increase the capacity and gives edge sum $\sum_{E(V\setminus\{a,b\})}w_ed(e)+(\alpha+\beta)t(a)\ge\sum_Ew_ed(e)$. The same argument with $T(v):=\sum_uw_u(1-X_{vu})/2$ applies to $\SDP$.
\end{proof}

\begin{theorem}\label{thm:g7763}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The graph $G_{763}$ satisfies
\begin{align*}
10&=\maxcut(G_{763})<\tfrac{81}8=L(G_{763})<\tfrac{4972305}{490066}\le\kappa_{\CAT,\mathrm{neg}}(G_{763})\le\kappa(G_{763})\le\tfrac{509}{50}\\
&<\tfrac{129447918715747}{12714013744828}\le\kappa_{P,\mathrm{neg}}(G_{763})\le\kappa_P(G_{763})\le\kappa_m(G_{763})<\tfrac{41}4=\SDP(G_{763}).
\end{align*}
The lower bound on $\kappa_{P,\mathrm{neg}}$ is attained by a rational Ptolemaic metric of strict negative type on $6$ points, and a Ptolemaic metric of strict negative type on all $7$ vertices also exceeds $\frac{509}{50}$.
\item Among unweighted simple graphs, $7$ is the smallest order with $L<\kappa$, and hence with the chain in~\textup{(1)}. For $\kappa<\kappa_{P,\mathrm{neg}}$ alone the smallest order is $6$, attained by $H_6$, where $L(H_6)=\kappa(H_6)=\frac{49}8<\frac{98006848730995}{15997809916194}\le\kappa_{P,\mathrm{neg}}(H_6)$.
\item Every invariant in~\textup{(1)} takes the same value on $G_6$ as on $G_{763}$; in particular $\kappa(G_6)\le\frac{509}{50}<\kappa_{P,\mathrm{neg}}(G_6)$.
\item For every $m\ge1$, every invariant $\Phi$ in~\textup{(1)} satisfies $\Phi(G_{763}[I_m])=m^2\Phi(G_{763})$. In particular $\kappa_{P,\mathrm{neg}}(G_{763}[I_m])-\kappa(G_{763}[I_m])>\frac3{2000}m^2=\frac3{28000}|E(G_{763}[I_m])|$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
Part~(3) is Lemma~\ref{lem:twins}, and~(4) follows from $7(m-1)$ applications of it. The values of $\maxcut$ and $L$ come from enumeration; the colouring $\{a,b\},\{1,2,4\},\{3,5\}$ has cross counts $(6,4,3)$. The $\CAT$ lower bound maps $G_6$ into the $\ell_2$-product of the $3$-stars with legs $(60,60,60)$ and $(297,32,32)$, where all distances are integers and a rational KKT point gives $\Cq=\frac{980132}{2795}$. The bound for $\kappa_{P,\mathrm{neg}}$ uses a symmetric rational metric that violates the Berg--Nikolaev inequality. For $\SDP$, the dual $y=(\frac94,\frac94,\frac54,\frac54,\frac54,1,1)$ makes $\operatorname{diag}(y)-\frac14L_G$ a sum of three rank-one squares, and two capacity tests give $\kappa_m\le\frac{41}4$, with equality excluded by first-order conditions. The bound $\kappa(G_6)\le\frac{509}{50}$ is computer-assisted: after normalizing the longest edge in each of the four edge orbits of $\operatorname{Aut}(G_6)$, rational box subdivisions with $1+1+2658+2108=4768$ leaves in total certify it by weak linear-programming duality, using triangle, Ptolemy, Berg--Nikolaev, McCormick, linearized CN~\cite{BH99}, and capacity inequalities. For Part~(2), every simple graph on at most $6$ vertices has $L=\kappa$, every simple graph on at most $5$ vertices has $\kappa=\kappa_P\ge\kappa_{P,\mathrm{neg}}$, and $\kappa(H_6)=\frac{49}8$, all by the author's preprint~\cite{Tomar26} \textup{(}\texttt{anc/cat0\_ptol\_sep}\textup{)}.
\end{proof}

Rumiantsev~\cite{Rum26a} proved that the graph tensor of $G_{763}$ has asymptotic rank exponent $\tau(G_{763})=\frac{81}8=L(G_{763})$, so on this graph the $\CAT$ relaxation is not tight for $\tau$. The upper bound $\kappa(G_{763})\le\frac{509}{50}$ and the separation $\kappa<\kappa_{P,\mathrm{neg}}$ in Theorem~\ref{thm:g7763} do not appear in~\cite{Rum26a}, which determines $\tau$, not the relaxations. Rumiantsev~\cite{Rum26b} also gave a Lean proof that $\tau=L$ on all $853$ connected graphs with seven vertices. Xu~\cite{Xu26} showed that locally compact geodesic Ptolemaic spaces are $\CAT$, a result that does not apply to finite Ptolemaic pseudometrics.

\subsection{\texorpdfstring{$\CAT$}{CAT(0)} configurations above the semidefinite bound}\label{ssec:cat0sdp}

For a graph $H$ let $L_H$ be the metric graph with all edges of length $\frac\pi2$, and let $C_0(L_H)$ be its Euclidean cone. If $H$ is triangle-free, every injective loop in $L_H$ has length at least $2\pi$, so $L_H$ is $\CAT(1)$ and $C_0(L_H)$ is a complete $\CAT$ space~\cite[II.3.14, II.5.5, II.5.6]{BH99}. The points $(1,v)$ then have distance matrix
\[
D_H\;=\;2(J-I)-(2-\sqrt2)A_H,
\]
since adjacent vertices have cone distance $2\sin\frac\pi4=\sqrt2$ and non-adjacent ones have cone distance~$2$. Every edge of $\overline H$ has length $2$, so $\kappa(\overline H)\ge2|E(\overline H)|/\Cq(D_H)$. For a vertex-transitive graph $G$ on $n$ vertices, $\SDP(G)=\frac{|E|}2-\frac n4\lambda_{\min}(G)$: the bound $\le$ is the argument in the proof of Theorem~\ref{thm:ceiling2}, and the normalized projection onto the $\lambda_{\min}$-eigenspace attains it. This formula is classical~\cite{DP93}; see also Assump\c{c}\~ao and Coutinho~\cite{AC25}.

The cone separates the connected triangle-free strongly regular graphs, namely $K_{m,m}$ for $m\ge2$ and the seven known primitive examples, into three classes.

\begin{theorem}\label{thm:srg_trichotomy}
Let $H$ be a connected triangle-free strongly regular graph with smallest eigenvalue $-\mu$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $C_4$, $K_{3,3}$, $C_5$, the Petersen, Clebsch, and Hoffman--Singleton graphs, $\mu\le2+\sqrt2$, so $D_H$ has negative type and $2|E(\overline H)|/\Cq(D_H)\le\SDP(\overline H)$.
\item For $K_{m,m}$ with $m\ge4$, the Gewirtz graph, and $\mathrm{srg}(77,16,0,4)$, $D_H$ does not have negative type, but $\alpha(H)=\frac{n\mu}{r+\mu}$, so $\Cq(D_H)=4(1-\frac1{\alpha(H)})$ and $2|E(\overline H)|/\Cq(D_H)=\SDP(\overline H)$, with values $\frac{m^2}2$, $672$, and $\frac{4851}4$.
\item For the Higman--Sims graph $\mathrm{HS}=\mathrm{srg}(100,22,0,6)$, $\SDP(\overline{\mathrm{HS}})=2000$ and $\Cq(D_{\mathrm{HS}})\le4(1-\frac3{80}-(1-\frac{4\sqrt2}7)\frac7{880})<3.843895$, so $\kappa(\overline{\mathrm{HS}})>2003.1765$. For every $m\ge1$, $\SDP(\overline{\mathrm{HS}}[I_m])=2000m^2$ and $\kappa(\overline{\mathrm{HS}}[I_m])>2003.1765\,m^2>(1+1.588\cdot10^{-3})\SDP(\overline{\mathrm{HS}}[I_m])$, a difference above $8.25\cdot10^{-4}|E(\overline{\mathrm{HS}}[I_m])|$.
\end{enumerate}
\end{theorem}

\begin{proof}
For an $r$-regular $H$ with eigenvalues $r=\lambda_1\ge\lambda_2\ge\dots\ge\lambda_n=-\mu$, expanding with $\sum_{i\ge2}\lambda_i=-r$ and $\sum_{i\ge2}\lambda_i^2=nr-r^2$ gives $n\mu(n-1-r)-(n-r+\lambda_2)((n-1)\mu-r)=\sum_{i\ge2}(\lambda_i-\lambda_2)(\lambda_i+\mu)\le0$, with equality exactly for strongly regular graphs. Here $D_H$ has largest eigenvalue $-2+(2-\sqrt2)\mu$ on $\mathbf 1^\perp$, the Bose--Mesner projection gives $\SDP(\overline H)=\frac{n(n-r+\lambda_2)}4$, and in~(2) the uniform measure on a Hoffman-sharp independent set is optimal, so the equality case of this identity applies. In~(3), $\lambda_{\min}(\overline{\mathrm{HS}})=-3$, and with $c:=1-\frac1{\sqrt2}$, $2\lambda^{\mathsf T}D_{\mathrm{HS}}\lambda=4(1-\lambda^{\mathsf T}(I+cA_{\mathrm{HS}})\lambda)$. Since $I+\frac18A_{\mathrm{HS}}\succeq0$ on $\mathbf 1^\perp$, $\lambda^{\mathsf T}(I+\frac18A_{\mathrm{HS}})\lambda\ge\frac3{80}$, and the Motzkin--Straus theorem~\cite{MS65} gives $\lambda^{\mathsf T}(I+A_{\mathrm{HS}})\lambda\ge\frac1{\alpha(\mathrm{HS})}$; interpolate with weight $1-\frac{4\sqrt2}7$. The same bound on a non-neighbourhood, which induces $\mathrm{srg}(77,16,0,4)$, gives $\alpha(\mathrm{HS})=22$; the parameters of $\mathrm{HS}$ alone give $\alpha(\mathrm{HS})\le26$ and $\kappa(\overline{\mathrm{HS}})>2000.383$. Twins in $\overline{\mathrm{HS}}[I_m]$ go to the same cone point \textup{(}\texttt{anc/cat0\_vs\_sdp}\textup{)}.
\end{proof}

Grenfell~\cite{Grenfell26b} showed that $\kappa/|E|$ and $\kappa_P/|E|$ tend to $\frac1{\sqrt2}$ on regular graphs whose girth tends to infinity and whose normalized second eigenvalue tends to~$0$; this refutes $\kappa\le\SDP$ asymptotically. The complement of the Higman--Sims graph is a single vertex-transitive graph of girth~$3$ with this property.

A second construction realizes a two-distance metric in a cube complex. For a graph $G=(V,E)$ let $\Delta(\overline G)$ be the flag complex of $\overline G$, whose simplices are the independent sets of $G$, and let
\[
X_{\overline G}\;:=\;\bigcup_{\sigma\in\Delta(\overline G)}\R_{\ge0}^\sigma\;\subset\;\R_{\ge0}^V
\]
carry the intrinsic length metric of its subdivision into unit cubes. For $G$ itself, let $d_{\sqrt2}(u,v):=\sqrt2$ if $uv\in E$ and $d_{\sqrt2}(u,v):=1$ if $u\ne v$ and $uv\notin E$.

\begin{theorem}\label{thm:orthant}
For every finite simple graph $G=(V,E)$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $X_{\overline G}$ is a connected complete $\CAT$ cube complex of dimension $\alpha(G)$, isometric to the Euclidean cone over the all-right spherical complex $\Delta(\overline G)$.
\item For every $r\in\R_{>0}^V$, the points $r_ve_v\in X_{\overline G}$ satisfy $d(r_ue_u,r_ve_v)=r_u+r_v$ if $uv\in E$ and $d(r_ue_u,r_ve_v)=\sqrt{r_u^2+r_v^2}$ if $u\ne v$ and $uv\notin E$.
\end{enumerate}
\end{theorem}

\begin{proof}
The complex is contractible by radial scaling, and a set of directions at a vertex spans a cube if and only if it contains no opposite pair and its support is independent; both conditions are checked on pairs, so all links are flag; the complex is complete since it has finitely many shapes~\cite[I.7.33]{BH99}, and the link condition and the Cartan--Hadamard theorem~\cite[II.4.1, II.5.20]{BH99} give~(1). For~(2), the inclusion into $\ell_2$ is $1$-Lipschitz, a non-edge spans a quadrant, and for an edge $x_ux_v=0$ on $X_{\overline G}$, so every path passes through a point with $x_u=x_v=0$ \textup{(}\texttt{anc/orthant\_cat0}\textup{)}.
\end{proof}

For $r_v\equiv\frac1{\sqrt2}$ the points $r_ve_v$ realize $d_{\sqrt2}$ inside the unit-cube complex $\bigcup_S[0,1]^S$ over independent sets $S$ of $G$, which is the complex of Proposition~\ref{prop:cubical} for $H=G$ and which Grenfell used for the Schl\"afli graph~\cite[Lemma~6.6 and Cor.~6.7]{Grenfell26c}.

\begin{theorem}\label{thm:paley}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every graph $G$, $d_{\sqrt2}$ satisfies Ptolemy's inequality, the Berg--Nikolaev inequality, and $|d(a,c)^2+d(b,e)^2-d(a,e)^2-d(b,c)^2|\le2d(a,b)d(c,e)$ for all $a,b,c,e\in V$. If $E\ne\emptyset$ and $\omega(G)=\omega\ge2$, then $\Cq(d_{\sqrt2})<2\sqrt2-\frac{2(\sqrt2-1)}\omega$, so $d_{\sqrt2}$, realized in the $\CAT$ cube complex $X_{\overline G}$ of dimension $\alpha(G)$, gives
\[
\kappa(G)\;>\;\frac1{2-(2-\sqrt2)/\omega}\,|E(G)|,
\]
and the same bound holds for $\kappa_P(G)$ and $\kappa_{\mathrm{BN}}(G)$.
\item Let $q\equiv1\pmod4$ be a prime power and $s:=\sqrt q$. Then $\SDP(P_q)=\frac{q(q+s)}8$. If $q\ge37$ is not a square, then $\omega(P_q)\le\lfloor s\rfloor<s$ and
\[
\frac{\sqrt2\,|E(P_q)|}{\SDP(P_q)}-\Cq(d_{\sqrt2})\;\ge\;2\Bigl(\sqrt2-1-\frac2{s-1}\Bigr)\Bigl(\frac1{\omega(P_q)}-\frac1s\Bigr)\;>\;0,
\]
so $\kappa(P_q)$, $\kappa_P(P_q)$, and $\kappa_{\mathrm{BN}}(P_q)$ exceed $\SDP(P_q)$, the first through a cube complex of dimension $\alpha(P_q)$. For $q=37$ the dimension is $4$ and $\kappa(P_{37})>199.557>199.2578>\SDP(P_{37})$. If $q=r^2$ for an odd prime power $r\ge3$, then $L(P_q)=\kappa(P_q)=\kappa_{\mathrm{BN}}(P_q)=\kappa_P(P_q)=\kappa_m(P_q)=\SDP(P_q)=\frac{r^3(r+1)}8$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
In~(1), products of two distances lie in $[1,2]$ and squared distances in $\{1,2\}$, and $2\lambda^{\mathsf T}D\lambda=2(1-\|\lambda\|_2^2+(\sqrt2-1)\lambda^{\mathsf T}A_G\lambda)$ is bounded by the Motzkin--Straus theorem. In~(2), $P_q$ has eigenvalues $\frac{\pm s-1}2$ on $\mathbf 1^\perp$; since $\frac2{s-1}A_{P_q}-I\preceq0$ there, splitting $(\sqrt2-1)A_{P_q}-I$ into this matrix and a positive multiple of $A_{P_q}$ gives the bound, and $P_{37}$ is self-complementary with $\omega=4$. The square case is the rainbow argument of~\cite{Tomar26} \textup{(}\texttt{anc/cat0\_vs\_sdp}, \texttt{anc/orthant\_cat0}\textup{)}.
\end{proof}

The square-order collapse in Part~(2) is from~\cite{Tomar26}. For triangle-free $G$ the bound in~(1) is $(2-\sqrt2)|E(G)|$, which exceeds $\SDP(G)\le\frac12(1+|\lambda_{\min}|/r)|E(G)|$ for every $r$-regular $G$ with $|\lambda_{\min}|/r<3-2\sqrt2$, in particular for non-bipartite triangle-free Ramanujan graphs of degree $r\ge135$, so that $\liminf\kappa/\SDP\ge4-2\sqrt2$ along such graphs as $r\to\infty$. The metric $d_{\sqrt2}$ also separates graphs that the spectrum and $\SDP$ cannot distinguish. The triangular graph $J(8,2)$ and the three Chang graphs are the strongly regular graphs with parameters $(28,12,6,4)$, with spectrum $12^1,4^7,(-2)^{20}$ and $\SDP=98$. One has $L=\kappa=\kappa_P=\kappa_m=98$ on $J(8,2)$, whereas the Chang graphs have independence number $4$ and clique numbers $6,5,6$, and points of the $4$-dimensional complexes $X_{\overline{\mathrm{Ch}_j}}$ give $\kappa>98.317$ for the first and third and $\kappa>98.764$ for the second; the clique numbers come from Seidel switching, and the bound uses $\Cq(d_{\sqrt2})\le2[1+\frac{r/\lambda_2-1}n+(\sqrt2-1-\frac1{\lambda_2})(1-\frac1\omega)]$ for $r$-regular graphs with second eigenvalue $\lambda_2>1+\sqrt2$ \textup{(}\texttt{anc/orthant\_cat0}, Theorem~2\textup{)}. Grenfell~\cite[Cor.~6.7]{Grenfell26c} proved $\kappa(G_{27})\ge\frac{216\cdot72}{120+5\sqrt2}>122.388>121.5=\SDP(G_{27})$ for the Schl\"afli graph $G_{27}$ in the $3$-dimensional complex $X_{\overline{G_{27}}}$, and gave a $2$-dimensional realization in~\cite{Grenfell26b}. The bound of Theorem~\ref{thm:paley}(1) with $\omega(G_{27})=6$ gives a self-contained proof, and sending twins to the same point gives $\kappa(G_{27}[I_m])>(1+7.308\cdot10^{-3})\SDP(G_{27}[I_m])$ for all $m\ge1$ in dimension~$3$ \textup{(}\texttt{anc/orthant\_cat0}, Proposition~4\textup{)}.

Finally, a pseudometric $d$ on $n$ points satisfies $\sum_{i<j}W_{ij}d(i,j)\le\SDP(W)\Cq(d)$ for every symmetric weighting $W\ge0$ if and only if some $Y\succeq0$ with unit diagonal has $Y_{ij}\le1-2d(i,j)/\Cq(d)$ for all $i\ne j$; this is Zhou's criterion~\cite[Prop.~5.3]{Zhou26b}, which follows from the separating hyperplane theorem since the zero-diagonal matrices dominated entrywise by $\frac12(J-Y)$ form a closed convex set that is closed under decreasing entries. Using it, \texttt{anc/cat0\_vs\_sdp}, Theorem~4, shows that for $m\ge4$ and $q\ge2$ the $qm$ points $X_{m,q}$ of the $\ell_2$-product of $q$ copies of the $m$-star at distance $1$ on one leg of one factor, which are not of negative type, never exceed $\SDP$: here $\Cq=\frac{4(m-1)}m$, and $Y=\bigoplus_{t=1}^q(\frac m{m-1}I_m-\frac1{m-1}J_m)$ is a witness. Zhou~\cite[Thm.~5.6]{Zhou26b} covers configurations on at most $7$ points, while $X_{m,q}$ with $q\ge3$ has at least $12$ points.

\subsection{The cut-cone relaxation and computability}\label{ssec:l1}

For a weighted graph $G=(V,E,w)$ with $W:=\sum_ew_e>0$ and a nonempty proper subset $S\subset V$, write $\mathrm{Cut}_G(S):=\sum_{u\in S,v\notin S}w_{uv}$, and let $\maxcut_m(G)$ be the largest cut with $|S|=m$. Finite $L_1$-embeddable pseudometrics are the nonnegative combinations $D=\sum_Sw_S\delta_S$ of cut pseudometrics~\cite{DL97}, and $2\lambda^{\mathsf T}\delta_S\lambda=4\lambda(S)(1-\lambda(S))$, where $\lambda(S):=\sum_{v\in S}\lambda_v$.

\begin{lemma}\label{lem:sion}
For every weighted graph $G$ with $W>0$,
\[
\kappa_{L_1}(G)\;=\;\min_{\lambda\in\Delta_V}\Phi_G(\lambda),\qquad\Phi_G(\lambda):=\max_{\emptyset\ne S\subsetneq V}\frac{\mathrm{Cut}_G(S)}{4\lambda(S)(1-\lambda(S))},
\]
with $\frac00:=0$ and $\frac c0:=+\infty$ for $c>0$. The function $\Phi_G$ is convex. If $\operatorname{Aut}(G,w)$ is transitive on $V$, then the uniform vector minimizes $\Phi_G$ and $\kappa_{L_1}(G)=\frac{n^2}4\max_{1\le m\le n/2}\frac{\maxcut_m(G)}{m(n-m)}$.
\end{lemma}

\begin{proof}
Fix $t>0$ and let $f_S(\lambda):=4\lambda(S)(1-\lambda(S))$, which is concave. The function $F(\lambda,w):=\sum_Sw_S(\mathrm{Cut}_G(S)-tf_S(\lambda))$ on $\Delta_V\times\Delta_{\mathcal C}$, where $\mathcal C$ is the set of cuts, is convex and continuous in $\lambda$ and linear in $w$, so Sion's minimax theorem exchanges $\min_\lambda$ and $\max_w$. The value $\max_w\min_\lambda$ is at most $0$ if and only if $\sum_Sw_S\mathrm{Cut}_G(S)\le t\,\Cq(\sum_Sw_S\delta_S)$ for every $w$, that is, $\kappa_{L_1}(G)\le t$; the value $\min_\lambda\max_w$ is at most $0$ if and only if $\mathrm{Cut}_G(S)\le tf_S(\lambda)$ for all $S$ at some $\lambda$, that is, $\min\Phi_G\le t$. Both extrema are attained, since $\max_wF(\cdot,w)$ is continuous and $\Phi_G$ is lower semicontinuous. Since $1/f_S$ is convex where $f_S>0$, $\Phi_G$ is convex; averaging a minimizer over $\operatorname{Aut}(G,w)$ gives the last claim.
\end{proof}

\begin{theorem}\label{thm:l1_98}
Let $G=(V,E,w)$ be a weighted graph with $W>0$ such that $\operatorname{Aut}(G,w)$ is transitive on $V$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\kappa_{L_1}(G)\le\frac98\maxcut(G)$.
\item Equality holds only if $3\mid|V|$, every cut $S^*$ with $|S^*|\le|V|/2$ attaining the maximum in Lemma~\ref{lem:sion} has $|S^*|=|V|/3$ and $\mathrm{Cut}_G(S^*)=\maxcut(G)$, and every edge of positive weight is cut by a uniformly random translate $g(S^*)$ with probability $0$ or $\frac23$. If this probability is positive on all such edges, for instance on an unweighted edge-transitive graph, then $S^*$ is independent, $\maxcut(G)=\frac23W$, and $\kappa_{L_1}(G)=\frac34W$. Equality holds with $L=\kappa_{L_1}$ on the max-distance Hamming graphs $H_{\max}(d,3)$ for every $d\ge1$, starting with $K_3$, and with $L<\kappa_{L_1}=\frac{135}4=\frac98\maxcut$ on $KG(6,2)$.
\item If $\SDP(G)>\frac98\maxcut(G)$, then $\kappa_{L_1}(G)<\SDP(G)$. This applies to $C_5^{\square d}$ for every $d\ge1$, where $\SDP/\maxcut=\frac{5(5+\sqrt5)}{32}>\frac98$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
By Lemma~\ref{lem:sion}, some $S^*$ with $|S^*|=\alpha n$, $\alpha\le\frac12$, has $\kappa_{L_1}(G)=\mathrm{Cut}_G(S^*)/(4\alpha(1-\alpha))$. The union $A_r$ of $r$ independent uniformly random translates $g(S^*)$, $g\in\operatorname{Aut}(G,w)$, cuts an edge with probability $2[(1-\alpha)^r-(1-\alpha-\frac{p_e}2)^r]$, where $p_e\le2\alpha$ is the probability for one translate; concavity in $p_e$ gives $\maxcut(G)\ge4(1-\alpha)[(1-\alpha)^r-(1-2\alpha)^r]\kappa_{L_1}(G)$, and an elementary case analysis in $\alpha$ shows that the maximum over $r$ of the factor is at least $\frac89$, with equality only at $\alpha=\frac13$. For $H_{\max}(d,3)$, which joins words of $\{0,1,2\}^d$ differing in every coordinate, $6^{d-1}$ edge-disjoint triangles give $\maxcut\le2\cdot6^{d-1}$, and colouring by the first coordinate gives $L\ge\frac94\cdot6^{d-1}$. For $KG(6,2)$, Table~\ref{tab:families} gives $L<\kappa_{L_1}=\frac{135}4$, and the $15$ perfect matchings of $K_6$ decompose the edges into triangles. For~(3), $C_5^{\square d}$ has $d\cdot5^{d-1}$ edge-disjoint $5$-cycles and $\lambda_{\min}=-\frac{d(1+\sqrt5)}2$ \textup{(}\texttt{anc/l1\_maxcut\_9\_8}\textup{)}.
\end{proof}

Since $\frac98<\frac1{\alpha_{\mathrm{GW}}}\approx1.138217$, Theorem~\ref{thm:l1_98} places $\kappa_{L_1}$ strictly below the Goemans--Williamson ratio on vertex-transitive graphs, and at the value $\frac98$ that the tripod invariant attains on $K_3$. Winters~\cite{Winters26} showed that the corresponding sharp ratio for $\kappa_P$ is $\sqrt2$. On Gaussian graphs, the continuous analogues of the sphere graphs of Feige and Schechtman~\cite{FS02}, the cut-cone relaxation is tight: for $\rho\in(-1,0)$ and the graph $G_\rho^{(d)}$ on $(\R^d,\gamma_d)$ whose edges are pairs of standard Gaussian vectors with correlation $\rho$, the note \texttt{anc/l1\_maxcut\_9\_8} combines Borell's isoperimetric theorem~\cite{Borell85} with a third-derivative argument for Borell's maximal cut function to show $\kappa_{L_1}(G_\rho^{(d)})=\maxcut(G_\rho^{(d)})=\frac{\arccos\rho}\pi<\frac{1-\rho}2=\SDP_{L^2}(G_\rho^{(d)})$, where $\kappa_{L_1}$ is defined through measurable cuts.

Without symmetry, evaluating $\Phi_G$ at $\lambda_v=\deg_w(v)/(2W)$ and rounding by biased random splits gives $\kappa_{L_1}(G)\le\frac{32}{27}\maxcut(G)$ for every weighted graph, and the bound $\frac98$ holds under two conditions on optimal primal--dual pairs \textup{(}\texttt{anc/l1\_maxcut\_9\_8}, Theorem~3\textup{)}.

For the next theorem, let $\SDP_\triangle(G)$ be the Goemans--Williamson program with the $3\binom n3$ additional constraints $1+X_{uw}\ge X_{uv}+X_{vw}$. These are the triangle inequalities of the squared-Euclidean semimetric $\frac{1-X_{uv}}2$; the metric-polytope relaxation of Laurent and Poljak~\cite{LP95} and of Feige and Schechtman~\cite{FS02} also imposes $X_{uv}+X_{vw}+X_{uw}\ge-1$.

\begin{theorem}\label{thm:complexity}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every weighted graph $G$, $\kappa_{\mathrm{snt}}(G)=\kappa_{\mathrm{neg}}(G)=\SDP_\triangle(G)$. Within the unit-diagonal affine subspace, the identity matrix is interior to the feasible set of $\SDP_\triangle$, with a Frobenius ball of radius $\frac1{4n}$, and the feasible set has Frobenius diameter at most $2n$; hence $\kappa_{\mathrm{neg}}(G)$ can be computed to additive accuracy $\varepsilon$ in time polynomial in $n$, the encoding length of the weights, and $\log(2+W/\varepsilon)$. Moreover $\kappa_{\mathrm{neg}}(G_1\sqcup G_2)=\kappa_{\mathrm{neg}}(G_1)+\kappa_{\mathrm{neg}}(G_2)$.
\item Let $\kappa_{\mathcal M}$ be any invariant with $\maxcut\le\kappa_{\mathcal M}\le\kappa_{L_1}$. For every unweighted simple graph $H$ with $m\ge2$ edges, the simple graph $H\sqcup K_{2m,2m}$ satisfies
\[
4m^2+\maxcut(H)\;\le\;\kappa_{\mathcal M}(H\sqcup K_{2m,2m})\;<\;4m^2+\maxcut(H)+\tfrac13,
\]
so computing $\kappa_{\mathcal M}$ on unweighted simple graphs to two-sided additive error less than $\frac13$ is NP-hard.
\item With $K_3$ on $\{0,1,2\}$ and $C_4=(3,4,5,6)$, $\kappa_{L_1}(K_3\sqcup C_4)=\frac{121}{20}<\frac{25}4=\kappa_{L_1}(K_3)+\kappa_{L_1}(C_4)=\kappa_{\mathrm{neg}}(K_3\sqcup C_4)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(1), a feasible $X$ gives the negative-type semimetric $\frac{1-X}2$ with $\Cq\le1$. Conversely, write a negative-type $D$ with $\Cq(D)=1$ as $\frac14\|x_u-x_v\|^2$ centred at a capacity maximizer; the KKT conditions give $\|x_u\|\le1$, and the Gram matrix with its diagonal raised to $1$ is feasible for $\SDP_\triangle$ and dominates $D$. For~(2), evaluate $\Phi$ of Lemma~\ref{lem:sion} at the vector with mass $1-\frac1{4m}$ uniform on $K_{2m,2m}$ and mass $\frac1{4m}$ on an optimal vector for $H$. For~(3), the vector $\frac1{11}(1,1,1,2,2,2,2)$ and the cut combination $\sum_i\delta_{\{i\}}+9\sum_i(\delta_{\{i,3,5\}}+\delta_{\{i,4,6\}})$ give matching bounds \textup{(}\texttt{anc/complexity\_dichotomy}\textup{)}.
\end{proof}

Replacing $K_{2m,2m}$ by one edge of weight $Cm$ with $C=\lceil2/\Delta\rceil+1$, where $\Delta$ is a constant-gap hardness margin for $\maxcut$~\cite{Hastad01}, the same argument shows that every such $\kappa_{\mathcal M}$ is APX-hard on integer-weighted graphs \textup{(}\texttt{anc/complexity\_dichotomy}, Theorem~3\textup{)}. The hardness in~(2) applies in particular to $L$, $\kappa_{\mathrm{Hilb}}$, and $\kappa_{L_1}$, by Lemma~\ref{lem:hierarchy}(1) and the inclusion of Hilbert-induced pseudometrics in $L_1$. Zhou~\cite[Thm.~5.22]{Zhou26b} proved NP-hardness with additive error $\frac18$ for invariants between a spectral point and $\kappa$, and Theorem~\ref{thm:apx} gives APX-hardness for $\kappa$ and $\kappa_P$ on $K_4$-decomposed graphs. Lepiarz~\cite{Lepiarz26c} gives a hardness gap for $\kappa_P$ on cubic line graphs.

\subsection{Negative type on Feige--Schechtman spheres}\label{ssec:spheres}

For $d\ge2$ and $\rho\in(-1,1)$, let $\mathbb S^{d-1}_\rho$ be the graph on the unit sphere with normalized surface measure and edges uniformly distributed on the pairs with $\langle x,y\rangle=\rho$. For a bounded measurable pseudometric $D$ of negative type on $\mathbb S^{d-1}$, set $\Cq(D):=\sup_\nu2\iint D\,d\nu\,d\nu$ over probability measures and let $\kappa_{\mathrm{neg}}(\mathbb S^{d-1}_\rho)$ be the supremum of $\mathbb E_{\langle x,y\rangle=\rho}[D(x,y)]/\Cq(D)$, with $\kappa_{\mathrm{snt}}$ defined in the same way. Define
\[
\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)\;:=\;\sup\Bigl\{f(\rho):f(t)=\frac{w_\infty}2\mathbf 1_{t<1}+\sum_{k\ge1}w_k\frac{1-t^k}2,\ w\in\Delta_{\mathbb N\cup\{\infty\}},\ f(a)+f(b)\ge f(c)\Bigr\},
\]
where the triangle inequality is imposed whenever the matrix with rows $(1,a,c)$, $(a,1,b)$, $(c,b,1)$ is positive semidefinite. This is the analogue of $\SDP_\triangle$ in Theorem~\ref{thm:complexity}(1), and every admissible $f$ also satisfies $f(a)+f(b)+f(c)\le2$. The note \texttt{anc/spherical\_neg\_collapse} shows, through the Gegenbauer expansion of zonal negative-type kernels, that $\lim_{d\to\infty}\kappa_{\mathrm{snt}}(\mathbb S^{d-1}_\rho)=\lim_{d\to\infty}\kappa_{\mathrm{neg}}(\mathbb S^{d-1}_\rho)=\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)$. We compare $\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)$ with $\frac{\arccos\rho}\pi$, the value of a hemisphere cut, which for $\rho\in(-1,0)$ equals $\maxcut$ and $\kappa_{L_1}$ of the Gaussian graphs $G^{(d)}_\rho$ of Section~\ref{ssec:l1}, and with $\SDP_{L^2}=\frac{1-\rho}2$. The ratio $\SDP_{L^2}\big/\frac{\arccos\rho}\pi$ attains the Goemans--Williamson value $1.1382\ldots$ at $\rho\approx-0.689$~\cite{FS02}.

\begin{theorem}\label{thm:sphere_neg}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $m\ge2$ and $\rho_m:=-\cos\frac\pi m$, $\kappa_{\mathrm{neg}}(\mathbb S^\infty_{\rho_m})=\frac{m-1}m=\frac{\arccos\rho_m}\pi\le\frac{1+\cos(\pi/m)}2=\SDP_{L^2}$, with strict inequality for $m\ge3$.
\item For $\rho\in[-\frac12,0]$, $\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)=\frac12-\frac\rho3$, attained by $f^*(t)=\frac13(1-t)+\frac16\mathbf 1_{t<1}$. Hence $\frac{\arccos\rho}\pi<\frac12-\frac\rho3<\frac{1-\rho}2$ for $\rho\in(-\frac12,0)$. For $\rho\in[0,1)$, $\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)=\frac12$.
\item The supremum over $\rho\in(-1,0)$ of $\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)\big/\frac{\arccos\rho}\pi$ equals $1.0050799868\ldots$, attained at the unique root $\rho^*\approx-0.2807508321$ of $\arccos\rho=(\frac32-\rho)/\sqrt{1-\rho^2}$ in $(-\frac12,0)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
In~(1), the geodesic metric $\frac{\arccos t}\pi$ is admissible, and for $t=\cos\frac\pi m$ the $m-2$ triangle inequalities along $m$ equally spaced points of a great circle give $f(-t)\le(m-1)f(t)$, while $f(t)+f(-t)\le1$ for every admissible $f$. In~(2), $f^*$ is admissible since $1+c-a-b=\frac12(\|x+z-y\|^2-1)\ge-\frac12$, and one dual triangle with inner products $(\frac12,\frac12,-\frac12)$ gives the upper bound. For~(3), the ratio on $[-\frac12,0]$ has a unique critical point; for $\rho<-\frac12$ the note bounds $\kappa_{\mathrm{neg}}$ on each interval $[-\cos\frac\pi{m+1},-\cos\frac\pi m]$ by an explicit function obtained from the great-circle chains of lengths $m$ and $m+1$ as dual certificates, which gives smaller ratios \textup{(}\texttt{anc/spherical\_neg\_collapse}\textup{)}.
\end{proof}

On Feige--Schechtman spheres the worst-case ratio thus drops from $\frac1{\alpha_{\mathrm{GW}}}\approx1.1382$ for $\SDP_{L^2}$ to $1.00508$ for the triangle-inequality relaxation, and the gap closes at every $\rho_m$. That note also gives a three-term rational function, certified by Sturm's theorem, showing $\frac{\arccos\rho}\pi<\kappa_{\mathrm{neg}}(\mathbb S^\infty_\rho)$ at $\rho=-\frac35$ and at $\rho=-0.689$.

\subsection{Cayley graphs of \texorpdfstring{$\mathrm{PSL}(2,q)$}{PSL(2,q)}}\label{ssec:psl2}

A \emph{normal Cayley graph} $\mathrm{Cay}(\Gamma,S)$ of a finite group $\Gamma$ has a symmetric union of conjugacy classes $S\subseteq\Gamma\setminus\{1\}$ as connection set. Its eigenvalues are $\frac1{\chi(1)}\sum_{s\in S}\chi(s)$ for $\chi\in\widehat\Gamma$. For a nontrivial $\chi\in\widehat\Gamma$ put $\eta(\chi):=\max_{g\ne1}|\operatorname{Re}\chi(g)|/\chi(1)$.

\begin{theorem}\label{thm:psl2}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $G=\mathrm{Cay}(\Gamma,S)$ be a normal Cayley graph with $S\ne\emptyset$, and let $\chi$ be a nontrivial irreducible character with $\lambda_{\min}(G)=\frac1{\chi(1)}\sum_{s\in S}\chi(s)$. If $\eta(\chi)\le\frac13$, then $X_{gh}:=\operatorname{Re}\chi(g^{-1}h)/\chi(1)$ is feasible for $\SDP_\triangle(G)$, and $\kappa_{\mathrm{snt}}(G)=\kappa_{\mathrm{neg}}(G)=\SDP(G)=\frac{|\Gamma|(|S|-\lambda_{\min}(G))}4$. If $\eta(\chi)\le3-2\sqrt2$, then also $\kappa_{\CAT,\mathrm{neg}}(G)=\SDP(G)$.
\item Let $q\equiv1\pmod4$ be a prime power with $q\ge13$, let $\ell:=\frac{q+1}2$, and let $C_\ell$ be a conjugacy class of elements of order $\ell$ in a nonsplit torus of $\mathrm{PSL}(2,q)$. Then $G_q:=\mathrm{Cay}(\mathrm{PSL}(2,q),C_\ell)$ satisfies
\[
\kappa_{\CAT,\mathrm{neg}}(G_q)=\kappa_{\mathrm{snt}}(G_q)=\kappa_{\mathrm{neg}}(G_q)=\SDP(G_q)=\frac{q^2(q^2-1)}8\Bigl(q-1+2\cos\frac{4\pi}{q+1}\Bigr),
\]
a number of algebraic degree $\frac{\varphi(\ell)}2\ge\frac12\sqrt\ell$ over $\mathbb Q$. For $q=2^f$ with $f\ge4$ and $C_\ell$ a nonsplit-torus class of order $\ell=q+1$, $G_q:=\mathrm{Cay}(\mathrm{SL}(2,q),C_\ell)$ satisfies $\kappa_{\CAT,\mathrm{neg}}(G_q)=\SDP(G_q)=\frac{q^2(q^2-1)}4(q-1+2\cos\frac{2\pi}{q+1})$, of degree $\frac{\varphi(2^f+1)}2$. The smallest cases are $G_{13}$, with $1092$ vertices and valency $156$, whose semidefinite value has algebraic degree $3$, and $G_{16}$, with $4080$ vertices and valency $240$, where the degree is~$8$.
\item If $G$ is vertex-transitive and $\lambda_{\min}(G)\notin\mathbb Q$, then $\max(\kappa_{\mathrm{Hilb}}(G),\kappa_{\HH}(G),\kappa_{L_p}(G))<\SDP(G)$ for every $p\in[1,2]$, where $\kappa_{L_p}$ is defined with pseudometrics induced by maps into $L_p$ spaces. In particular this holds for $G_q$ in~\textup{(2)}.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
In~(1), $X$ is the real part of a multiple of the projection onto the $\chi$-isotypic component, its objective equals $\SDP(G)$, and its triangle slacks are at least $1-3\eta(\chi)$, so Theorem~\ref{thm:complexity}(1) applies; if $\eta(\chi)\le3-2\sqrt2$, then $\frac{1-X}2$ has aspect ratio at most $\sqrt2$ and Theorem~\ref{thm:sqrt2} applies. Part~(2) evaluates Frobenius's character table of $\mathrm{PSL}(2,q)$; on $C_\ell$ the minimum is attained on a discrete-series character with $\eta=\frac{2\cos(\pi/\ell)}{q-1}$. For~(3), $\kappa_{L_1}(G)\in\mathbb Q$ by Lemma~\ref{lem:sion}, while $\SDP(G)=\frac n4(r-\lambda_{\min})\notin\mathbb Q$, and Hilbert spaces, $L_p$ for $1\le p\le2$, and real hyperbolic spaces~\cite{Robertson98} embed isometrically into $L_1$ \textup{(}\texttt{anc/psl2\_cat0\_algebraic}\textup{)}.
\end{proof}

Frobenius's character table also shows that $\eta(\chi)\le\frac2{q-1}$ for the principal and discrete series, and a direct check of the characters of degree $\frac{q\pm1}2$ shows that for $q=2^f\ge16$, for $q\equiv3\pmod4$ with $q\ge19$, and for $q\equiv1\pmod4$ with $q\ge49$, every nontrivial character has $\eta(\chi)<3-2\sqrt2$, and $\kappa_{\CAT,\mathrm{neg}}=\kappa_{\mathrm{snt}}=\kappa_{\mathrm{neg}}=\SDP$ on every normal Cayley graph of $\mathrm{PSL}(2,q)$. For a prime $p\equiv1\pmod4$ with $p\ge53$ and the class $C_+$ of $\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$, the graph $U_p:=\mathrm{Cay}(\mathrm{PSL}(2,p),C_+)$ has six distinct eigenvalues, and $\kappa_{\CAT,\mathrm{neg}}(U_p)=\SDP(U_p)=\frac{p(p-1)^2(p+1)(p+\sqrt p)}{16}\notin\mathbb Q$, so~(3) applies to $U_p$ as well; a character-sum estimate gives $C_+^3=\mathrm{PSL}(2,p)$ \textup{(}\texttt{anc/psl2\_cat0\_algebraic}\textup{)}. The formula $\SDP(G)=\frac n4(r-\lambda_{\min}(G))$ for these vertex-transitive graphs is classical~\cite{DP93}; see also~\cite{AC25}.

\subsection{Line graphs of cubic graphs}\label{ssec:snark}

For an $r$-regular graph $H$ on $m$ vertices with vertex-edge incidence matrix $B$, the line graph $\Lambda(H)$ has adjacency matrix $B^{\mathsf T}B-2I$ and its edges partition into the $m$ cliques $K_r^{(v)}$ of edges at a vertex $v$. Hence $\maxcut(\Lambda(H))\le\kappa_{\mathcal M}(\Lambda(H))\le\frac{r^2}4m$ for every $\kappa_{\mathcal M}$ in Lemma~\ref{lem:hierarchy}, and $\SDP(\Lambda(H))=\frac{r^2}4m$ if and only if there is $X\succeq0$ with unit diagonal and $BX=0$. For cubic $H$, $\kappa_P(\Lambda(H))=\frac94m$ holds if and only if $H$ is $3$-edge-colourable~\cite{Tomar26}. A \emph{snark} is a bridgeless cubic graph with chromatic index~$4$.

\begin{theorem}\label{thm:snark}
Let $H$ be a cubic graph on $m$ vertices.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\kappa_{L_1}(\Lambda(H))=\frac94m$ if and only if $\chi'_f(H)=3$, if and only if $H$ is bridgeless.
\item $\kappa_{\mathrm{Hilb}}(\Lambda(H))=\frac94m$, $\kappa_{\HH}(\Lambda(H))=\frac94m$, and $L(\Lambda(H))=\frac94m$ are each equivalent to $\chi'(H)=3$.
\item If $H$ is a snark, then
\begin{align*}
\max\bigl(L,\kappa_{\mathrm{Hilb}},\kappa_{\HH},\kappa,\kappa_P\bigr)(\Lambda(H))&\;<\;\kappa_{L_1}(\Lambda(H))\;=\;\kappa_{\mathrm{snt}}(\Lambda(H))\\
&\;=\;\kappa_{\mathrm{neg}}(\Lambda(H))\;=\;\SDP(\Lambda(H))\;=\;\tfrac94m.
\end{align*}
For the Petersen graph $P_{10}$, the sum of the cut metrics of its six perfect matchings, scaled by $\frac3{16}$, attains $\kappa_{L_1}(\Lambda(P_{10}))=\frac{45}2$.
\end{enumerate}
\end{theorem}

\begin{proof}
For an optimal $L_1$ pseudometric $D=\sum_Sw_S\delta_S$ with $\Cq(D)=1$, the uniform measures $\mu_v$ on the cliques $K_3^{(v)}$ all attain the capacity, concavity makes their average $\bar\mu$ optimal, and the deficit $\frac4m\sum_Sw_S\sum_v(\mu_v(S)-\bar\mu(S))^2$ vanishes, so each cut in the support is a regular factor. The supremum is attained because the cut cone is finitely generated, and the KKT conditions at $\bar\mu$ then show that equality holds if and only if $\mathbf 1_{E(H)}$ is a positive combination of perfect matchings; more generally, for odd $r=2k+1$ the same argument characterizes $\kappa_{L_1}(\Lambda(H))=\frac{r^2}4m$ by $c$-factors with $c\le k$. By Edmonds' theorem~\cite{Edmonds65}, $\frac13\mathbf 1$ lies in the perfect matching polytope if and only if every odd cut has size at least $3$, that is, if $H$ is bridgeless. For~(2), a $3$-edge-colouring on a tripod gives $\frac94m$, and conversely $L,\kappa_{\mathrm{Hilb}},\kappa_{\HH}\le\kappa_P$ and~\cite{Tomar26} apply; (3) follows \textup{(}\texttt{anc/snark\_l1\_sdp}\textup{)}.
\end{proof}

Bronder~\cite{Bronder26} computed $\kappa_P(\Lambda(P_{10}))=\kappa(\Lambda(P_{10}))=\frac{64}3$, Lepiarz~\cite{Lepiarz26c} determined the limiting Ptolemaic deficit $\frac32$ for line graphs of cubic graphs of class two, and Grenfell~\cite{Grenfell26a} gave the Ptolemaic deficit $\ge1-O(1/t)$ for these line graphs. These results concern $\kappa_P$, whereas Theorem~\ref{thm:snark} identifies $\kappa_{L_1}$, $\kappa_{\mathrm{neg}}$ and $\SDP$ on these graphs. For bridged cubic graphs even $\SDP$ detects the obstruction. If a bridge $e^*$ separates an odd component $U$ and $V(U)=U_+\sqcup U_-$ with the endpoint of $e^*$ in $U_+$, then every family of unit vectors with $Bv=0$ satisfies $v_{e^*}+2\sum_{e\in E(U_+)}v_e-2\sum_{e\in E(U_-)}v_e=0$, so $\SDP(\Lambda(H))<\frac94m$ whenever $|E(U_+)|+|E(U_-)|\le1$; this applies to the graph $H_{10}$ formed by two copies of $K_4$ with one edge subdivided, joined by a bridge between the subdivision vertices. For the analogous graph $H_{22}$ built from two copies of the Petersen graph, an integer certificate of rank $11$ gives $\SDP(\Lambda(H_{22}))=\frac{99}2$, while the same identity forces a violated triangle inequality, so $\kappa_{L_1}\le\kappa_{\mathrm{snt}}=\kappa_{\mathrm{neg}}<\frac{99}2$ on $\Lambda(H_{22})$ by Theorem~\ref{thm:complexity}(1) \textup{(}\texttt{anc/snark\_l1\_sdp}, Theorem~4\textup{)}. The bridged graph $H_{10}$, and the general pattern of subdividing an edge in each of two cubic graphs and joining the subdivision vertices by a bridge, are used by Lepiarz~\cite[Section~1]{Lepiarz26c} as resistance-two examples for the Ptolemaic deficit, and we use them as obstructions for $\SDP$ and negative type.

\section{Fermat--Weber Bodies and Uniform Gaps for All Clique Sizes}\label{sec:fw}

The Hilbertian results of Section~\ref{ssec:hilbert} rest on one geometric fact: a point that can be added to a tight clique without increasing the capacity lies in a ball around the clique. This section proves such circumsphere theorems in Hilbert and hyperbolic spaces, and then proves uniform gaps for all clique sizes $s\ge3$ in further classes of spaces. For a configuration $Q^*$ with an optimal capacity measure $\lambda^*$, the \emph{Fermat--Weber body} is $\mathcal W(Q^*):=\{p:\sum_{z\in Q^*}\lambda^*_zd(p,z)\le\frac12\Cq(Q^*)\}$. For vertex-transitive $Q^*$ of size $s$ this is $\{p:\sum_kd(p,z_k)\le\sum_kd(z_1,z_k)\}$, and if $Q^*\cup\{p\}$ has negative type, then $p\in\mathcal W(Q^*)$ if and only if $\Cq(Q^*\cup\{p\})=\Cq(Q^*)$.

\subsection{Disphenoids and regular simplices in Hilbert space}\label{ssec:fw_hilb}

Let $Q^*=\{z_1,\dots,z_4\}$ be a disphenoid as in Section~\ref{ssec:hilbert}, and put $\Delta_a:=b^2+c^2-a^2$, $\Delta_b:=a^2+c^2-b^2$, $\Delta_c:=a^2+b^2-c^2$. For a fifth point $p$ of a Ptolemaic space, $d_k:=d(p,z_k)$ satisfies the triangle inequalities among each of $(ad_2,bd_3,cd_4)$, $(ad_1,cd_3,bd_4)$, $(bd_1,cd_2,ad_4)$, $(cd_1,bd_2,ad_3)$; let $K_{a,b,c}\subset\R^4_{\ge0}$ be the cone they define, and let $v_1,\dots,v_4$ be the columns of the distance matrix of $Q^*$.

\begin{lemma}\label{lem:ptol_cone}
If $a,b,c>0$ and $\Delta_a,\Delta_b,\Delta_c\ge0$, then every nonzero $d\in K_{a,b,c}$ satisfies $\|d\|_1^2/\|d\|_2^2\ge(a+b+c)^2/(a^2+b^2+c^2)$, with equality if and only if $d\in\R_{>0}v_k$ for some~$k$.
\end{lemma}

\begin{proof}[Proof sketch]
The cone $K_{a,b,c}$ is the union of $\operatorname{cone}\{v_1,\dots,v_4\}$ and, when all $\Delta$'s are positive, four further simplicial cones obtained by replacing one $v_k$ by an explicit ray $w_k$, for instance $w_1=(2abc,a\Delta_a,b\Delta_b,c\Delta_c)$. The convex function $\|d\|_2^2$ on $K_{a,b,c}\cap\{\|d\|_1=1\}$ is maximized at the normalized rays, and $(a^2+b^2+c^2)\|w_k\|_1^2-(a+b+c)^2\|w_k\|_2^2=4\Delta_a\Delta_b\Delta_c(ab+ac+bc)$ handles the $w_k$. The decomposition is proved in \texttt{anc/hilbert\_fw}.
\end{proof}

\begin{theorem}\label{thm:disphenoid_fw}
Let $Q^*\subset\mathcal H$ be a disphenoid, possibly degenerate, with centroid $o$ and $R^2=\frac{a^2+b^2+c^2}8>0$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $p\in\mathcal H$, $(\sum_k\|p-z_k\|)^2\ge\frac{(a+b+c)^2}{2R^2}(\|p-o\|^2+R^2)$, with equality if and only if $p\in Q^*$. Hence $\{p:\sum_k\|p-z_k\|\le a+b+c\}\subseteq\overline B(o,R)$, with contact set $Q^*$.
\item If $Q_1,Q_2$ are $4$-point multisets in $\mathcal H$ with $\Cq(Q_1\cup Q_2)=1$ and $\sum_{E(Q_1)}d=\sum_{E(Q_2)}d=4$, then $Q_1=Q_2$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
With $o=0$, $\sum_k\|p-z_k\|^2=4(\|p\|^2+R^2)$, so~(1) is Lemma~\ref{lem:ptol_cone} in the non-degenerate case and $8d_1d_2\ge0$ otherwise. In~(2), first-order conditions place each $Q_j$ in the body of the other, and averaging $\|p-o_1\|^2$ over $Q_2$ and vice versa forces equal centres and radii \textup{(}\texttt{anc/hilbert\_fw}\textup{)}.
\end{proof}

The inclusion in~(1) sharpens the one implied by Theorem~\ref{thm:voronoi}, and the rigidity in~(2) complements the rate in Theorem~\ref{thm:hilb_rigid}. The note \texttt{anc/hilbert\_fw} adds a qualitative stability version of~(2), the bound $4-2\sqrt2$ for tight configurations orthogonal to $Q^*$, and, in contrast with~(2), $m$ disjoint tight $4$-sets at mutual distance $\frac12$ in a finite $\CAT$ cube complex whose union has negative type and capacity~$1$. For larger cliques let $Q^*=\{z_1,\dots,z_s\}\subset\mathcal H$ be a regular simplex with centroid $o$ and circumradius $R_s$; if $\Cq(Q^*)=1$, then $R_s^2=\frac s{8(s-1)}$ and the edge sum is $\frac{s^2}4$. Put $E(P):=\sum_{i<j}\|p_i-p_j\|$.

\begin{theorem}\label{thm:simplex_fw}
Let $s\ge2$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $p\in\mathcal H$, with $d_k:=\|p-z_k\|$, $(\sum_kd_k)^2-(s-1)\sum_kd_k^2\ge\frac34s\min_kd_k^2$; the constant $\frac34$ is asymptotically sharp. In particular $(\sum_kd_k)^2\ge s(s-1)(\|p-o\|^2+R_s^2)$, with equality only on $Q^*$.
\item If $\Cq(Q^*)=1$ and $\sum_k\|p-z_k\|\le\frac s2+\varepsilon$, then $R_s^2-\|p-o\|^2\ge\frac3{4(s-1)}\min_k\|p-z_k\|^2-\frac{s\varepsilon+\varepsilon^2}{s(s-1)}$. Thus $\mathcal W(Q^*)\subseteq\overline B(o,R_s)$ with contact set $Q^*$.
\item If $G$ is $K_s$-decomposed with $t$ cliques and $\chi(G)>s$, and $\nu^*_{\chi>s}(G)$ is the fractional packing number of $K_s$-decomposed subgraphs of chromatic number greater than $s$ built from the cliques, then $\frac{s^2}4t-\sum_{uv\in E}\|f(u)-f(v)\|\ge\frac{3s}{4(s-1)(4s-1)}\nu^*_{\chi>s}(G)$ for every $f\colon V\to\mathcal W(Q^*)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(1), place $Q^*$ at a scaled standard basis and move $p$ into $\R^s$; the inequality is the nonnegativity of two discriminants. Part~(2) substitutes $\sum_kd_k^2=s(\|p-o\|^2+R_s^2)$, and~(3) combines~(2) with the stability inequality $\frac{s^2}4-E(P)\ge(s-1)\sum_i(R_s^2-\|p_i-o\|^2)+\frac{s-1}s\|\sum_i(p_i-o)\|^2$, which follows from Cauchy--Schwarz as in the proof of Theorem~\ref{thm:hilb_gap}, by labelling each vertex with a nearest simplex vertex, so that each obstruction contains a clique with a repeated label \textup{(}\texttt{anc/simplex\_fw}\textup{)}.
\end{proof}

That note also shows that $Q^*$ itself is the only $s$-set $Q_2$ with $\Cq(Q^*\cup Q_2)=1$ and edge sum $\frac{s^2}4$, and that the inequality $(\sum_kd_k)^2\ge(s-1)\sum_kd_k^2$ follows from Ptolemy's inequality alone if and only if $s\le9$. Minimality of $\sum_k\|p-z_k\|$ at the vertices among points of the circumsphere follows from work of Stolarsky~\cite{Stolarsky75} and Borodachov~\cite[Thm.~2.3, Cor.~2.6]{Borodachov22}, and the inequality in~(1) is an off-hull form of the Cayley--Menger relation studied by Hajja, Hayajneh, Nguyen, and Shaqaqha~\cite{HHNS17}. Beyond simplices, an inversion argument in \texttt{anc/kelvin\_fw} reduces circumsphere inclusion, with linear growth outside the ball, to minimality on the sphere: for a probability measure $\lambda$ on $\partial B(o,R)$ and $p\ne o$, $\int\|p-w\|\,d\lambda(w)\ge\frac{\|p-o\|+R}{2R}\int\|\hat p-w\|\,d\lambda(w)$ with $\hat p$ the radial projection of~$p$. The note derives inclusion for cross-polytopes, regular polygons, and finite subsets of a circle, and shows that inclusion fails for a vertex-transitive, centrally symmetric triangular antiprism in $S^2$ with $E(K_6)/\Cq=9$. Combined with the on-sphere minimality for strongly sharp and antipodal sharp configurations proved by Borodachov~\cite[Thms.~2.3, 2.4]{Borodachov22}, it gives inclusion for those configurations as well, including the regular icosahedron; see also~\cite{BBDHSS24}.

\subsection{Hyperbolic simplices}\label{ssec:fw_curved}

Let $\HH^\infty$ be infinite-dimensional real hyperbolic space. A regular simplex of circumradius $R$ centred at $o$ has side $\ell_{\HH}=\operatorname{arcosh}(1+\frac s{s-1}\sinh^2R)$, and $\mathcal W(Q^*)=\{p:\sum_kd(p,z_k)\le(s-1)\ell_{\HH}\}$.

\begin{lemma}\label{lem:gppp}
Let $s\ge3$ and let $g\colon[-1,1]\to[0,\infty)$ be continuous and $C^3$ on $(-1,1)$ with $g',g'',g'''<0$. On $\{t\in\R^s:\sum_kt_k=0,\ \sum_kt_k^2\le\frac s{s-1}\}$, $\sum_kg(t_k)\ge g(1)+(s-1)g(-\frac1{s-1})$, with equality only at permutations of $(1,-\frac1{s-1},\dots,-\frac1{s-1})$.
\end{lemma}

\begin{proof}[Proof sketch]
A minimizer lies on the outer sphere, where $g'(t_k)=\alpha+\beta t_k$; strict concavity of $g'$ leaves at most two values, and the second-order conditions leave the stated point \textup{(}\texttt{anc/hyperbolic\_fw}\textup{)}.
\end{proof}

\begin{theorem}\label{thm:hyp_fw}
Let $s\ge3$, $R>0$, and let $Q^*\subset\HH^\infty$ be a regular simplex of circumradius $R$ centred at $o$.
On $\partial B_{\HH}(o,R)$, $\sum_kd_{\HH}(p,z_k)\ge(s-1)\ell_{\HH}$ with equality only on $Q^*$, and $\mathcal W(Q^*)\subseteq\overline B_{\HH}(o,R)$ with contact set $Q^*$; the same holds in constant curvature $-k^2$ for every $k>0$.
\end{theorem}

\begin{proof}[Proof sketch]
On the sphere $d_{\HH}(p,z_k)=g(\langle v,u_k\rangle)$ with $g(t)=\operatorname{arcosh}(\cosh^2R-t\sinh^2R)$, and Lemma~\ref{lem:gppp} applies; convexity along geodesics and $\sum_kd(o,z_k)=sR<(s-1)\ell_{\HH}$ give the inclusion \textup{(}\texttt{anc/hyperbolic\_fw}\textup{)}.
\end{proof}

The note \texttt{anc/hyperbolic\_fw} also proves that $s$-tuples in $\overline B_{\HH}(o,R)$ have edge sum at most $E(Q^*)$, with equality only for regular simplices centred at $o$ and an explicit stability bound, that $Q^*$ is the only $s$-set $Q_2$ with $\Cq(Q^*\cup Q_2)=\Cq(Q^*)$ and $E(Q_2)=E(Q^*)$, and the analogue of~(1) for simplices of circumradius $R\le\frac\pi4$ in $\mathbb S^\infty$, with global inclusion for $R\le\frac\pi{8-4/s}$. On a fixed sphere these minimality statements relate to polarization results of Stolarsky and Borodachov~\cite{Stolarsky75,Borodachov22} and to the universal optimality theorem of Cohn and Kumar~\cite{CK07}; Lemma~\ref{lem:gppp} also covers interior points.

\subsection{Uniform gaps for all clique sizes}\label{ssec:alls}

Let $G$ be $K_s$-decomposed, $s\ge3$, with clique family $\mathcal Q$ of size $t$. A \emph{constant balanced $3$-profile colouring} is a map $V\to\{1,2,3\}$ giving all cliques the same colour counts $(m_1,m_2,m_3)$ with $\max_im_i\le\lfloor s/2\rfloor$, as in Theorem~\ref{thm:hilb_all_s}. Let $\nu_s^{\mathrm{bal},*}(G)$ be the fractional packing number of subfamilies $\mathcal F\subseteq\mathcal Q$ whose subgraph has no such colouring, with each clique covered at most once; this extends Lepiarz's packing number for triangle decompositions~\cite{Lepiarz26b}. For $f\colon V\to(X,d)$ and $Q\in\mathcal Q$ put $\delta_Q:=\frac{s^2}4-\sum_{\{u,v\}\subseteq Q}d(f(u),f(v))$. For $s$-point multisets $Q_1,Q_2$ with empirical measures $\mu_1,\mu_2$, write $d_{\mathrm{energy}}(\mu_1,\mu_2)^2:=-\iint d\,d(\mu_1-\mu_2)^{\otimes2}$, let $W_\infty$ and $W_1$ be the bottleneck and average matching distances, and put $M_s:=\lfloor(s+1)^2/4\rfloor$. For a metric space $Y$, $\kappa_Y$ denotes the relaxation over maps $V\to Y$.

\begin{lemma}\label{lem:transfer}
Let $s\ge3$, $K\ge\frac1{12}$, and let $f\colon V\to(X,d)$ satisfy $\Cq(f)=1$. Suppose that $W_\infty(f(Q_1),f(Q_2))\le K(\delta_{Q_1}+\delta_{Q_2})$ for all $Q_1,Q_2\in\mathcal Q$ with $\delta_{Q_1}+\delta_{Q_2}<\frac1{3Ks^2(s-1)^2}$. Then $\sum_{Q\in\mathcal Q}\delta_Q\ge\frac1{4Ks^2(s-1)^2}\nu_s^{\mathrm{bal},*}(G)$. Moreover, if $\Cq(Q_1\cup Q_2)\le1$, then $d_{\mathrm{energy}}(\mu_1,\mu_2)^2\le\frac4{s^2}(\delta_{Q_1}+\delta_{Q_2})$; hence an inequality $d_{\mathrm{energy}}^2\ge A\,W_\infty$ in $X$ gives the hypothesis with $K=\frac4{As^2}$.
\end{lemma}

\begin{proof}[Proof sketch]
For the last claim, $\frac14d_{\mathrm{energy}}^2=\mathcal E(\frac{\mu_1+\mu_2}2)-\frac12(\mathcal E(\mu_1)+\mathcal E(\mu_2))$ with $\mathcal E(\mu):=\iint d\,d\mu\,d\mu$, while $\mathcal E(\frac{\mu_1+\mu_2}2)\le\frac12$ and $\mathcal E(\mu_i)=\frac12-\frac2{s^2}\delta_{Q_i}$. For the first claim it suffices, by restriction to subfamilies and summation against a packing, to show that $\delta:=\sum_Q\delta_Q<c:=\frac1{4Ks^2(s-1)^2}$ yields a constant balanced $3$-profile colouring. Let $Q_0$ minimize $\delta_Q$; then $\delta_{Q_0}+\delta_Q\le\frac43\delta$ for all $Q$. Cut a minimum spanning tree of $f(Q_0)$ at a gap of length at least $\frac1{3s^2(s-1)^2}$ below $\frac1{3s(s-1)^2}$, found by pigeonhole; this splits $Q_0$ into clusters of diameter below $\frac1{3s(s-1)}$ at mutual distance at least $\frac1{3s^2(s-1)^2}$. A cluster with more than $\lfloor s/2\rfloor$ points forces $\delta_{Q_0}\ge\frac14-\binom s2\frac1{3s(s-1)}=\frac1{12}>c$, by testing the capacity on that cluster and its complement. Bottleneck bijections $Q\to Q_0$ move each vertex by at most $\frac43K\delta<\frac1{3s^2(s-1)^2}$, so every vertex is assigned a well-defined cluster, giving a constant profile with all parts at most $\lfloor s/2\rfloor$; a greedy grouping into three bins finishes. Only the triangle inequality and $\Cq\le1$ are used \textup{(}\texttt{anc/hilbert\_all\_s\_gap}, Section~3\textup{)}.
\end{proof}

In Hilbert space $d_{\mathrm{energy}}^2\ge\frac\pi{2s^2M_s}W_\infty$ \textup{(}\texttt{anc/hilbert\_all\_s\_gap}\textup{)}, so Lemma~\ref{lem:transfer} gives $\frac{s^2}4t-\kappa_{\mathrm{Hilb}}(G)\ge c_s\nu_s^{\mathrm{bal},*}(G)$, which contains Theorem~\ref{thm:hilb_all_s}. We now establish such inequalities in further spaces.

\begin{theorem}\label{thm:hyp_gap}
\mbox{}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In the Klein model of $\HH^\infty$, the curvature excess $d_{\HH}(x,y)-\|x-y\|$ has negative type, so $d_{\mathrm{energy},\HH}^2\ge d_{\mathrm{energy},\mathcal H}^2$ in Klein coordinates.
\item If $Q_1\cup Q_2\subset\HH^\infty$ has diameter $D$, then $d_{\mathrm{energy},\HH}^2\ge\frac\pi{2s^2M_s\cosh^2D}W_\infty^{\HH}$.
\item Let $\HH^\infty_{-k^2}$ have curvature $-k^2$, $k>0$. If $f\colon V\to\HH^\infty_{-k^2}$ has $\Cq(f)=1$ and $k\diam f(V)\le D_0$, where $D_0=1$ is automatic for $k=1$, then
\[
\frac{s^2}4t-\sum_{uv\in E}d(f(u),f(v))\;\ge\;\frac\pi{32M_ss^2(s-1)^2\cosh^2D_0}\,\nu_s^{\mathrm{bal},*}(G).
\] In particular $\kappa_{\HH}$ has a uniform gap.
\item On a metric tree, $d_{\mathrm{energy}}^2\ge\frac2sW_1\ge\frac2{s^2}W_\infty$, with equality for every $s$ when one point moves along an edge. Hence $\frac{s^2}4t-\kappa_{\mathrm{tree}}(G)\ge\frac1{8s^2(s-1)^2}\nu_s^{\mathrm{bal},*}(G)$, and the same holds for $L(G)\le\kappa_{\mathrm{tree}}(G)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(1), the hyperbolic and Euclidean Crofton formulas in the Klein ball differ by the nonnegative density $(1-t^2)^{-(d+1)/2}-1$ on the space of hyperplanes. For~(2), $\|x-y\|\le d_{\HH}(x,y)\le\cosh^2D\,\|x-y\|$ in a Klein ball centred at a point of $Q_1$. Part~(3) follows from Lemma~\ref{lem:transfer} after rescaling. For~(4), the tree energy distance is $2\sum_e\ell_e(\mu_1(T_e^+)-\mu_2(T_e^+))^2$ with differences in $\frac1s\Z$, leaf peeling identifies the matching cost, and Lemma~\ref{lem:transfer} applies with $K=2$ \textup{(}\texttt{anc/hyperbolic\_all\_s\_gap}\textup{)}.
\end{proof}

The Crofton representation goes back to Santal\'o~\cite{Santalo76} and Robertson~\cite{Robertson98}, and strict negative type of $\HH^n$ is due to Hjorth, Kokkendorff, and Markvorsen~\cite{HKM01}. For $L_p$, which is neither Ptolemaic nor $\CAT$ when $1<p<2$, symmetric $p$-stable projections replace Gaussian ones.

\begin{theorem}\label{thm:lp_gap}
Let $p\in(1,2]$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item In every $L_p$ space, $d_{\mathrm{energy}}^2\ge\frac{\pi p\sin(\pi/p)}{4s^2M_s}W_\infty$, with sharp linear dependence on $W_\infty$.
\item $\frac{s^2}4t-\kappa_{L_p}(G)\ge c_s^{L_p}\nu_s^{\mathrm{bal},*}(G)$ with $c_s^{L_p}:=\frac{\pi p\sin(\pi/p)}{64M_ss^2(s-1)^2}$. In particular $\kappa_{L_p}$ has a uniform gap on the graphs of Proposition~\ref{prop:counterex} and on $J(8,3)$, where $\kappa=\kappa_P=\frac{s^2}4t$ by Theorem~\ref{thm:all_jnk}.
\item In particular $\kappa_{L_p}(J(7,3))\le\frac{525}4-c_5^{L_p}$, since $J(7,3)$ has no constant $(2,2,1)$-profile (computer-assisted; see the proof of Theorem~\ref{thm:j73_gap}).
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For a $p$-stable random functional $\xi$, $\langle\xi,x-y\rangle$ has the law of $\|x-y\|_pS_1$, so $d_{\mathrm{energy}}^2$ is an average of one-dimensional energy distances. The density bound $f_{S_1}\le\frac1\pi\Gamma(1+\frac1p)$ and $\Gamma(1-\frac1p)\Gamma(1+\frac1p)=\frac\pi{p\sin(\pi/p)}$ replace Gaussian anti-concentration, and Hall's theorem gives the bound on $W_\infty$. Part~(2) is Lemma~\ref{lem:transfer}. The note \texttt{anc/lp\_all\_s\_gap} also shows that the constant must vanish as $p\to1^+$ and that the method fails for $p\ge4$, and $\kappa_{L_\infty}=\kappa_m$ has no gap on these graphs.
\end{proof}

Put $C_{\mathrm{snow}}(\beta):=\frac{2\pi^\beta\Gamma(\beta+1)\Gamma(3-2\beta)\sin^2(\pi\beta)}{2\beta+1}$.

Let $d$ be a metric of negative type and $0<\beta<1$. For the snowflake $(X,d^\beta)$, the note \texttt{anc/\allowbreak snowflake\_rkhs\_rigidity} proves $d_{\mathrm{energy}}^2\ge\frac{C_{\mathrm{snow}}(\beta)}{s^2M_s^{2\beta}}W_\infty$ for $s$-point measures, using Schoenberg's representation, a one-dimensional Fourier--Plancherel bound for $|\cdot|^{2\beta}$, Gaussian projections, and Hall's theorem; for $\beta=\frac12$ and $d=\|\cdot\|^2$ this is the Hilbert inequality, and for snowflakes of hyperbolic spaces and spheres no diameter enters. Lemma~\ref{lem:transfer} then gives $\frac{s^2}4t-\kappa_{(X,d^\beta)}(G)\ge\frac{C_{\mathrm{snow}}(\beta)}{16M_s^{2\beta}s^2(s-1)^2}\nu_s^{\mathrm{bal},*}(G)$, whereas at $\beta=1$ the gap can vanish, for instance for $m$ disjoint copies of $J(8,3)$ and the $\CAT$ metric of Theorem~\ref{thm:polytabloid}(2).

That note also proves quantitative strict negative type, for instance $\lambda_{\min}(-D|_{\mathbf 1^\perp})\ge\min_{i\ne j}\|x_i-x_j\|/(4n\sqrt{\pi\ln n})$ for distinct points $x_1,\dots,x_n$ of a Hilbert space; compare~\cite{LW10,NW92,Ball92}. The angular metric on a sphere has negative type but not strict negative type, so antipodes need care. For a measure $\mu$ let $\tilde\mu:=\frac12(\mu-(-I)_\#\mu)$, and let $\kappa_{\mathbb S}$ be the relaxation over maps into the unit sphere $\mathbb S$ of an infinite-dimensional Hilbert space with the angular metric.

\begin{theorem}\label{thm:sphere_gap}
Let $\mathbb S$ be the unit sphere of a Hilbert space $\mathcal H$, $\dim\mathcal H\ge2$, with the angular metric.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $d_{\mathrm{energy},\mathbb S}(\mu_1,\mu_2)^2\ge\sqrt2\,d_{\mathrm{energy},\mathcal H}(\tilde\mu_1,\tilde\mu_2)^2$, with $\sqrt2$ sharp if $\dim\mathcal H=\infty$.
\item Let $\dim\mathcal H=\infty$. Then $\kappa_{\mathbb S}(G)=\frac{s^2}4t$ if and only if $G$ has a constant balanced $3$-profile colouring. For odd $s$, $\frac{s^2}4t-\kappa_{\mathbb S}(G)\ge\frac{\nu_s^{\mathrm{bal},*}(G)}{32\sqrt2s^3(s+1)(s-1)^2}$. For all $s$ and $\gamma\in(0,\pi)$ the same holds over maps with $\diam f(V)\le\pi-\gamma$ with constant $\frac1{32\sqrt2s(s+1)}\min(\frac{4\gamma}\pi,\frac1{s^2(s-1)^2})$. For even $s$, every $f$ with $\Cq(f)=\pi$ satisfies $\frac{s^2}4t-\frac1\pi\sum_{uv\in E}d(f(u),f(v))\ge\nu_s^{\mathrm{bip},*}(G)$, the packing number of subfamilies with no $(\frac s2,\frac s2)$-bipartition.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For~(1), compare the Maclaurin series of $\arccos t$ and $\sqrt{2-2t}$: only odd powers act on odd measures, their coefficients satisfy $a_{2k+1}\ge\sqrt2b_{2k+1}$, and $\iint\langle x,y\rangle^m\,d\sigma\,d\sigma\ge0$. For~(2), $d_{\mathbb S}(x,y)=\pi\Pr_g[\operatorname{sgn}\langle g,x\rangle\ne\operatorname{sgn}\langle g,y\rangle]$ gives $\diam f(V)\le\Cq(f)\le\pi$ and $E(Q;f)=\frac\pi4(s^2-\mathbb E_gS_Q^2)$ with $S_Q=\sum_{v\in Q}\operatorname{sgn}\langle g,f(v)\rangle$. Under a diameter bound, (1) and the Hilbert inequality for $Q_1\sqcup(-Q_2)$ and $Q_2\sqcup(-Q_1)$ give the hypothesis of Lemma~\ref{lem:transfer} for $d/\Cq(f)$. For odd $s$, $|S_Q|\ge1$, so maps with $\Cq(f)>(1-\frac1{2s^2})\pi$ lose $\frac18$ per clique \textup{(}\texttt{anc/spherical\_all\_s\_gap}\textup{)}.
\end{proof}

The note also proves quantitative lower bounds on $\lambda_{\min}(-D_{\mathbb S}|_{\mathbf 1^\perp})$ for finite subsets of $\mathbb S$ with at most one antipodal pair. This refines the characterization of strict negative type on spheres by Lyons~\cite{Lyons20}; see also Liu and Xu~\cite{LX26}.

\section{Negative Type of Subdivided Graphs}\label{sec:subdiv}

In this section the metric of a connected graph $X$ is always its shortest-path metric $d_X$, and $X$ is said to have negative type if $d_X$ does. For a graph $G$ and an integer $\ell\ge1$, let $G^{(\ell)}$ be the graph obtained from $G$ by replacing every edge with a path of length~$\ell$; in the terminology of Campbell, Hendrey, Lund and Tompkins~\cite{CHLT25} this is the $(\ell-1)$-subdivision of~$G$. We call the vertices of $G$ in $G^{(\ell)}$ \emph{branch vertices}. Campbell, Hendrey, Lund and Tompkins proved that a metric graph has negative type if and only if it contains no theta subgraph, that is, every block is a segment or a circle (their Theorem~3 is stated for isometrically embedded thetas, but its proof uses a theta of minimum total length; see also Xu~\cite{XuZ26}), using a theorem of Gupta, Newman, Rabinovich and Sinclair~\cite{GNRS04} for one direction. The word ``isometric'' cannot be inserted here: the metric graph $K_4$ with unit edges contains no isometric theta, but by Proposition~\ref{prop:k4sub}(2) the vertex set of $K_4^{(4)}$ inside it is not of negative type. They deduced that $G^{(181)}$ is not of negative type whenever $G$ has a $K_{2,3}$ minor~\cite[Corollary~7]{CHLT25}, showed that $K_4^{(3)}$ is $\ell_1$-embeddable~\cite[Proposition~8]{CHLT25}, and conjectured the following.

\begin{conjecture}[{Campbell--Hendrey--Lund--Tompkins~\cite[Conjecture~9]{CHLT25}}]\label{conj:chlt}
If $G$ has a $K_{2,3}$ minor, then $G^{(4)}$ is not of negative type.
\end{conjecture}

We prove that $G^{(\ell)}$ is not of negative type, for every $\ell\ge3$ and in particular for $\ell=4$, for all graphs containing an isometric theta or an isometric subdivision of $K_4$ other than $K_4$ (Theorems~\ref{thm:isotheta} and~\ref{thm:k4sub}), and we propose a characterization of the graphs $G$ for which $G^{(\ell)}$ has negative type (Conjecture~\ref{conj:blocks}). The verifier for this section is in \texttt{anc/subdiv3\_negtype}.

A \emph{theta} is a graph formed by two distinct vertices $u,v$, its branch vertices, and three internally disjoint $u$--$v$ paths $P_1,P_2,P_3$, of lengths $L_1\le L_2\le L_3$. In a simple graph at most one of them is a single edge, so $L_2\ge2$. A subgraph $H$ of a connected graph $X$ is \emph{isometric} if $d_H(x,y)=d_X(x,y)$ for all $x,y\in V(H)$. Every block of a graph is an isometric subgraph, and a graph contains a theta as a subgraph if and only if one of its blocks is neither $K_2$ nor a cycle. For points $a_1,a_2,a_3,u,v$ of a metric space, not necessarily distinct, put
\[
\Pi(a_1,a_2,a_3;u,v)\;:=\;d(u,v)+\sum_{1\le i<j\le3}d(a_i,a_j)-\sum_{i=1}^3\bigl(d(a_i,u)+d(a_i,v)\bigr).
\]
Giving weight $1$ to each $a_i$ and weight $-1$ to $u$ and $v$ (and adding the weights of coinciding points) gives a weight vector $w$ with total weight $0$ and $\sum_{x,y}w_xw_y\,d(x,y)=2\Pi$, so $\Pi>0$ implies that the space is not of negative type. We call such five points a \emph{pentagonal witness}.

\begin{lemma}\label{lem:subdiv_iso}
Let $H$ be an isometric subgraph of a connected graph $G$ and let $\ell\ge1$. Then $H^{(\ell)}$ is an isometric subgraph of $G^{(\ell)}$.
\end{lemma}

\begin{proof}
Branch vertices $y,y'$ satisfy $d_{G^{(\ell)}}(y,y')=\ell\,d_G(y,y')$. Let $x,x'$ be vertices of $G^{(\ell)}$ on the paths replacing edges $e,e'$. If $e=e'$, every walk from $x$ to $x'$ that leaves this path is at least as long as the segment between them, so $d(x,x')$ is the length of that segment. If $e\ne e'$, a path from $x$ to $x'$ leaves the path of $e$ through an end $y$ of $e$ and enters the path of $e'$ through an end $y'$ of $e'$, so $d(x,x')$ is the minimum of $|xy|+\ell\,d_G(y,y')+|y'x'|$ over the ends, where $|xy|$ and $|y'x'|$ are lengths of segments. If $e,e'\in E(H)$, the same formulas hold in $H^{(\ell)}$ with $d_H=d_G$.
\end{proof}

\subsection{Isometric thetas and minimum thetas}

\begin{theorem}\label{thm:isotheta}
Let $X$ be a connected graph containing an isometric theta $T$ with branch vertices $u,v$ and paths of lengths $L_1\le L_2\le L_3$, where $L_1\ge2$. Choose $\sigma_1,\sigma_2,\sigma_3\in\{-1,0,1\}$ with $\sigma_i\equiv L_i\pmod2$ and $\sum_{i<j}|\sigma_i+\sigma_j|\le2$, and let $a_i$ be the vertex of $P_i$ at distance $\frac12(L_i+\sigma_i)$ from~$u$. Then
\[
\Pi(a_1,a_2,a_3;u,v)\;=\;L_1-\frac12\sum_{i<j}|\sigma_i+\sigma_j|\;\ge\;L_1-1\;\ge\;1,
\]
so $X$ is not of negative type. Consequently, if a graph $G$ contains an isometric theta, then $G^{(\ell)}$ is not of negative type for every $\ell\ge2$.
\end{theorem}

\begin{proof}
Such signs exist: if all three $L_i$ are odd, take $(1,1,-1)$; if exactly two are odd, give them opposite signs; if one is odd, give it either sign; otherwise all $\sigma_i=0$. In each case $\sum_{i<j}|\sigma_i+\sigma_j|\le2$. Since $T$ is isometric, all distances may be computed in~$T$. Put $t_i:=\frac12(L_i+\sigma_i)\in[0,L_i]$, so $d_T(u,a_i)\le t_i$ and $d_T(v,a_i)\le L_i-t_i$. Every $u$--$a_i$ path not contained in $P_i$ passes through $v$ and has length at least $L_1+(L_i-t_i)\ge t_i$, because $2t_i-L_i=\sigma_i\le1<L_1$; hence $d(u,a_i)=t_i$, and likewise $d(v,a_i)=L_i-t_i$. Thus $d(u,a_i)+d(v,a_i)=L_i$, and $d(u,v)=L_1$. For $i\ne j$ let $k$ be the third index. A path from $a_i$ to $a_j$ leaves $P_i$ through $u$ or $v$ and enters $P_j$ through $u$ or $v$; if it uses $P_k$, its length is $t_i+L_k+(L_j-t_j)$ or $(L_i-t_i)+L_k+t_j$, and $L_k\ge2>|\sigma_j|$ shows that it is not shorter than $t_i+t_j$ or $(L_i-t_i)+(L_j-t_j)$, respectively. Hence
\[
d(a_i,a_j)=\min\bigl(t_i+t_j,\;L_i+L_j-t_i-t_j\bigr)=\tfrac12(L_i+L_j)-\tfrac12|\sigma_i+\sigma_j|.
\]
Summing, $\Pi=L_1+\sum_i L_i-\frac12\sum_{i<j}|\sigma_i+\sigma_j|-\sum_iL_i$, which is the stated value. For the last assertion, if $T$ is an isometric theta in $G$, then $T^{(\ell)}$ is an isometric theta in $G^{(\ell)}$ by Lemma~\ref{lem:subdiv_iso}, and its shortest path has length at least $\ell\ge2$.
\end{proof}

For the theta with path lengths $(2,2,2)$, that is $K_{2,3}$, Theorem~\ref{thm:isotheta} is the classical violation of the pentagonal inequality by $K_{2,3}$~\cite{DL97}.

To use Theorem~\ref{thm:isotheta} one needs an isometric theta. A theta of minimum total length is close to one; the argument follows the shortcut-replacement argument of~\cite[Lemmas~10 and~11]{CHLT25}. Let $T$ be a theta subgraph of $G$ with paths $P_1,P_2,P_3$ and put $C_{ij}:=P_i\cup P_j$. An \emph{excursion} of $T$ is a path $S$ in $G$ with at least one edge, whose ends $z\ne w$ lie in $T$, whose internal vertices lie outside $T$, and none of whose edges lies in~$T$. It is \emph{gaining} if $|S|<d_T(z,w)$.

\begin{lemma}\label{lem:mintheta}
Let $T$ be a theta subgraph of $G$ of minimum total length $L_1+L_2+L_3$, and let $S$ be an excursion of $T$ with ends $z,w$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $z,w\in C_{ij}$ and $k$ is the third index, then $|S|\ge L_k$. In particular, $|S|\ge L_1$.
\item If $z,w\in P_i$, then $|S|\ge d_{P_i}(z,w)\ge d_T(z,w)$.
\item For all $p,q\in V(T)$, $d_G(p,q)\ge\min(d_T(p,q),L_1)$. Hence $d_G(p,q)=d_T(p,q)$ whenever $d_T(p,q)\le L_1$, and $d_G(u,v)=L_1$.
\item $T$ is isometric if and only if $T$ has no gaining excursion. If $S$ is gaining, then $z$ and $w$ are internal vertices of two different paths $P_i,P_j$, and $L_k\le|S|<d_T(z,w)\le\frac12(L_i+L_j)$.
\item If $L_1=L_2=L_3$, then $T$ is isometric.
\end{enumerate}
\end{lemma}

\begin{proof}
(1)~The cycle $C_{ij}$ together with $S$ is a theta subgraph with branch vertices $z,w$, of total length $L_i+L_j+|S|$; minimality gives $|S|\ge L_k$. Any two vertices of $T$ lie on a common cycle $C_{ij}$, and $L_k\ge L_1$.

(2)~Replacing the $z$--$w$ segment of $P_i$ by $S$ gives a theta subgraph of total length $L_1+L_2+L_3-d_{P_i}(z,w)+|S|$, and minimality gives the claim.

(3)~Let $Q$ be a geodesic from $p$ to $q$ in $G$. If all edges of $Q$ lie in $T$, then $|Q|\ge d_T(p,q)$. Otherwise, extend an edge of $Q$ not in $T$ along $Q$ in both directions up to the first vertices of $T$; since $p,q\in V(T)$, this gives a subpath of $Q$ that is an excursion, so $|Q|\ge L_1$ by~(1). The remaining statements follow from $d_G\le d_T$ and $d_T(u,v)=L_1$.

(4)~If there is no gaining excursion, replace each excursion of a geodesic between vertices of $T$ by a geodesic of $T$ between its ends; this gives a walk in $T$ that is no longer, so $d_T\le d_G$ on $V(T)$. Conversely a gaining excursion gives $d_G(z,w)\le|S|<d_T(z,w)$. If $S$ is gaining, (2) shows that $z,w$ do not lie on a common path; since $u$ and $v$ lie on all three paths, $z$ and $w$ are internal vertices of different paths $P_i,P_j$. Then (1) gives $L_k\le|S|$, and $d_T(z,w)\le\frac12|C_{ij}|$.

(5)~Any two vertices of $T$ lie on a cycle $C_{ij}$ of length $2L_1$, so $d_T\le L_1$ on $V(T)$, and (3) applies.
\end{proof}

\begin{corollary}\label{cor:mintheta}
Let $\ell\ge2$. If some theta of minimum total length in $G$ has no gaining excursion, in particular if its three paths have equal length, then $G^{(\ell)}$ is not of negative type.
\end{corollary}

\subsection{Subdivisions of \texorpdfstring{$K_4$}{K4}}

Let $X$ be a subdivision of $K_4$ with branch vertices $b_0,b_1,b_2,b_3$, where the edge $b_ib_j$ of $K_4$ is replaced by a path $e_{ij}$ of length $L_{ij}\ge1$. We call $X$ \emph{strict} if $L_{ij}<L_{ik}+L_{kj}$ for all distinct $i,j,k$, and \emph{uniform} if all six lengths are equal. For a point $x$ of $e_{ij}$ we write $|xb_i|$ for the length of the segment of $e_{ij}$ from $x$ to $b_i$. As in the proof of Lemma~\ref{lem:subdiv_iso}, for $x\in e_{pq}$ and $y\in e_{rs}$ on different paths,
\begin{equation}\label{eq:k4exits}
d_X(x,y)\;=\;\min_{x'\in\{b_p,b_q\},\;y'\in\{b_r,b_s\}}\bigl(|xx'|+d_X(x',y')+|y'y|\bigr).
\end{equation}
If $X$ is strict, then $d_X(b_i,b_j)=L_{ij}$, and every cycle $C_{ijk}:=e_{ij}\cup e_{jk}\cup e_{ki}$ is isometric in~$X$: a geodesic between points of $C_{ijk}$ that leaves $C_{ijk}$ does so through the fourth branch vertex $b_l$, along a detour $e_{pl}\cup e_{lq}$ with $p\ne q$ in $\{i,j,k\}$, and replacing this detour by the shorter path $e_{pq}$ gives a shorter walk.

\begin{proposition}\label{prop:k4sub}
Let $X$ be a subdivision of $K_4$ as above.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $X$ is not strict and $L_{ij}\ge2$ for all $i,j$, then $X$ is not of negative type.
\item If $X$ is uniform with path length $L$, then $X$ has negative type if and only if $L\le3$. For $L\ge4$, let $x\in e_{01}$ with $|xb_0|=1$, and let $y\in e_{12}$, $z\in e_{13}$ with $|yb_1|=|zb_1|=s:=\lceil L/2\rceil+1$. Then $\Pi(x,y,z;b_0,b_1)=\min(2,L-2)$ for even $L$ and $\min(2,L-4)$ for odd~$L$.
\item Suppose $X$ is strict and not uniform. For an edge $b_ib_j$ of $K_4$ with complementary pair $\{k,l\}$, put
\[
\Phi_{ij}\;:=\;L_{ij}+L_{kl}-\min(L_{ik},L_{kj})-\min(L_{il},L_{lj}).
\]
Then $\Phi_{ij}>0$ for some edge $b_ib_j$. If moreover $L_{ij}\ge3$ and $\Phi_{ij}\ge2$, then $X$ is not of negative type.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Suppose $L_{ij}\ge L_{ik}+L_{kj}$, and let $l$ be the fourth index. Removing the internal vertices of $e_{ij}$ leaves a theta $T$ with branch vertices $b_k,b_l$ and paths $e_{kl}$, $e_{ki}\cup e_{il}$ and $e_{kj}\cup e_{jl}$, each of length at least~$2$. A geodesic between vertices of $T$ that uses an internal vertex of $e_{ij}$ traverses all of $e_{ij}$, and replacing $e_{ij}$ by $e_{ik}\cup e_{kj}$ does not increase its length. So $T$ is isometric, and Theorem~\ref{thm:isotheta} applies.

(2)~For $L\le3$, $X$ is $\ell_1$-embeddable, hence of negative type~\cite{DL97}. For $L=1$, $d_X$ is half the sum of the four cut metrics of single vertices. For $L=2$, $d_X$ is the sum of the cut metrics of the four sets $\{b_0\}\cup N(b_0)$, $\{b_1\}\cup N(b_1)$, and $\{b_0,b_1,b_2\}$, respectively $\{b_0,b_1,b_3\}$, together with the three subdivision vertices between them. For $L=3$ this is~\cite[Proposition~8]{CHLT25}: $2d_X$ is the sum of the twelve cut metrics of the sets $S_{ij}$ consisting of the vertices within distance $2$ of $b_i$ that are not adjacent to $b_j$. Now let $L\ge4$. All branch vertices are at distance $L$, and $1\le L-s<s$. By~\eqref{eq:k4exits}, $d(b_0,b_1)=L$, $d(x,b_0)+d(x,b_1)=1+(L-1)=L$, $d(y,b_1)=s$, $d(y,b_0)=\min(s+L,2L-s)=2L-s$, and the same for $z$. Further,
\[
d(x,y)=d(x,z)=\min(L-1+s,\;2L+1-s),\qquad d(y,z)=\min(2s,\;3L-2s,\;2L).
\]
For even $L$, $s=\frac L2+1$ gives $d(x,y)=\frac{3L}2$ and $d(y,z)=L+\min(2,L-2)$. For odd $L$, $s=\frac{L+3}2$ gives $d(x,y)=\frac{3L-1}2$ and $d(y,z)=L+\min(3,L-3)$. Since $\Pi=L+2d(x,y)+d(y,z)-L-2L-2L$, the stated values follow, and they are positive for $L\ge4$.

(3)~Write $S_1:=L_{01}+L_{23}$, $S_2:=L_{02}+L_{13}$ and $S_3:=L_{03}+L_{12}$ for the three matching sums. Suppose $\Phi_{ij}\le0$ for all six edges. For the edge $b_ib_j$, with $a=L_{ik}$, $b=L_{kj}$, $c=L_{il}$, $d=L_{lj}$, this says $L_{ij}+L_{kl}\le\min(a,b)+\min(c,d)\le\min(a+d,\,b+c)$, so the matching sum through $b_ib_j$ is at most each of the other two. Applying this to one edge of each matching gives $S_1=S_2=S_3$, and then $\min(a,b)+\min(c,d)=a+d=b+c$ forces $a=b$ and $c=d$. Thus, for every edge $b_ib_j$, $L_{ik}=L_{jk}$ and $L_{il}=L_{jl}$. Applied to the edges of a triangle $b_ib_jb_k$ this makes the three lengths of the triangle equal, and two triangles share an edge, so $X$ is uniform, a contradiction.

Now fix an edge $b_ib_j$ with $L_{ij}\ge3$ and $\Phi_{ij}\ge2$, keep the notation $a,b,c,d$, and put $f:=L_{kl}$. Let $R_1:=e_{ij}$, $R_2:=e_{ik}\cup e_{kj}$ and $R_3:=e_{il}\cup e_{lj}$ be the three $b_i$--$b_j$ routes through at most one other branch vertex, of lengths $L_{ij}$, $a+b$ and $c+d$. Choose $\sigma_1,\sigma_2,\sigma_3\in\{-1,0,1\}$ with $\sigma_s\equiv|R_s|\pmod2$ as follows: $\sigma_2:=\operatorname{sgn}(b-a)$ if $a+b$ is odd, $\sigma_3:=\operatorname{sgn}(d-c)$ if $c+d$ is odd, and if $L_{ij}$ is odd, $\sigma_1:=-\sigma_2$ if $\sigma_2\ne0$, $\sigma_1:=-\sigma_3$ if $\sigma_2=0\ne\sigma_3$, and $\sigma_1:=1$ otherwise. Let $m_s$ be the vertex of $R_s$ at distance $t_s:=\frac12(|R_s|+\sigma_s)$ from $b_i$ along~$R_s$. We bound the ten distances.

Along $R_s$, $d(m_s,b_i)+d(m_s,b_j)\le|R_s|$, and $d(b_i,b_j)=L_{ij}$. The points $m_1,m_2$ lie on the isometric cycle $C_{ijk}=R_1\cup R_2$, so $d(m_1,m_2)=\min(t_1+t_2,\,|R_1|+|R_2|-t_1-t_2)=\frac12(|R_1|+|R_2|)-\frac12|\sigma_1+\sigma_2|$, and likewise $d(m_1,m_3)=\frac12(|R_1|+|R_3|)-\frac12|\sigma_1+\sigma_3|$. For $d(m_2,m_3)$ we use~\eqref{eq:k4exits}. Along $R_2$, the vertex $m_2$ is at distance $t_2$ from $b_i$, $|R_2|-t_2$ from $b_j$ and $|t_2-a|$ from $b_k$, and its two exits are $b_k$ and one of $b_i,b_j$, at these distances; similarly for $m_3$ along $R_3$, with $b_l$ at distance $|t_3-c|$. We show that every term of~\eqref{eq:k4exits} is at least $\min(t_2+t_3,\,|R_2|+|R_3|-t_2-t_3,\,V)$, where $V:=|t_2-a|+f+|t_3-c|$. The term with exits $b_k,b_l$ equals $V$. Terms with exits in $\{b_i,b_j\}$ for both points equal $t_2+t_3$ or $|R_2|+|R_3|-t_2-t_3$, or $t_2+L_{ij}+|R_3|-t_3$ or $|R_2|-t_2+L_{ij}+t_3$, and the last two are at least $t_2+t_3$, respectively $|R_2|+|R_3|-t_2-t_3$, because $2t_3-|R_3|=\sigma_3$ and $L_{ij}\ge1\ge|\sigma_3|$. A term with exits $b_k$ and $b_i$ equals $|t_2-a|+a+t_3\ge t_2+t_3$, and one with exits $b_k$ and $b_j$ equals $|t_2-a|+b+|R_3|-t_3\ge|R_2|-t_2+|R_3|-t_3$; the terms with exits $b_l$ and $b_i$ or $b_j$ are treated in the same way. Therefore
\[
d(m_2,m_3)\;\ge\;\min\Bigl(\tfrac12(|R_2|+|R_3|)-\tfrac12|\sigma_2+\sigma_3|,\;V\Bigr).
\]
The choice of $\sigma_2$ moves $m_2$ away from $b_k$ when $a+b$ is odd, so $|t_2-a|=\frac12|b-a|+\frac12|\sigma_2|$, and similarly for $m_3$; hence $V=\frac12|b-a|+f+\frac12|d-c|+\frac12(|\sigma_2|+|\sigma_3|)$. Substituting these bounds into the definition of $\Pi$ and using $\frac12(a+b)-\frac12|b-a|=\min(a,b)$, we obtain $\Pi(m_1,m_2,m_3;b_i,b_j)\ge\min(T_1,T_2)$ with
\[
T_1:=L_{ij}-\tfrac12\bigl(|\sigma_1+\sigma_2|+|\sigma_1+\sigma_3|+|\sigma_2+\sigma_3|\bigr),\qquad
T_2:=\Phi_{ij}+\tfrac12\bigl(|\sigma_2|+|\sigma_3|-|\sigma_1+\sigma_2|-|\sigma_1+\sigma_3|\bigr).
\]
Since $|\sigma_1+\sigma_s|-|\sigma_s|\le|\sigma_1|\le1$, we have $T_2\ge\Phi_{ij}-1\ge1$. If $\sigma_1=0$, then $T_1\ge L_{ij}-2\ge1$. If $\sigma_1\ne0$, the choice of $\sigma_1$ gives $T_1=L_{ij}-1$ in each of the four cases $\sigma_2=\sigma_3=0$, exactly one of $\sigma_2,\sigma_3$ nonzero, $\sigma_2=\sigma_3\ne0$, and $\sigma_2=-\sigma_3\ne0$. Hence $\Pi\ge1$.
\end{proof}

\begin{theorem}\label{thm:k4sub}
Let $H$ be a subdivision of $K_4$ and let $\ell\ge3$. Then $H^{(\ell)}$ is not of negative type unless $H=K_4$ and $\ell=3$, and $K_4^{(3)}$ is $\ell_1$-embeddable. Consequently, if $G$ contains an isometric subgraph that is a subdivision of $K_4$ other than $K_4$, or if $\ell\ge4$ and $G$ contains $K_4$ as a subgraph, then $G^{(\ell)}$ is not of negative type.
\end{theorem}

\begin{proof}
$X=H^{(\ell)}$ is a subdivision of $K_4$ whose lengths $L_{ij}=\ell m_{ij}$ are multiples of $\ell$ and at least $3$. If $X$ is not strict, apply Proposition~\ref{prop:k4sub}(1). If $X$ is uniform, its path length $\ell m$ is at least $4$ unless $(\ell,m)=(3,1)$, and Proposition~\ref{prop:k4sub}(2) applies. Otherwise Proposition~\ref{prop:k4sub}(3) gives an edge with $\Phi_{ij}>0$; since $\Phi_{ij}$ is a multiple of $\ell$, $\Phi_{ij}\ge3$, and $X$ is not of negative type. The last assertion follows from Lemma~\ref{lem:subdiv_iso}, since a complete subgraph is isometric.
\end{proof}

The verifier in \texttt{anc/subdiv3\_negtype} checks the witnesses of Theorem~\ref{thm:isotheta} on all thetas with path lengths at most $12$, the values in Proposition~\ref{prop:k4sub}(2) for $L\le40$, and the three cases of the proof of Theorem~\ref{thm:k4sub} on every subdivision of $K_4$ with $L_{ij}=\ell m_{ij}$, where $\ell=3$ and $m_{ij}\le4$, or $\ell\in\{4,5\}$ and $m_{ij}\le3$, confirming the isometric-theta witness (with the theta's isometry checked by breadth-first search) in the non-strict case, the witness of~(2) in the uniform case, and, in the strict non-uniform case, that some edge has $\Phi_{ij}>0$ and $\Pi\ge\max(1,\min(L_{ij}-2,\Phi_{ij}-1))$ for every such edge.

\subsection{A conjectural characterization}

\begin{corollary}\label{cor:chlt}
Let $G$ be a graph.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $G$ contains an isometric theta or an isometric subdivision of $K_4$ other than $K_4$, then $G^{(3)}$ is not of negative type.
\item Let $\ell\ge4$. If $G$ contains an isometric theta or an isometric subdivision of $K_4$, including $K_4$ itself, which is isometric whenever it is a subgraph, then $G^{(\ell)}$ is not of negative type. For $\ell=4$ this verifies Conjecture~\ref{conj:chlt} for all such graphs.
\item For every $\ell\ge3$, $G^{(\ell)}$ is not of negative type if some theta of minimum total length in $G$ is isometric; by Corollary~\ref{cor:mintheta} this holds for every $\ell\ge2$.
\end{enumerate}
\end{corollary}

\begin{proof}
Combine Theorems~\ref{thm:isotheta} and~\ref{thm:k4sub} and Corollary~\ref{cor:mintheta}; for $K_4$ itself and $\ell=4$, the witness of Proposition~\ref{prop:k4sub}(2) has $\Pi=2$.
\end{proof}

\begin{proposition}\label{prop:blocks_if}
Let $G$ be connected. If every block of $G$ is $K_2$ or a cycle, then $G^{(\ell)}$ is $\ell_1$-embeddable for every $\ell\ge1$. If every block of $G$ is $K_2$, a cycle or $K_4$, then $G^{(\ell)}$ is $\ell_1$-embeddable for $\ell\in\{1,2,3\}$. In both cases $G^{(\ell)}$ has negative type.
\end{proposition}

\begin{proof}
The blocks of $G^{(\ell)}$ are the graphs $B^{(\ell)}$ for the blocks $B$ of $G$, that is, paths, cycles, and, in the second case, $K_4^{(\ell)}$. A cycle $C_n$ is $\ell_1$-embeddable: its metric is half the sum of the $n$ cut metrics of the arcs of $\lfloor n/2\rfloor$ consecutive vertices~\cite{DL97}. Paths are $\ell_1$-embeddable, and so is $K_4^{(\ell)}$ for $\ell\le3$ by Proposition~\ref{prop:k4sub}(2). If $X=X_1\cup X_2$ with $V(X_1)\cap V(X_2)=\{c\}$, then $d_X(x,y)=d_{X_1}(x,c)+d_{X_2}(c,y)$ for $x\in V(X_1)$ and $y\in V(X_2)$. Given cut decompositions of $d_{X_1}$ and $d_{X_2}$, extend every cut of $X_1$ by putting $V(X_2)$ on the side of $c$, and every cut of $X_2$ by putting $V(X_1)$ on the side of $c$; the extended cuts decompose $d_X$. Induction over the block tree concludes, and $\ell_1$-embeddable metrics have negative type~\cite{DL97}.
\end{proof}

\begin{conjecture}\label{conj:blocks}
Let $\ell\ge3$ and let $G$ be connected. Then $G^{(\ell)}$ has negative type if and only if every block of $G$ is $K_2$ or a cycle, or $\ell=3$ and every block of $G$ is $K_2$, a cycle or $K_4$.
\end{conjecture}

The ``if'' direction is Proposition~\ref{prop:blocks_if}. A graph with a $K_{2,3}$ minor has a block with a $K_{2,3}$ minor, and such a block is neither $K_2$, nor a cycle, nor $K_4$. Hence the case $\ell=4$ of Conjecture~\ref{conj:blocks} implies Conjecture~\ref{conj:chlt}, which concerns the $3$-subdivision in the terminology of~\cite{CHLT25}. The case $\ell=3$ is the analogue for the $2$-subdivision, the subdivision for which~\cite[Proposition~8]{CHLT25} shows that $K_4^{(3)}$ is $\ell_1$-embeddable; it asserts the same for $G^{(3)}$. The bound $\ell\ge3$ cannot be lowered: $K_5$ contains $K_{2,3}$, but $K_5^{(2)}$ is $\ell_1$-embeddable, its metric being the sum of the cut metrics of $\{b_i\}\cup N(b_i)$ for $i=0,1,2$ and of the two sets formed by the branch vertices $b_0,b_1,b_2,b_3$, respectively $b_0,b_1,b_2,b_4$, together with the subdivision vertices between them. By Proposition~\ref{prop:k4sub}(2), $K_4$ must be excluded for $\ell\ge4$.

\begin{remark}[Computations]\label{rem:subdiv_comp}
In floating-point arithmetic, the equivalence of Conjecture~\ref{conj:blocks} holds for $\ell\in\{3,4,5\}$ on all connected graphs with at most $7$ vertices, and for $\ell\in\{3,4\}$ on $2185$, respectively $2189$, random connected graphs with $7$ to $9$ vertices; the script \texttt{census\_numpy.py} in \texttt{anc/subdiv3\_negtype} records these runs and is not part of the exact verification. Among the connected graphs $G$ with at most $6$ vertices for which $G^{(3)}$ is not of negative type, the only ones without an isometric theta are $K_5$, $K_5$ with a pendant edge, and $K_6$; for $G^{(4)}$, all graphs without an isometric theta (among those with at most $6$ vertices and $G^{(4)}$ not of negative type) contain $K_4$. For $K_5^{(3)}$, $\mathrm{Pet}^{(3)}$ and $\mathrm{Pet}^{(4)}$, where $\mathrm{Pet}$ is the Petersen graph, the verifier checks integer witnesses $w$ with $\sum_xw_x=0$ and $w^{\mathsf T}Dw=20$, $84$ and $360$, respectively. For $\mathrm{Pet}^{(4)}$ the witness is $-3$ on branch vertices, $2$ on their neighbours and $-2$ on the midpoints of the subdivided edges. Since a complete subgraph is isometric, Lemma~\ref{lem:subdiv_iso} and the witness for $K_5^{(3)}$ show that $G^{(3)}$ is not of negative type whenever $G$ contains $K_5$; for $\ell\ge4$ this already follows from Theorem~\ref{thm:k4sub}. The Petersen graph has a $K_{2,3}$ minor, but by an enumeration of its subgraphs in the verifier it has no isometric theta and no isometric subdivision of $K_4$, so it is covered by these witnesses rather than by Corollary~\ref{cor:chlt}.
\end{remark}

\begin{remark}[What remains open]\label{rem:subdiv_open}
The ``only if'' direction of Conjecture~\ref{conj:blocks} reduces to $2$-connected graphs $G$, other than cycles and (for $\ell=3$) $K_4$, that contain no isometric theta and no isometric subdivision of $K_4$ (for $\ell=3$, none other than $K_4$; for $\ell\ge4$, in particular no $K_4$); the complete graphs $K_n$ with $n\ge5$ and the Petersen graph are examples, settled by Remark~\ref{rem:subdiv_comp} for $\ell=3$ (and, for the Petersen graph, $\ell=4$). By Lemma~\ref{lem:mintheta}(4), every minimum theta $T$ of such a graph has a gaining excursion $S$, and then $T\cup S$ is a subdivision of $K_4$ with branch vertices $u,v,z,w$ in which every path has length at most $|S|$, since removing the interior of any of the six paths leaves a theta. This subdivision need not be isometric in $G$, and Lemma~\ref{lem:mintheta}(3) gives isometry only up to scale $L_1$, which does not suffice to transfer the witnesses of Proposition~\ref{prop:k4sub}. For graphs of diameter $2$ some structure is available: induced subgraphs of diameter at most~$2$ are isometric, so such a graph without an isometric theta has no induced diamond, $K_{2,3}$, or thetas with path lengths $(1,2,3)$ or $(2,2,3)$. If it is moreover triangle-free and every two non-adjacent vertices have exactly one common neighbour, it has girth $5$ and diameter~$2$, so it is regular by Singleton's theorem~\cite{Singleton68} and hence a Moore graph other than $C_5$~\cite{HS60}: the Petersen graph, the Hoffman--Singleton graph, which contains the Petersen graph as an induced and hence isometric subgraph, or a hypothetical Moore graph of degree~$57$. The classification of the graphs without an isometric theta for which $G^{(3)}$ is not of negative type remains open.
\end{remark}

\section{Consequences for Graph-Tensor Asymptotic Rank and an Open Problem}\label{sec:tensors}

Following Christandl--Vrana--Zuiddam~\cite{CVZ19}, for a finite graph $G=(V,E)$ and a field $k$, the graph tensor $T(G,n)\in\bigotimes_{v\in V}k^{n^{\deg(v)}}$ has asymptotic rank exponent $\tau(G):=\log_n\widetilde R(T(G,n))$, independent of $n\ge2$, where $\widetilde R(T):=\lim_{m\to\infty}R(T^{\otimes m})^{1/m}$ is the asymptotic tensor rank, and $\maxcut(G)\le\tau(G)$ always holds. Suppose $G$ satisfies the $\CAT$ upper bound $\tau(G)\le\kappa(G)$; this holds, for instance, in settings where $\CAT$ metric relaxations bound the Strassen asymptotic spectrum of graph tensors~\cite{Lepiarz26a,Grenfell26a}. The bounds on $\kappa$ and $\kappa_P$ proved above then transfer to $\tau(G)$. When $\maxcut(G)=L(G)$, no rectangular-matrix-multiplication lower bound for $L(G)$ is needed. Every item below assumes the upper bound $\tau\le\kappa$ for the graphs it concerns.
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
\item \textbf{$K_4$-decomposed graphs.} If $\tau\le\kappa$ holds on $K_4$-decomposed simple graphs, then for any such $G$ with $t$ cliques, $\tau(G)=4t$ holds if and only if $G$ admits a $(2,2)$-bipartition (Theorem~\ref{thm:s4_conv}), which is automatic for $t\le6$ (Theorem~\ref{thm:min_t7}). Under the same hypothesis, every non-$(2,2)$-bipartitionable $K_4$-decomposed graph satisfies $\tau(G)\le 4t-\frac1{30}$, and in general $4t-\tau(G)\ge\frac1{30}\nu_4^*(G)$ (Theorem~\ref{thm:c4_30}). Furthermore, under the same hypothesis (Theorem~\ref{thm:apx}), approximating $\tau(G)$ within additive error $c|E(G)|$---equivalently $\widetilde R(T(G,n))$ within a factor $n^{c|E(G)|}$ for fixed $n\ge2$, under one-sided or two-sided error---is NP-hard with $c=\frac1{9\cdot 10^6}>10^{-7}$, since $|E(G)|=6t$ and $2c|E(G)|=\frac1{750000}t<\frac1{734400}t$.
\item \textbf{Johnson graphs.} If $\tau\le\kappa$ holds on Johnson graphs, then directly from $\maxcut=\SDP$ we obtain $\tau(J(4k+2,3))=\frac{(4k)^2}4\binom{4k+2}2$ for all $k\ge1$ (Theorem~\ref{thm:jn3}) and $\tau(J(11,4))=2640$ (Proposition~\ref{prop:j104_j114}). Whenever the lower bound $\tau\ge L$ also holds, we obtain $\tau(J(n,3))=B(n)$ for all other $n\ge9$ and $\tau(J(10,4))=1470$ (Theorems~\ref{thm:all_jnk} and~\ref{thm:jn3}, Proposition~\ref{prop:j104_j114}). In the two exceptional cases (Theorem~\ref{thm:j73_gap}), the same hypothesis gives $\tau(J(7,3))\le\frac{525}4-\frac1{45000}$ and $\tau(J(8,4))\le 350-\frac1{16875}$.
\end{itemize}

We close with an open problem in finite Ptolemaic metric geometry suggested by our results.

\begin{problem}\label{prob:c4}
Non-$(2,2)$-bipartitionable $K_4$-decomposed simple graphs first occur at $t=7$; this and the bounds below come from Theorems~\ref{thm:uniform}\textup{(1)}, \ref{thm:min_t7}, \ref{thm:g4L}, \ref{thm:tree_gap} and~\ref{thm:c4_30}. We have $\frac1{30}\le c_4^*\le\frac{1167}{1456}$, where $c_4^*=\inf_G(4t(G)-\kappa_P(G))$, and the minimum gaps at order $t$ satisfy
\[
g_4(t)\;\le\;g_4^{\mathrm{tree}}(t)\;\le\;g_4^L(t)\;=\;1-\frac{(5t-1)^2}{8t(t+1)(2t-1)}\qquad(t\ge7),
\]
with $\lim_{t\to\infty}g_4^{\mathrm{tree}}(t)=\lim_{t\to\infty}g_4^L(t)=1$. What is the exact value of $c_4^*$ (analogous to Lepiarz's sharp $\frac{11}{20}$ for $s=3$~\cite{Lepiarz26a}), and does $\lim_{t\to\infty}g_4(t)=1$ hold (analogous to Grenfell's $\frac34$ limit for $s=3$~\cite{Grenfell26a})?
\end{problem}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{10}

\bibitem{AC25}
Henrique~Assump\c{c}\ ao and Gabriel Coutinho.
\newblock Semidefinite programming bounds on fractional cut-cover and maximum
  2-{SAT} for highly regular graphs.
\newblock Preprint, \texttt{arXiv:2505.10548}, 2025.

\bibitem{Ball92}
Keith Ball.
\newblock Eigenvalues of {E}uclidean distance matrices.
\newblock {\em J. Approx. Theory}, 68(1):74--82, 1992.

\bibitem{BN08}
I.~D. Berg and I.~G. Nikolaev.
\newblock Quasilinearization and curvature of {A}leksandrov spaces.
\newblock {\em Geom. Dedicata}, 133:195--218, 2008.

\bibitem{BdK02}
Immanuel~M. Bomze and Etienne de~Klerk.
\newblock Solving standard quadratic optimization problems via linear,
  semidefinite and copositive programming.
\newblock {\em J. Global Optim.}, 24(2):163--185, 2002.

\bibitem{Borell85}
Christer Borell.
\newblock Geometric bounds on the {O}rnstein--{U}hlenbeck velocity process.
\newblock {\em Z. Wahrsch. Verw. Gebiete}, 70(1):1--13, 1985.

\bibitem{Borodachov22}
Sergiy Borodachov.
\newblock Min-max polarization for certain classes of sharp configurations on
  the sphere.
\newblock \texttt{arXiv:2203.13756}, 2022.

\bibitem{BBDHSS24}
Sergiy Borodachov, Peter Boyvalenkov, Peter Dragnev, Douglas Hardin, Edward
  Saff, and Maya Stoyanova.
\newblock Bounds on discrete potentials of spherical $(k,k)$-designs.
\newblock \texttt{arXiv:2411.00290}, 2024.

\bibitem{BH99}
Martin~R. Bridson and Andr\'e Haefliger.
\newblock {\em Metric Spaces of Non-Positive Curvature}, volume 319 of {\em
  Grundlehren der mathematischen Wissenschaften}.
\newblock Springer-Verlag, Berlin, 1999.

\bibitem{Bronder26}
Justin Bronder.
\newblock The {P}tolemaic and {CAT(0)} edge sums of the line graph of the
  {P}etersen graph are 64/3.
\newblock Preprint, \texttt{hexagon:2612.03183v1}, December 2026.

\bibitem{Buneman74}
Peter Buneman.
\newblock A note on the metric properties of trees.
\newblock {\em J. Combin. Theory Ser. B}, 17(1):48--50, 1974.

\bibitem{CHLT25}
Rutger Campbell, Kevin Hendrey, Ben Lund, and Casey Tompkins.
\newblock Metric graphs of negative type.
\newblock Preprint, \texttt{arXiv:2501.07098v2}, 2025.

\bibitem{Cayley1850}
Arthur Cayley.
\newblock On the triadic arrangements of seven and fifteen things.
\newblock {\em Philos. Mag.}, 37:50--53, 1850.

\bibitem{CVZ19}
Matthias Christandl, P\'eter Vrana, and Jeroen Zuiddam.
\newblock Asymptotic tensor rank of graph tensors: beyond matrix
  multiplication.
\newblock {\em Comput. Complexity}, 28(1):57--111, 2019.

\bibitem{CK07}
Henry Cohn and Abhinav Kumar.
\newblock Universally optimal distribution of points on spheres.
\newblock {\em J. Amer. Math. Soc.}, 20(1):99--148, 2007.

\bibitem{dKP02}
Etienne de~Klerk and Dmitrii~V. Pasechnik.
\newblock Approximation of the stability number of a graph via copositive
  programming.
\newblock {\em SIAM J. Optim.}, 12(4):875--892, 2002.

\bibitem{DP93}
Charles Delorme and Svatopluk Poljak.
\newblock Laplacian eigenvalues and the maximum cut problem.
\newblock {\em Math. Programming}, 62(3):557--574, 1993.

\bibitem{DL97}
Michel~Marie Deza and Monique Laurent.
\newblock {\em Geometry of Cuts and Metrics}, volume~15 of {\em Algorithms and
  Combinatorics}.
\newblock Springer-Verlag, Berlin, 1997.

\bibitem{Edmonds65}
Jack Edmonds.
\newblock Maximum matching and a polyhedron with 0,1-vertices.
\newblock {\em J. Res. Nat. Bur. Standards Sect. B}, 69B:125--130, 1965.

\bibitem{FS02}
Uriel Feige and Gideon Schechtman.
\newblock On the optimality of the random hyperplane rounding technique for
  {MAX CUT}.
\newblock {\em Random Structures Algorithms}, 20(3):403--440, 2002.

\bibitem{FLS07}
Thomas Foertsch, Alexander Lytchak, and Viktor Schroeder.
\newblock Nonpositive curvature and the {P}tolemy inequality.
\newblock {\em Int. Math. Res. Not. IMRN}, 2007(22):Art. ID rnm100, 2007.

\bibitem{Grenfell26a}
Mack Grenfell.
\newblock The limiting {P}tolemaic gap for triangle decompositions.
\newblock Preprint, \texttt{hexagon:2612.03155v1}, December 2026.

\bibitem{Grenfell26b}
Mack Grenfell.
\newblock Long edges in {CAT(0)} spaces.
\newblock Preprint, \texttt{hexagon:2612.03417v1}, December 2026.

\bibitem{Grenfell26c}
Mack Grenfell.
\newblock When three blocks determine the asymptotic rank of a graph tensor.
\newblock Preprint, \texttt{hexagon:2612.03430v2}, December 2026.

\bibitem{GNRS04}
Anupam Gupta, Ilan Newman, Yuri Rabinovich, and Alistair Sinclair.
\newblock Cuts, trees and $\ell_1$-embeddings of graphs.
\newblock {\em Combinatorica}, 24(2):233--269, 2004.

\bibitem{HHNS17}
Mowaffaq Hajja, Mostafa Hayajneh, Bach Nguyen, and Shadi Shaqaqha.
\newblock Irreducibility of the {C}ayley--{M}enger determinant, and of a class
  of related polynomials.
\newblock \texttt{arXiv:1701.00407}, 2017.

\bibitem{Hastad01}
Johan H{\aa}stad.
\newblock Some optimal inapproximability results.
\newblock {\em J. ACM}, 48(4):798--859, 2001.

\bibitem{HKM01}
Poul Hjorth, Simon~L. Kokkendorff, and Steen Markvorsen.
\newblock Hyperbolic spaces are of strictly negative type.
\newblock {\em Proc. Amer. Math. Soc.}, 130(1):175--181, 2002.

\bibitem{HS60}
Alan~J. Hoffman and Robert~R. Singleton.
\newblock On {M}oore graphs with diameters 2 and 3.
\newblock {\em IBM J. Res. Develop.}, 4:497--504, 1960.

\bibitem{Khachiyan79}
Leonid~G. Khachiyan.
\newblock A polynomial algorithm in linear programming.
\newblock {\em Soviet Math. Dokl.}, 20:191--194, 1979.

\bibitem{Konig16}
D\'enes K\"onig.
\newblock \"{U}ber {G}raphen und ihre {A}nwendung auf {D}eterminantentheorie
  und {M}engenlehre.
\newblock {\em Math. Ann.}, 77:453--465, 1916.

\bibitem{LP95}
Monique Laurent and Svatopluk Poljak.
\newblock On a positive semidefinite relaxation of the cut polytope.
\newblock {\em Linear Algebra Appl.}, 223/224:439--461, 1995.

\bibitem{Lepiarz26b}
Przemys{\l}aw Lepiarz.
\newblock Fractional obstruction packing and the {P}tolemaic gap.
\newblock Preprint, \texttt{hexagon:2612.03802v1}, December 2026.

\bibitem{Lepiarz26c}
Przemys{\l}aw Lepiarz.
\newblock The sharp limiting {P}tolemaic gap for cubic line graphs.
\newblock Preprint, \texttt{hexagon:2612.02049v2}, December 2026.

\bibitem{Lepiarz26a}
Przemys{\l}aw Lepiarz.
\newblock The sharp {P}tolemaic gap for graphs with a triangle decomposition.
\newblock Preprint, \texttt{hexagon:2612.01641v3}, December 2026.

\bibitem{LW10}
Hanfeng Li and Anthony Weston.
\newblock Strict {$p$}-negative type of a metric space.
\newblock {\em J. Math. Anal. Appl.}, 369(2):519--525, 2010.

\bibitem{LX26}
Hang Liu and Ziyan Xu.
\newblock Strong negative type of star-shaped manifolds.
\newblock Preprint, \texttt{arXiv:2610.20023v2}, 2026.

\bibitem{Lu83}
Jia~Xi Lu.
\newblock On large sets of disjoint {S}teiner triple systems. {I}, {II}, {III}.
\newblock {\em J. Combin. Theory Ser. A}, 34:140--182, 1983.

\bibitem{Lu84}
Jia~Xi Lu.
\newblock On large sets of disjoint {S}teiner triple systems. {IV}, {V}, {VI}.
\newblock {\em J. Combin. Theory Ser. A}, 37:136--192, 1984.

\bibitem{LPS88}
Alexander Lubotzky, Ralph Phillips, and Peter Sarnak.
\newblock Ramanujan graphs.
\newblock {\em Combinatorica}, 8(3):261--277, 1988.

\bibitem{Lucas1878}
\'Edouard Lucas.
\newblock Th\'eorie des fonctions num\'eriques simplement p\'eriodiques.
\newblock {\em Amer. J. Math.}, 1:184--240, 289--321, 1878.

\bibitem{Lyons20}
Russell Lyons.
\newblock Strong negative type in spheres.
\newblock {\em Pacific J. Math.}, 307(2):383--390, 2020.

\bibitem{MS65}
Theodore~S. Motzkin and Ernst~G. Straus.
\newblock Maxima for graphs and a new proof of a theorem of {T}ur\'an.
\newblock {\em Canad. J. Math.}, 17:533--540, 1965.

\bibitem{NW92}
Francis~J. Narcowich and Joseph~D. Ward.
\newblock Norm estimates for the inverses of a general class of scattered-data
  radial-function interpolation matrices.
\newblock {\em J. Approx. Theory}, 69(1):84--109, 1992.

\bibitem{Robertson98}
Guyan Robertson.
\newblock Crofton formulae and geodesic distance in hyperbolic spaces.
\newblock {\em J. Lie Theory}, 8(1):163--172, 1998.

\bibitem{Rum26b}
Klim Rumiantsev.
\newblock Asymptotic ranks of connected seven-vertex graph tensors.
\newblock Preprint, \texttt{hexagon:2612.06034v1}, December 2026.

\bibitem{Rum26a}
Klim Rumiantsev.
\newblock Exact asymptotic ranks of two seven-vertex graph tensors.
\newblock Preprint, \texttt{hexagon:2612.04942v1}, December 2026.

\bibitem{Santalo76}
Luis~A. Santal\'o.
\newblock {\em Integral Geometry and Geometric Probability}, volume~1 of {\em
  Encyclopedia of Mathematics and its Applications}.
\newblock Addison-Wesley, Reading, MA, 1976.

\bibitem{Schoenberg37}
Isaac~J. Schoenberg.
\newblock On certain metric spaces arising from {E}uclidean spaces by a change
  of metric and their imbedding in {H}ilbert space.
\newblock {\em Ann. of Math. (2)}, 38(4):787--793, 1937.

\bibitem{Singleton68}
Robert~R. Singleton.
\newblock There is no irregular {M}oore graph.
\newblock {\em Amer. Math. Monthly}, 75:42--43, 1968.

\bibitem{Stolarsky75}
Kenneth~B. Stolarsky.
\newblock The sum of the distances to {$N$} points on a sphere.
\newblock {\em Pacific J. Math.}, 57(2):563--573, 1975.

\bibitem{Teirlinck91}
Luc Teirlinck.
\newblock A completion of {L}u's determination of the spectrum for large sets
  of disjoint {S}teiner triple systems.
\newblock {\em J. Combin. Theory Ser. A}, 57(2):302--305, 1991.

\bibitem{Tomar26}
Tejasvi~Singh Tomar.
\newblock Euclidean prices for tensors and graphs.
\newblock Preprint, \texttt{hexagon:2612.00226}; version~9,
  \texttt{doi:10.5281/zenodo.25657279}, December 2026.

\bibitem{vDS16}
Edwin~R. van Dam and Renata Sotirov.
\newblock New bounds for the max-$k$-cut and chromatic number of a graph.
\newblock {\em Linear Algebra Appl.}, 488:216--234, 2016.

\bibitem{Winters26}
Josh Winters.
\newblock Sharp cut bounds for {P}tolemy--{Z}hou metrics.
\newblock Preprint, \texttt{hexagon:2612.03635v1}, December 2026.

\bibitem{Xu26}
Zhe-Feng Xu.
\newblock Ptolemy inequalities and upper curvature bounds.
\newblock \texttt{arXiv:2612.32609v2}, December 2026.

\bibitem{XuZ26}
Zihuan Xu.
\newblock Negative type and circle attachments in geodesic spaces of finite
  length.
\newblock Preprint, version~2, \texttt{doi:10.5281/zenodo.24371719}, November
  2026.

\bibitem{Zhou26}
Huanyi Zhou.
\newblock Asymptotic rank of weighted graph tensors via completely positive
  bounds.
\newblock Preprint, \texttt{arXiv:2610.34273}, October 2026.

\bibitem{Zhou26b}
Huanyi Zhou.
\newblock Asymptotic spectral geometry and the complexity of tensors.
\newblock Preprint, \texttt{arXiv:2611.38525v3}, 2026.

\end{thebibliography}
\end{document}